\documentclass[12pt]{amsart}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{flowlemma}{Lemma on products of flows}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\numberwithin{equation}{section}
\hypersetup{pdfauthor={Armen Edigarian},pdfsubject={Several complex variables},bookmarksnumbered=true}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Boundary values of biholomorphisms between smoothly bounded pseudoconvex domains}}
\title[Boundary values of biholomorphisms]{Boundary values of biholomorphisms between smoothly bounded pseudoconvex domains}
\author{Armen Edigarian}
\address{Faculty of Mathematics and Computer Science, Jagiellonian University,
Prof. St. {\L}ojasiewicza 6, 30-348 Krak\'ow, Poland}
\email{armen.edigarian@uj.edu.pl}

\urladdr{\href{https://orcid.org/0000-0003-1789-1287}{0000-0003-1789-1287}}
\date{}
\begin{document}
\begin{abstract}
Let $D$ and $G$ be bounded pseudoconvex domains in $\C^n$ with smooth
boundaries. We prove that a biholomorphism of $D$ onto $G$ extends
to a H\"older homeomorphism of their closures with H\"older continuous
inverse. The distances of corresponding points to the two boundaries
are comparable. The proof consists in comparing displacements along
the complex normals to the two boundaries. We also obtain a transformation
formula for the D'Angelo form on analytic discs in the boundary.
\end{abstract}
\maketitle

\section{Introduction}

Let $F$ be a biholomorphic mapping of a bounded domain $D$ in $\C^n$
onto a bounded domain $G$ in $\C^n$. Suppose that both boundaries
are smooth and pseudoconvex. Does $F$ have a limit at each point
of $\partial D$?

For strictly pseudoconvex domains the question of continuity was
settled by the work of Henkin, Margulis and Vormoor. For the history
of these results see Forstneri\v c~\cite[\S1]{Forst}.
In 1974 Fefferman~\cite{Fefferman} proved that in this case $F$
extends to a smooth diffeomorphism of the closures. Bell and
Ligocka~\cite{BL} and Bell~\cite{Bell} showed how to deduce smooth
extension from regularity of the Bergman projection. In the
pseudoconvex case it suffices that on one of the domains $U=D,G$
the Bergman projection map $C^\infty(\cl U)$ into itself
(Condition~R). This includes domains of finite type
\cite[Theorems~1.3 and~1.4]{Forst}. On the other hand,
Christ~\cite{Christ} showed that Condition~R fails on the worm
domains of Diederich and Forn\ae ss.

We consider the question of continuity without Condition~R or
any restriction on the type of the two boundaries. The estimate
we obtain applies also when both boundaries contain analytic
discs. We do not address smooth extension.

\begin{theorem}\label{thm:main}
Let $D,G\Subset\C^n$, $n\ge2$, be pseudoconvex domains with
$C^\infty$ boundaries. Every biholomorphism $F:D\to G$ extends
to a homeomorphism of $\cl D$ onto $\cl G$. There are constants
$C\ge1$ and $0<\nu<1/2$ such that
\begin{equation}\label{goal}
 C^{-1}\delta_D(z)\le\delta_G(F(z))\le C\delta_D(z)
 \qquad (z\in D).
\end{equation}
Both $F$ and $F^{-1}$ are H\"older continuous of order $\nu$ on
the respective closures. More precisely, for $H:U\to V$ equal
to $F:D\to G$ or $F^{-1}:G\to D$ we have, near $\partial U$,
\begin{equation}\label{eq:goalder}
 |H'(x)v|\le C\big(t^{\nu-1/2}|v_T|+t^{\nu-1}|v_N|\big),
 \qquad t=\delta_U(x),
\end{equation}
where $v_T$ and $v_N$ are the orthogonal projections of $v$ on the
complex tangent space and the complex normal line at the point of
$\partial U$ nearest to $x$.
\end{theorem}

The boundary distance is moreover rigid along complex curves in the
boundary. Let $\alpha_D,\alpha_G$ be the D'Angelo forms of the two
boundaries, defined in Section~\ref{sec:normalcolumns}, and for
$H:U\to V$ as in Theorem~\ref{thm:main} put
\[
 \lambda_H(p)=\liminf_{U\ni x\to p}
                  \frac{\delta_V(H(x))}{\delta_U(x)}
                  \qquad(p\in\partial U).
\]

\begin{theorem}\label{thm:intro2}
Let $g:S\to\C^n$ be a holomorphic map of a connected Riemann surface
with image in $\partial U$. Then $H\circ g$ is holomorphic, the function
$\lambda_H\circ g$ is smooth and positive, and
\[
 d\log(\lambda_H\circ g)=(H\circ g)^*\alpha_V-g^*\alpha_U .
\]
In particular the periods of the two forms on corresponding curves
agree.
\end{theorem}

This is Proposition~\ref{thm:periods}. The number $\lambda_H(p)$ has a
geometric meaning even in the absence of a pointwise limit of the
differential. It is the coefficient of the limiting conormal in mean
square (Proposition~\ref{thm:slope}).

\subsection*{The difficulty}
There is a particular difficulty with the metric argument when the
boundary contains analytic discs. Recall that the exhaustion functions
of Diederich and Forn\ae ss~\cite{DF} and the Hopf lemma give, for
some $\eta>0$,
\[
 c\,\delta_D(z)^{1/\eta}\le\delta_G(F(z))\le C\,\delta_D(z)^\eta ,
 \qquad \delta_U(x)=\dist(x,\partial U).
\]
See Range~\cite[Lemma~3.1]{Range}. Write
\[
 M_G(t)=\sup\big\{1/\kappa_G(w;v):\delta_G(w)\le t,\ |v|=1\big\},
\]
where $\kappa_G$ denotes the Kobayashi--Royden metric. Invariance
and the ball of radius $\delta_D(z)$ about $z$ give
\[
 \delta_D(z)\|F'(z)\|\le M_G(C\delta_D(z)^\eta).
\]
Integrability of $M_G(t)/t$ at zero therefore gives convergence
along the inward normals, uniformly in the initial boundary point.
For a result of this kind for proper mappings see Bharali and
Zimmer~\cite[Theorem~1.5]{BZ}.

If $g:\D\to\partial G$ is holomorphic and $g'(0)\ne0$, let $n$
be the inward unit normal at $g(0)$. For a fixed sufficiently small
$r>0$ the discs $\zeta\mapsto g(r\zeta)+tn$ lie in $G$ for all
small $t>0$. Indeed the scalar product of $n$ with the inward
normal along $g(r\D)$ is bounded below by $1/2$. Consequently
$M_G(t)\ge r|g'(0)|$. The difficulty occurs even if the image of
only one complex normal to $\partial D$ accumulates on such a disc.
The question of the behaviour of boundary discs under a mapping
already having a $C^2$ extension was considered by
Forn\ae ss~\cite{Forn}.

We shall therefore estimate the derivative by using the inverse
mapping as well.

\subsection*{The idea of the proof}
Write $H:U\to V$ for either of the maps $F,F^{-1}$ and $K=H^{-1}$. For
$q\in\partial V$ let $\nu_q$ be the inward unit normal, and consider
the image of the normal at $q$,
\[
 X(r)=K(q+e^{-r}\nu_q),\qquad r\to\infty .
\]
Interior balls give only $|X'(r)|\le C$, which would allow $X$ to have
several limit points. The proof consists of the following six steps.

\smallskip\noindent\emph{Step 1. A corrected logarithm of the distance}
(Sections~\ref{sec:nodisc}--\ref{sec:gcorrection}).
If $n_U(x)$ denotes the inward normal at the boundary point nearest to
$x$, set, for a small fixed $a_0>0$,
\[
 B_H(x)=\int_0^{a_0}\alpha_V\left(\frac{d}{du}
                  H(x+u n_U(x))\right)\,du,\qquad
 Q_H(x)=\log\delta_V(H(x))+B_H(x).
\]
Were $H^*\alpha_V$ closed, $-B_H$ would be a primitive of it up to a
smooth term. In general $dB_H+H^*\alpha_V$ is small on short vectors
of bounded Kobayashi length (Lemma~\ref{normalcorrection}).

\smallskip\noindent\emph{Step 2. An upper bound for the positive part of $Q_H$}
(Sections~\ref{sec:strip12}--\ref{sec:double13}).
Complexifying the inward normal parameter by $t=e^{-z}$ leads
in the limit to a strip of width $\pi$. The first Dirichlet eigenvalue
of its transverse interval is one. This gives the sharp bound
$|Q_H|\le(1+o(1))\log(1/\delta_U)$ on normals. We then show that the
upper bound is never attained asymptotically, and conclude that
$\max(Q_H,0)=o(\log(1/\delta_U))$ (Corollary~\ref{cor:deficit13}).

\smallskip\noindent\emph{Step 3. Comparison of two normal displacements}
(Sections~\ref{sec:fouriernine}--\ref{sec:actionten}).
A point $(x,H(x))$ of the graph can be moved along the complex normal
in $U$ or along the complex normal in $V$. We compare the two
orders of displacement on the projections of the graph. The
change of scale in $U$, for instance, is $e^{B_K(y)-B_K(y')}$ when
$y$ is moved to $y'$ in $V$. Step~2 enters in estimating the
coefficients of the polynomials in Section~\ref{sec:actionten}. The
result is Corollary~\ref{cor:elevenprop}. It is the only statement of
these three sections which is used later.

\smallskip\noindent\emph{Step 4. The principal estimate}
(Section~\ref{sec:iterates12}).
We iterate Step~3 on successively shorter intervals of logarithmic
distance and obtain
\begin{equation}\label{intro:main}
 \delta_V(y)\|K'(y)\|\le C\exp\{-c|Q_H(K(y))|\}.
\end{equation}
With $J(r)=Q_H(X(r))=B_H(X(r))-r$ this gives, for some $\tau>0$,
\[
 |X'(r)|\le Ce^{-c|J(r)|},\qquad
 |J'(r)+1|\le C\big(|X'(r)|^\tau+e^{-r}\big).
\]
Thus as soon as $J$ is sufficiently negative it continues to decrease
at speed at least $1/2$, and $X(r)$ converges exponentially. The only
other possibility is that $J$ remains bounded, that is,
\begin{equation}\label{intro:bad}
                         B_H(X(r))=r+O(1).
\end{equation}

\smallskip\noindent\emph{Step 5. The case \eqref{intro:bad} does not occur}
(Sections~\ref{sec:record13}--\ref{sec:edge13}).
In this case a sequence of the mappings
$\lambda\mapsto K(q+e^{-r}\lambda\nu_q)$ tends to a nonconstant
holomorphic mapping $\Gamma$ of the right half-plane into $\partial U$.
Step~3 expresses $\Gamma(r)$ in terms of $\Gamma(r+it)$ for fixed
$t\ne0$. For a suitable $t$ one can let $r\downarrow0$ in this
relation. This requires polynomial arcs of arbitrarily high contact
with $\partial U$, tangent to $\Gamma$ and with coefficients bounded up
to a subinterval of the imaginary axis. We obtain them in
Section~\ref{sec:jetsn} from Berndtsson's theorem~\cite{BerndtssonN}.
It follows that $\Gamma(r)$ has a limit at zero, which contradicts
\eqref{intro:bad}.

\smallskip\noindent\emph{Step 6. Conclusion}
(Section~\ref{sec:final}).
Now every normal has a limit, and by compactness the exponential
convergence in Step~4 is uniform in $q$. This gives H\"older
continuity. The linear comparison \eqref{goal} follows from a scalar
differential inequality.

\subsection*{Organization}
On a first reading one may take Corollary~\ref{cor:elevenprop} for
granted and pass from Section~\ref{sec:double13} directly to
Section~\ref{sec:iterates12}. Section~\ref{sec:jetsn} is independent of
the mapping $H$ and can be read separately.
Sections~\ref{sec:boundaryjets}--\ref{sec:periods} contain further
properties of the extension and are not used in the proof of
Theorem~\ref{thm:main}. Theorem~\ref{thm:intro2} depends on
Corollary~\ref{cor:bdrymod} and Section~\ref{sec:slope}.

The notation used throughout is collected here.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}l@{\quad}p{0.68\textwidth}@{}}
$H:U\to V$, $K=H^{-1}$ & either of the maps $F$, $h=F^{-1}$, and its inverse\\
$\delta_U(x)$, $-\log\delta_U(x)$ & depth and height of $x$\\
$n_U$, $L_U=n_U^*$, $\nu_p$ & inward normal field, its complex dual row, and
 $n_U(p)$ for $p\in\partial U$\\
$p[t]$, $x[t]$ & $p+t\nu_p$, and $\pi(x)[t]$ with $\pi$ the nearest point projection\\
$\kappa_U$, $k_U$ & the Kobayashi--Royden and Kobayashi--Buseman metrics\\
$\alpha_U$ & D'Angelo form, Section~\ref{sec:normalcolumns}\\
$d_H$, $\Lambda_H$ & $\delta_V\circ H$ and $\delta_U\|H'\|$, Section~\ref{sec:gcorrection}\\
$B_H$, $\xi_H$, $Q_H$ & normal integral, $dB_H+H^*\alpha_V$, and $B_H+\log d_H$\\
$\eta$, $\tau$ & the exponents in \eqref{hopf} and \eqref{transportpower}
\end{tabular}
\end{center}

\section{Boundary distance on analytic discs}\label{sec:nodisc}

Throughout the paper $h=F^{-1}$. In statements which apply equally
to $F$ and $h$ we write $H:U\to V$ for either mapping and
$K$ for its inverse. We shall repeatedly compare the distances
to $\partial U$ of two points of an analytic disc. Here the
loss of a fixed power in \eqref{hopf} would be excessive.
Lemma~\ref{logstable} shows that on every smaller disc the loss
is at most a power of the logarithm. We sometimes call $\delta_U(x)$ the depth of $x$.

We identify $\C^n$ with its underlying real Euclidean space and
denote multiplication by $i$ by $I$. Norms of operators are
Euclidean unless stated otherwise. The positive constants $c,C$
may change at each occurrence. Estimates on compact subsets
of a limiting parameter domain are understood on each fixed
compact subset for all sufficiently small scales. We write
$dA,dV$ for Lebesgue area and volume.

The signed distance $\rho=\rho_U$ is negative inside $U$.
On a neighbourhood of the boundary write
\[
  N=\nabla\rho,\qquad n_U=-N,\qquad
  L_U=n_U^*=-2\partial\rho,\qquad \mathcal S=\nabla^2\rho .
\]
Thus $L_U$ is a complex linear row, $L_U n_U=1$ and
$d\delta_U(v)=\re(L_Uv)$ inside. We write $\nu_p=n_U(p)$
for $p\in\partial U$. We regard the real Hessian both as a
symmetric bilinear form and as a self-adjoint operator.

By the inverse function theorem in normal coordinates and
compactness, the nearest point projection $\pi$ and $\rho$
are smooth on a fixed neighbourhood of the boundary. For $z=p-sN(p)$ there,
$p=\pi(z)$, one has
\begin{equation}\label{distancehessian}
  N(z)=N(p),\qquad \mathcal S(z)=\mathcal S(p)(\mathrm{Id}-s\mathcal S(p))^{-1}.
\end{equation}
Indeed, normal coordinates give the first identity. Its
tangential differential gives the second on the tangent
hyperplane, and $\mathcal S N=0$ follows from $|N|=1$.

A disc velocity at $z$ is a vector $f'(0)$ for a holomorphic
$f:\D\to U$ with $f(0)=z$. We use the Kobayashi--Royden
metric $\kappa_U(z;v)$, the infimum of $a>0$ for which $v/a$
is a disc velocity. This gives invariance under biholomorphisms,
absolute homogeneity and the bound $1/R$ for the metric on
the central derivative of a disc of radius $R$. Interior balls
give $\kappa_U(z;v)\le |v|/\delta_U(z)$. At depth $s$ near the
boundary we also have
\[
     \kappa_U(z;v)\le C\left(
            \frac{|L_U(z)v|}{s}+\frac{|v|}{\sqrt s}\right).
\]
In fact $z+w$ belongs to $U$ if $|L_U(z)w|\le s/4$ and
$|w|\le c\sqrt s$ with $c$ small, by Taylor's formula.
Use the affine disc in direction $v$ satisfying both bounds.
In particular the second term alone suffices on vectors
complex tangent at the nearest boundary point.

We recall the argument of Diederich and Forn\ae ss~\cite{DF}
and Range~\cite[Lemma~3.1]{Range}, since we shall use the particular
defining function in Section~\ref{sec:weightednine}.

We normalize the Levi form by
$4\mathcal L_\rho(z;v)=\mathcal S_z(v,v)+\mathcal S_z(Iv,Iv)$.
On the complex tangent space at a boundary point this form
is nonnegative by pseudoconvexity.

\begin{lemma}\label{n-barrier}
There is a common $0<\eta<1$ such that each $U$ admits a
positive continuous $b_U\asymp\delta_U^\eta$ with $-b_U$
plurisubharmonic on $U$. In particular
\begin{equation}\label{hopf}
 c\,\delta_D(x)^{1/\eta}\le\delta_G(F(x))
                        \le C\,\delta_D(x)^\eta .
\end{equation}
\end{lemma}

\begin{proof}
At depth $s$ put $P=|\partial\rho(z)v|/s$. The length of
the complex normal component of $v$ is $2sP$. Replacing $\mathcal S_z$
by $\mathcal S_{\pi(z)}$ costs $O(s)$ in operator norm by
\eqref{distancehessian}. Dropping the nonnegative tangential
term in the Levi form and bounding all terms containing a
normal component gives
\begin{equation}\label{n-levi}
      s^{-1}\mathcal L_\rho(z;v)\ge-B(|v|^2+P|v|).
\end{equation}
For $b=s^\eta\exp(-\eta A|z|^2)$ differentiate $\log b$
and use \eqref{n-levi} to obtain
\[
 \frac{\mathcal L_{-b}(z;v)}{\eta b}
 \ge P^2-BP|v|+(A-B)|v|^2-\eta(P+A|z|\,|v|)^2 .
\]
Choose $A>B+B^2/4$. The first three terms form a positive
definite quadratic form in $P,|v|$, so boundedness permits
a common small $\eta$ on both domains. The minimum of $b$
and a sufficiently small positive constant is constant
near the inner boundary of this neighbourhood. Extend it by that
constant. The negative of the resulting function is
plurisubharmonic by the maximum property.

By the Hopf lemma applied to $-b_G\circ F$,
$b_G(F(z))\ge c\delta_D(z)$. The constant is uniform, since the
concentric half-balls of a family of interior tangent balls of
fixed radius lie in a compact subset of $D$. This gives the lower
estimate in \eqref{hopf}. Applying it to $h$ gives the upper estimate.

\end{proof}

\begin{lemma}\label{logstable}
Let $g:B(0,R)\subset\C^m\to U$ be holomorphic. Write
$d=\delta_U\circ g$, $d_0=d(0)$ and
$\Lambda(s)=\log(A/s)$ with $A>e\diam U$ fixed. Throughout
the ball,
\begin{equation}\label{eq:depthlarge}
 c\left(\frac{1-|\zeta|/R}{\Lambda(d_0)}\right)^{1/\eta}
 \le\frac{d(\zeta)}{d_0}\le
 C\left(\frac{\Lambda(d_0)}{1-|\zeta|/R}\right)^{1/\eta}.
\end{equation}
For fixed $0<r<1$, uniformly on $|\zeta|\le rR$,
\begin{equation}\label{logosc}
 c\,d_0\Lambda(d_0)^{-1/\eta}\le d(\zeta)
                      \le C\,d_0\Lambda(d_0)^{1/\eta}.
\end{equation}
For every $j\ge1$ and $\epsilon>0$,
\begin{equation}\label{eq:depthjet}
       R^j|D^jd(0)|\le C_{j,\epsilon}\,d_0^{1-\epsilon}
                                \qquad(d_0\text{ small}).
\end{equation}
Here $D^j$ denotes real differentiation. The constants for
the smaller ball may depend on $r,m$.
\end{lemma}

\begin{proof}
Rescale to $R=1$. Restrict first to a complex line through
zero. By boundedness and Cauchy's estimate,
$d(\zeta)\ge d_0/2$ for $|\zeta|\le a=c_0d_0$ with $c_0$
chosen so that $a<1/2$. On $a<|\zeta|<1$ the positive
superharmonic function $b_U\circ g$ dominates
\[
             c\,d_0^\eta\frac{\log|\zeta|}{\log a}
\]
by comparison on the two circles, using the lower limit at
the outer circle. Since $-\log|\zeta|\ge1-|\zeta|$ and
$|\log a|\le C\Lambda(d_0)$, we get the lower bound in
\eqref{eq:depthlarge}, also on the inner disc. To obtain the
upper bound when $d(\zeta)>d_0$, precompose with a disc
automorphism interchanging $0,\zeta$ and use
$\Lambda(d(\zeta))\le\Lambda(d_0)$. This proves both
\eqref{eq:depthlarge} and \eqref{logosc}.

Choose an integer $l>j$ with $j/l<\epsilon$. For $d_0$ small
the half ball maps into this neighbourhood by \eqref{logosc}, so
Cauchy's estimates for $g$ and smoothness of $\rho_U$ bound
$D^ld$ uniformly there. Set $b=d_0^{1/l}$ and let $P$ be
the real Taylor polynomial of $d(b\,\cdot)$ at zero through
degree $l-1$. The remainder on the unit ball is $O_l(b^l)$.
Thus \eqref{logosc} and equivalence of norms on this space
of polynomials give
\[
 b^j|D^jd(0)|=|D^jP(0)|\le C_l\sup_{|\xi|\le1}|P(\xi)|
                     \le C_l' d_0\Lambda(d_0)^{1/\eta}.
\]
Since $d_0^{\epsilon-j/l}\Lambda(d_0)^{1/\eta}$ is bounded,
this proves \eqref{eq:depthjet}.
\end{proof}

In particular, testing the first differential on disc
velocities and using homogeneity yields
\begin{equation}\label{eq:ranklogeps}
 |d\log\delta_U(x)v|\le C_\epsilon\delta_U(x)^{-\epsilon}
                                \kappa_U(x;v)
\end{equation}
near the boundary, for every $\epsilon>0$.

\section{The D'Angelo form on an analytic disc}
\label{sec:normalcolumns}

Consider a holomorphic disc $g$ close to $\partial U$. We shall
associate with it the real one-form
\[
             -d\log(\delta_U\circ g)+g^*\alpha_U .
\]
The two properties of this form that we need are a lower estimate
for its divergence with sharp coefficient and an upper estimate
for its exterior derivative. Both follow from the Levi condition.

On the neighbourhood of the boundary put $T=IN$ and define
\[
    \vartheta=-d\rho\circ I,\qquad
    \alpha_U(v)=\mathcal S(T,Iv).
\]
Since $\vartheta(T)=1$ and
$d\vartheta(v,w)=\mathcal S(w,Iv)-\mathcal S(v,Iw)$, the identity $\mathcal S N=0$
gives $\alpha_U=-\iota_Td\vartheta$. On $\partial U$ this
is the D'Angelo form $-\mathcal L_T\vartheta$ associated
with $\vartheta,T$, with $\mathcal L_T$ denoting the Lie
derivative. For background on these forms and their restriction
to the Levi kernel see Dall'Ara and Mongodi~\cite{DM}.
Reversing the sign of the signed distance leaves $\alpha_U$
unchanged.

At $p\in\partial U$ decompose $v=v_T+v_N$ orthogonally into
its horizontal part in the complex tangent space and its
part in the real plane spanned by $N,T$. Use the same
decomposition along the normal at $p$. On horizontal vectors put
\[
 Q_p(X)=d\vartheta_p(X,IX)
       =\mathcal S_p(X,X)+\mathcal S_p(IX,IX)=4\mathcal L_\rho(p;X)\ge0 .
\]
Write $Q_p(X,Y)$ for its real symmetric polarization.

\begin{lemma}\label{curvature}
Let $f:\D\to U$ be holomorphic, $z=f(0)$,
$\delta=\delta_U(z)$ small, $p=\pi(z)$ and $v=f'(0)$.
Near zero put
\[
 u=-\log(\delta_U\circ f),\qquad \beta=f^*\alpha_U,
                  \qquad Z=du+\beta .
\]
Identifying real forms on the parameter plane with their
coefficient vectors, we have at zero
\begin{equation}\label{corrected}
 \operatorname{div} Z\ge
 |Z|^2+\frac{Q_p(v_T)}{\delta}
             -C\delta\big(|Z|^2+|v|^2\big).
\end{equation}
For every $\epsilon>0$ and every $v$ in the closed convex
hull of disc velocities at $z$,
\begin{equation}\label{eq:sharpvel}
          |v_N|+Q_p(v_T)\le C_\epsilon\delta^{1-\epsilon}.
\end{equation}
In particular,
\begin{equation}\label{smallvel}
 |v_N|\le C\delta^{2/3},\qquad Q_p(v_T)\le C\delta^{1/3}.
\end{equation}
\end{lemma}

\begin{proof}
With $\zeta=x+iy$, the two derivatives of $f$ are $v,Iv$
at zero. Harmonicity gives
\[
 |v_N|=|\nabla(\rho\circ f)(0)|,\qquad
 \Delta(\rho\circ f)(0)=\mathcal S_z(v,v)+\mathcal S_z(Iv,Iv).
\]
The right hand side of the second identity differs from
$Q_p(v_T)$ by $O(\delta|v|^2+|v|\,|v_N|)$, by
\eqref{distancehessian}. Since $|v|$ is uniformly bounded
by Cauchy's estimate, \eqref{eq:depthjet} for $j=1,2$ gives
\eqref{eq:sharpvel}. It extends to the closed convex hull by
continuity and convexity of both terms on the left. Taking
$\epsilon=1/3$ gives \eqref{smallvel}.

For the divergence calculation evaluate $\mathcal S$ at $z$ and put
$M=\mathcal S-I\mathcal S I$. This symmetric operator commutes with $I$, and
$\alpha_U(w)=\langle MN,w\rangle$. In the orthonormal frame
$(N,-T)$ of the normal plane the coefficient pairs of
$\delta\,du$ and $\beta$ are therefore those of $v_N$
and $(Mv)_N$. It follows that
\begin{align*}
 \delta(\Delta u-|du|^2)&=\langle Mv,v\rangle,\\
 \delta(\Delta u-|du|^2-2\langle du,\beta\rangle)
   &=\langle Mv_T,v_T\rangle-\langle Mv_N,v_N\rangle .
\end{align*}
In differentiating $\beta$, terms containing second derivatives
of $f$ cancel by harmonicity. The two derivatives of $\mathcal S$
give $D^3\rho(v,T,Iv)+D^3\rho(Iv,T,-v)=0$.
The derivatives of $T$ are $I\mathcal S v,I\mathcal S(Iv)$, so
\[
 \operatorname{div}\beta
   =2\langle I\mathcal S v,\mathcal S(Iv)\rangle
   =|Mv|^2-|\mathcal S v|^2-|\mathcal S(Iv)|^2 .
\]
Finally \eqref{distancehessian} gives
$\mathcal S_p=\mathcal S-\delta \mathcal S^2+O(\delta^2)$. In particular
\[
 \frac{\langle Mv_T,v_T\rangle}{\delta}
   =\frac{Q_p(v_T)}{\delta}+|\mathcal S v_T|^2+|\mathcal S(Iv_T)|^2
                                    +O(\delta|v|^2).
\]
Adding the preceding formulas and using $|\beta|^2=|(Mv)_N|^2$
yields
\[
 \operatorname{div}Z-|Z|^2
  =\frac{Q_p(v_T)}{\delta}+|(Mv)_T|^2
       +O\big(\delta |v|^2+\delta^{-1}|v_N|^2\big).
\]
Here the difference between the two pairs of Hessian squares
is $O(|v|\,|v_N|)$, absorbed in the indicated error.
Now $|v_N|=\delta |du|\le\delta(|Z|+C|v|)$, which proves
\eqref{corrected}.
\end{proof}

We next estimate the error in treating a pullback of
$\alpha=\alpha_U$ as a closed form. The estimate is uniform
where the Levi rank changes.

\begin{lemma}\label{lem:gaudit}
For horizontal $V,W$ at $p\in\partial U$,
\begin{equation}\label{eq:gauditreal}
 |d\alpha_p(V,W)|\le C\big(\sqrt{Q_p(V)}\,|W|
                                  +|V|\sqrt{Q_p(W)}\big).
\end{equation}
\end{lemma}

\begin{proof}
Use a local smooth unitary frame of the complex tangent
bundle and extend $V,W$ with constant coefficients. All
frame bounds may be chosen uniformly by using finitely
many relatively compact coordinate neighbourhoods. For a field $X$ of this
kind and a unit real tangent vector $E$ to $\partial U$,
\begin{equation}\label{eq:gauditroot}
             |E(Q(X))|\le C |X|\sqrt{Q(X)} .
\end{equation}
In fact, on a boundary curve with initial velocity $E$ and
bounded acceleration the function $q=Q(X)$ is nonnegative,
with $|q''|\le C|X|^2$ on a uniform interval about zero.
Thus $|q'(0)|\le q(0)/a+C a|X|^2$ for every sufficiently
small $a>0$, by Taylor expansion at $\pm a$. For $X\ne0$
take $a$ a fixed small multiple of $\sqrt{q(0)}/|X|$
when $q(0)>0$, and let $a\downarrow0$ when $q(0)=0$.

Cartan's formula gives $d\alpha=-\mathcal L_Td\vartheta$,
where $\mathcal L_T$ is the Lie derivative. In particular
\[
 d\alpha(V,W)=-T(d\vartheta(V,W))
       +d\vartheta([T,V],W)+d\vartheta(V,[T,W]).
\]
For the first term use $d\vartheta(V,W)=-Q(V,IW)$.
After normalizing the two nonzero vectors at $p$, apply
\eqref{eq:gauditroot} to their sum and difference, with
the second vector multiplied by $I$. Polarization and
$\sqrt{Q(X+Y)}\le\sqrt{Q(X)}+\sqrt{Q(Y)}$ give the claimed
bound after restoring their lengths.

Both brackets are tangent to $\partial U$. For horizontal
$X$, $\vartheta([T,X])=-d\vartheta(T,X)=\alpha(X)$.
The characteristic components of the two brackets therefore
contribute $-\alpha(V)\alpha(W)+\alpha(W)\alpha(V)=0$.
Their horizontal components have lengths at most $C|V|,C|W|$,
respectively. Cauchy--Schwarz for the positive semidefinite
form $Q$ bounds the remaining terms by the right hand side
of \eqref{eq:gauditreal}.
\end{proof}

It follows that, for two disc velocities at a point $z$ near
the boundary, or two vectors in their closed convex hull,
\begin{equation}\label{eq:dalphaunit}
             |d\alpha_U(z)(v,w)|\le C\delta_U(z)^{1/6}.
\end{equation}
Indeed, the change to the nearest boundary point costs $O(\delta_U(z))$
by smoothness. Discarding the normal components costs
$O(\delta_U(z)^{2/3})$ by \eqref{smallvel}. The horizontal
terms satisfy the estimate by \eqref{eq:gauditreal}.

Let $g$ be holomorphic on a plane domain, with image in $U$
near the boundary or in $\partial U$. Set $L=L_U\circ g$,
$\omega=g^*\alpha_U$ and $d=\delta_U\circ g$. We use
$d_{\rm ext}$ for exterior differentiation when $d$ denotes
depth. At the centre of any parameter disc of radius $R$,
\begin{equation}\label{eq:disc-row}
 \begin{gathered}
   (\partial_{\bar\zeta}L)n_U(g)=\omega_{\bar\zeta},\\
   R|\partial_{\bar\zeta}L-\omega_{\bar\zeta}L|
              +R^2|d_{\rm ext}\omega|\le C d^{1/6}.
 \end{gathered}
\end{equation}
The first identity is the pullback of the ambient identity
$(\bar\partial L_U)n_U=\alpha_U^{0,1}$. To check it, write
$\zeta=x+iy$, $v=g_x$, $g_y=Iv$. For a fixed vector $Y$
we have $L_UY=-\langle N,Y\rangle+i\langle N,IY\rangle$,
hence
\[
 2(\partial_{\bar\zeta}L)Y=
  -\mathcal S(v,Y)-\mathcal S(Iv,IY)+i\big(\mathcal S(v,IY)-\mathcal S(Iv,Y)\big).
\]
Setting $Y=-N$ gives $\mathcal S(Iv,T)-i\mathcal S(v,T)$, equal to
$\alpha_U(v)+i\alpha_U(Iv)$ for every $v$.

For horizontal $Y$, multiply the displayed formula by $R$
and use \eqref{smallvel} on the disc velocity $Rv$. Replacing
$\mathcal S$ by the Hessian at the nearest boundary point and $Rv$ by $(Rv)_T$
costs $O(d^{2/3}|Y|)$. The resulting expression is
$-Q_p((Rv)_T,Y)+iQ_p((Rv)_T,IY)$, of size at most
$Cd^{1/6}|Y|$ by Cauchy--Schwarz. This proves the bound for
the row, since the error annihilates $n_U(g)$. For the
exterior derivative apply \eqref{eq:dalphaunit} to $Rv,RIv$.
If $g$ takes values in $\partial U$, differentiating
$\rho_U\circ g=0$ once and taking its Laplacian shows that
$v$ is horizontal and $Q_p(v)=0$. Both errors then vanish
by the same calculation and \eqref{eq:gauditreal}. Thus on
a simply connected parameter domain in this boundary case
there is a real primitive $a$ of $\omega$, and $e^{-a}L$
is holomorphic.

For a disc in the interior we construct a holomorphic column
whose real normal pairing is small through first order.
A power bound on the loss of radius will allow the construction
to be used repeatedly.

\begin{lemma}\label{lem:disc-calibration}
Fix $\gamma,B>0$. Suppose $0<t<1$, $g:\D\to U$ is
holomorphic and $\delta_U(g(0))\le B t^\gamma$. For every
sufficiently small fixed $\kappa_0>0$ put $b=t^{\kappa_0}$.
If $t$ is sufficiently small and $e\in\C^n$ satisfies
$|e|\le B$ and $L_U(g(0))e=i$, there is a holomorphic column
$V$ on $(1-b)\D$ with $V(0)=e$ and
\begin{equation}\label{eq:largedisc}
 |V|\le C b^{-C_0},\qquad
 \|\re((L_U\circ g)V)\|_{C^1((1-b)\D)}\le C t^{c_0}.
\end{equation}
The positive constants $C_0,c_0$ can be kept fixed under
subsequent decreases of $\kappa_0$.
\end{lemma}

\begin{proof}
Write $D_j=(1-jb/8)\D$, $1\le j\le8$. In this proof $M$
is a fixed positive exponent that can increase finitely
many times, independently of sufficiently small $\kappa_0$.
On $D_1$ we have $\delta_U\circ g\le C t^{\gamma/2}$ by
\eqref{eq:depthlarge}. Indeed $d\Lambda(d)^{1/\eta}$ is
increasing for small $d>0$, so the upper bound there is
$C t^\gamma b^{-1/\eta}\Lambda(Bt^\gamma)^{1/\eta}$.
Take $\kappa_0<\eta\gamma/2$.

Set $L=L_U\circ g$, $\omega=g^*\alpha_U$ and let $a(\zeta)$
be the integral of $\omega$ on the segment from zero to
$\zeta$. By $|g'(\zeta)|\le C/(1-|\zeta|)$,
$|a|\le C\log(C/b)$ on $D_1$. Differentiating the segment
integral gives
\[
 (da-\omega)_\zeta(v)
       =\int_0^1 r\,(d_{\rm ext}\omega)_{r\zeta}(v,\zeta)\,dr .
\]
On $D_2$, \eqref{eq:disc-row} with $R=b/8$ therefore gives
\[
 |da-\omega|\le C t^{\gamma/12}b^{-2},\qquad
 |\partial_{\bar\zeta}(e^{-a}L)|
                \le C t^{\gamma/12}b^{-M}.
\]

For a bounded plane domain $\Omega$ we use the Cauchy transform
\[
 \mathcal C_\Omega f(\zeta)
      =\frac{1}{\pi}\int_\Omega\frac{f(w)}{\zeta-w}\,dA(w).
\]
It solves $\bar\partial u=f$ in $\Omega$ by the Cauchy--Pompeiu
formula, and its supremum there is at most
$2\diam(\Omega)\sup_\Omega |f|$ by integration of the absolute
kernel. Subtract the transform on $D_2$ of the above row
derivative and add a constant to obtain a holomorphic row
$P$ with
\[
       P(0)=L(0),\qquad
       |P-e^{-a}L|\le C t^{\gamma/12}b^{-M}.
\]
As $e^{\pm a}\le Cb^{-M}$ and $|L|=1$, this error is
less than $e^{-a}/2$ for $\kappa_0$ small enough. Cauchy's
estimate now gives
$|P|+|P|^{-1}+|P'|\le C b^{-M}$ on $D_3$.

We describe the holomorphic right inverse explicitly, since
we will use the same construction on other plane domains.
Set $R=P^*/|P|^2$ and
\[
 \mathcal K=R(\partial_{\bar\zeta}R)^{\mathsf T}
              -(\partial_{\bar\zeta}R)R^{\mathsf T}.
\]
Here the superscript $\mathsf T$ denotes transpose without
conjugation. Since $PR=1$ and $P\partial_{\bar\zeta}R=0$,
$\mathcal KP^{\mathsf T}=-\partial_{\bar\zeta}R$.
The skew matrix $C_1=\mathcal C_{D_3}\mathcal K$ satisfies
$\partial_{\bar\zeta} C_1=\mathcal K$ and $|C_1|\le C b^{-M}$.
Consequently
\[
   W=R+C_1 P^{\mathsf T},\qquad V=iW+(\mathrm{Id}-WP)e
\]
are holomorphic on $D_3$. Skew symmetry gives $PW=1$,
whence $PV=i$ and $V(0)=e$. We have
\[
             |V|\le C b^{-M},\qquad
             |LV-i e^a|\le C t^{\gamma/12}b^{-M}.
\]
In particular the real part of $LV$ has the latter bound.
Its second real derivatives on $D_4$ are bounded by $Cb^{-M}$
by Cauchy's estimates for $g,V$ and smoothness of $L_U$.
First differences on $D_8$ with step $t^{\gamma/24}$
now bound its gradient by $C t^{\gamma/24}b^{-M}$.
Choose $\kappa_0$ small enough that the step fits in the
available margin and all losses in $b$ are absorbed, for
instance with $c_0=\gamma/48$. This proves \eqref{eq:largedisc}.
\end{proof}

\section{Integration along a normal}\label{sec:gcorrection}

Let $d_H=\delta_V\circ H$ and $\Lambda_H(x)=\delta_U(x)\|H'(x)\|$.
By \eqref{hopf}, $H(x)$ is in the domain of definition of $\alpha_V$
when $x$ is sufficiently close to $\partial U$. If $H^*\alpha_V$
were exact, we could subtract a primitive from $\log d_H$.
The next lemma shows how to do this with a remainder which is
small in the directions of interest here. Its proof is the
homotopy formula for the maps $x\mapsto H(x+r n_U(x))$.

\begin{lemma}\label{normalcorrection}
There is a smooth real function $B_H$ near the boundary in $U$
such that for $\xi_H=dB_H+H^*\alpha_V$ and some $0<\tau<1$,
\begin{align}
 |\xi_H(x)v|&\le C|v|^\tau\kappa_U(x;v)^{1-\tau},
                                                     \label{transportpower}\\
 |dB_H(x)v|+|\xi_H(x)v|&\le C\kappa_U(x;v).
                                                     \label{eq:Bunit}
\end{align}
If $\kappa_U(x;v),\kappa_U(x^{\prime};v^{\prime})\le A$, then
\begin{equation}\label{cutofftrace}
 |\xi_H(x)v-\xi_H(x')v'|
          \le C_A(|x-x'|+|v-v'|)^\tau .
\end{equation}
\end{lemma}

\begin{proof}
Choose $a_0>0$ so small that, for $\delta_U(x)<a_0$ and
$0\le r\le a_0$, the point $x+r n_U(x)$ has distance
$\delta_U(x)+r$ from $\partial U$ and its image lies where
$\alpha_V$ is defined. Let
\[
 Y(x,r)=H(x+r n_U(x)),\qquad
 B_H(x)=\int_0^{a_0}\alpha_V(Y_r)\,dr .
\]
The lower endpoint in the derivative of this line integral
contributes $-H^*\alpha_V$. Subtracting that term gives
\begin{equation}\label{eq:gtrans}
 \xi_H(x)v=\alpha_V(Y_xv)|_{r=a_0}
           +\int_0^{a_0}d\alpha_V(Y_xv,Y_r)\,dr .
\end{equation}
Here $Y_x$ is a real differential. The formula follows by
differentiating the integrand and integrating
$\partial_r(\alpha_V(Y_xv))$.

Set $t=\delta_U(x)$ and let $v=g'(0)$ for a disc $g:\D\to U$
centred at $x$. The vector $Y_xv$ has bounded Kobayashi norm,
since it is the derivative at zero of
\[
 \zeta\longmapsto H\big(g(\zeta)+r(n_U(x)+\zeta Dn_U(x)v)\big)
\]
on a uniform smaller disc. Indeed Cauchy's estimate makes
$|g(\zeta)-x|+|\zeta v|$ uniformly small there, so the real
inward pairing of the displacement direction at $g(\zeta)$
is at least $1/2$. Taylor's formula then applies for small
$a_0$. The vector $(t+r)Y_r$ also has bounded Kobayashi norm
by invariance and the interior ball at $x+r n_U(x)$, of
depth $t+r$. Thus \eqref{eq:dalphaunit} and \eqref{hopf} give
\[
 |d\alpha_V(Y_xv,Y_r)|\le C(t+r)^{-1+\eta/6}
                        \le Cr^{-1+\eta/6}.
\]
Omitting $0<r<b$ in \eqref{eq:gtrans} costs at most $Cb^{\eta/6}$.

The truncated form has $C^1$ norm at most $Cb^{-2}$ in
local coordinates up to the boundary. Indeed the first two derivatives of
$Y$ in $x,r$ are $O((t+r)^{-1})$ and $O((t+r)^{-2})$ by
Cauchy's estimates, so the first derivatives of the integrand
are $O((t+r)^{-3})$ on bounded vectors. For two disc velocities
with $\ell=|x-x'|+|v-v'|$ small and positive, take $b=\ell^{1/3}$.
The difference in \eqref{cutofftrace} is at most
$C(b^{-2}\ell+b^{\eta/6})\le C\ell^{\eta/18}$.
The integral bound gives uniform boundedness for larger $\ell$.
This proves \eqref{cutofftrace} with $\tau=\eta/18$ by scaling,
since a vector of Kobayashi norm at most $A>0$ divided by
$2A$ is a disc velocity.
Comparing a disc velocity with zero and rescaling gives
\eqref{transportpower}. Invariance of $\kappa$ and the uniform
Euclidean bound on disc velocities now give \eqref{eq:Bunit}.
By linearity the latter estimate holds also for the norm
defined by the closed convex hull of disc velocities.
\end{proof}

Set $Q_H=B_H+\log d_H$. We have
\[
            |Q_H|+|B_H|\le C(1+|\log\delta_U|).
\]
Indeed the Cauchy bound for the integrand in $B_H$ is
$C/(\delta_U(x)+r)$ and the logarithmic depths are comparable
by \eqref{hopf}. No lower bound for $d_H/\delta_U$ is used
before the proof of Theorem~\ref{thm:main}.
\medskip
\noindent\emph{Example.}
Consider the annulus $g(z)=(0,z)$, $|\log|z|^2|<\mu$, in the boundary
of the smooth worm of Diederich and Forn\ae ss
\cite[Definition~1.2 and Proposition~1.3]{KP}. Near each point of
this annulus the domain is given by
\[
             |w-e^{i\log|z|^2}|^2<1.
\]
Thus $L_U(g(z))=(e^{-i\log|z|^2},0)$. By \eqref{eq:disc-row},
$(g^*\alpha_U)^{0,1}=-i\,d\bar z/\bar z$. Since the form is real,
\[
                 g^*\alpha_U=-2\,d\arg z .
\]
Its period on the positively oriented unit circle is $-4\pi$.
For the identity mapping, on the other hand, $\alpha_U(n_U)=0$
on each normal segment, so that $B_H=0$, $\xi_H=\alpha_U$ and
$Q_H(p[e^{-l}])=-l$. Thus $B_H$ need not be a primitive of
$-H^*\alpha_V$ even locally along the annulus, and it is essential
to retain the remainder in \eqref{eq:gtrans}.

\section{Comparison on the two normals}\label{sec:strip12}

For $p\in\partial U$ and $x$ near $\partial U$ write
\[
 p[t]=p+t\nu_p,\qquad x[t]=\pi_U(x)[t].
\]
The same convention applies in $V$. If $y=H(x)$, the curves
$x[e^{-u}]$ and $K(y[e^{-v}])$ meet at $x$. The first is a
normal to $\partial U$. The second need not even have a limit
as $v\to\infty$ at this stage of the proof. To compare the two,
we shall displace the second curve holomorphically in $U$,
prescribing its distance to $\partial U$ to first order.
The estimate on a strip below will be applied to both curves.

Set $\Sigma=\{z=x+iy:|y|<\pi/2\}$. Throughout these two
sections a statement on rectangles of every fixed smaller
width means that for each fixed $0<d<\pi/2$ it holds
eventually on the indicated real interval times $[-d,d]$.
We allow the functions on these rectangles to vary with the
large parameter.

Fix $\chi\in C^\infty_c(0,1)$, nonnegative of integral one.
For a real form $Z=a\,dx+b\,dy$ set
\[
 J_L(Z)=\frac1L\int_0^1\chi(r)\int_r^{r+L}a(x,0)\,dx\,dr.
\]
Thus we average over a common shift at the two ends of the
interval.

\begin{lemma}\label{lem:ranksharp}
Let $L\to\infty$ and let $Z=Z_L$ be a real $C^1$ one-form on rectangles over
$[-2,L+3]$ of every fixed smaller width. If on each of them
\[
 \operatorname{div} Z\ge(1-o(1))|Z|^2-o(1),\qquad
                       |dZ|=o(1)
\]
uniformly, then $\limsup |J_L(Z)|\le1$.
\end{lemma}

\begin{proof}
Fix $0<d<\pi/2$. Integrate the divergence inequality against
the square of a smooth cutoff which is one on a given unit
interval in $[0,L+1]$ times $[-d,d]$ and is supported in a
fixed enlargement. By Young's inequality the integral of
$|Z|^2$ on each such unit rectangle is at most $C_d$.
Write
\[
 \psi_L(x)=L^{-1}\int_0^1\chi(r){\bf1}_{[r,r+L]}(x)\,dr,
 \qquad A(y)=\int\psi_L(x)a(x,y)\,dx .
\]
The function $\psi_L$ is a probability weight with derivative
$(\chi(x)-\chi(x-L))/L$. The curl bound gives
$A'(y)=-\int\psi_L'(x)b(x,y)\,dx+o(1)$. By Cauchy--Schwarz
on the two end rectangles the integral term has $L^1(-d,d)$
norm $O_d(L^{-1})$. Hence $A(y)=J_L(Z)+o(1)$ uniformly for
$|y|\le d$.

For a real $\varphi\in C^\infty_c(-d,d)$ integrate the
divergence inequality against $\psi_L\varphi^2$. The term
involving $\psi_L'$ is $O_\varphi(L^{-1})$ by the same end
estimates. Completing the square in $b$ yields
\[
 (1-o(1))\iint \psi_L\varphi^2 a^2
       \le (1+o(1))\int|\varphi'|^2+o(1).
\]
By Jensen, $\iint\psi_L\varphi^2 a^2\ge\int\varphi^2 A^2$. It follows
for nonzero tests that
\[
 \limsup |J_L(Z)|^2\le
     \frac{\int|\varphi'|^2}{\int\varphi^2}.
\]
Approximate $\cos y$ in $W^{1,2}_0(-\pi/2,\pi/2)$ by these
tests as $d\uparrow\pi/2$. The quotient tends to one.
\end{proof}

For holomorphic $X$ into $U$ and $Y=H\circ X$ the relevant
form is
\begin{equation}\label{eq:rankZ}
 Z_Y=-d\log(\delta_V\circ Y)+Y^*\alpha_V
       =X^*\xi_H-d(Q_H\circ X).
\end{equation}
Suppose $\delta_U(X)\to0$ uniformly on slightly enlarged
rectangles of every fixed smaller width. By \eqref{hopf} the
same holds for $\delta_V(Y)$. On the smaller rectangles
\eqref{corrected} gives the divergence bound since $|Y'|$
is bounded by Cauchy's estimate. Also $dZ_Y=Y^*d\alpha_V=o(1)$
by \eqref{eq:dalphaunit} on fixed parameter discs.

We use the following observation to remove the shifts
in $J_L$. If the logarithmic depths $-\log\delta_U(X)$
on the real segment including the shifts are at most $A$,
$A\ge2$, those of $Y$ are at most $CA$ by \eqref{hopf}.
Changing either endpoint by at most one on this segment
costs $O(1+\log A)$ in $Q_H\circ X$, by \eqref{logosc}
on a bounded chain of parameter discs for $Y$ and
\eqref{eq:Bunit} for $X$. The integral of $X^*\xi_H$
changes by $O(1)$.

\begin{lemma}\label{lem:tenwedge}
For $p\in\partial U$ set $u(t)=\exp Q_H(p[t])$.
For each $\lambda>0$ there is $t_0>0$ such that uniformly
in $p$, for $0<r,t\le t_0$,
\begin{equation}\label{eq:tenwedge}
 u(r)\ge c_\lambda u(t)(1+|\log t|)^{-C_\lambda}
                  \min\{r/t,t/r\}^{1+\lambda}.
\end{equation}
\end{lemma}

\begin{proof}
Set $A=\min(-\log r,-\log t)$ and $L=|\log(r/t)|$.
For $A\to\infty$ the map
\[
                       X(z)=p+e^{-A-z}\nu_p
\]
is interior on rectangles over $[-3,L+4]$ of every fixed
smaller width. Indeed its depth is
$e^{-A-x}\cos y+O(e^{-2A-2x})$. On the real segment
$[0,L+1]$ the intrinsic speed is bounded and the Euclidean
speed is $e^{-A-x}$. By \eqref{transportpower} the integral
of $|X^*\xi_H|$ there is $O(e^{-\tau A})$.

For all sufficiently large $A$ and $L$ one has
$|J_L(Z_Y)|\le1+\lambda/2$ uniformly, since any contrary
sequence with both parameters tending to infinity contradicts
Lemma~\ref{lem:ranksharp}. By \eqref{eq:rankZ} and the
observation on shifts,
\[
 |\log u(r)-\log u(t)|\le (1+\lambda/2)L+
                             C(1+\log(A+L+2)).
\]
For bounded $L$ the same inequality with an enlarged constant
follows directly by a bounded chain of discs. Since
$\log(A+L+2)\le\log(A+2)+\log(1+L)$, absorb the last logarithm
at cost $(\lambda/2)L+C_\lambda$ and use $A\le|\log t|$.
\end{proof}

We call $l=-\log\delta_U(x)$ the height of $x$. Uniformly for
$p\in\partial U$ and $l,m\in[cT,CT]$ with fixed $0<c<C$,
as $T\to\infty$ we have
\begin{equation}\label{eq:normalincrement}
 \begin{aligned}
 |Q_H(p[e^{-l}])-Q_H(p[e^{-m}])|&\le |l-m|+o(T),\\
 |Q_H(p[e^{-l}])|&\le l+o(T).
 \end{aligned}
\end{equation}
Indeed, use \eqref{eq:tenwedge} in both directions, comparing
also with a fixed small depth depending on $\lambda$. The
excess is at most $\lambda CT+O_\lambda(1+\log T)$ for
each $\lambda>0$. In particular, if $L\asymp T$ and
$Q_H(p[e^{-L}])=L+o(T)$, then
\begin{equation}\label{eq:earlierjoint13}
                Q_H(p[e^{-l}])=l+o(T)
                 \qquad(cT\le l\le L)
\end{equation}
uniformly for each fixed $c>0$.

We shall prescribe the depth of a holomorphic displacement
along the real axis. The prescribed logarithmic height can
vary by an amount comparable to the length of the interval.
A holomorphic factor keeps the corresponding normal row
bounded above and away from zero throughout the construction.

\begin{lemma}\label{lem:displacedstrip}
Let $L\to\infty$, $b-a\asymp L$, and let $W$ be holomorphic
on rectangles over $[a-5,b+6]$ of every fixed smaller width,
with values in $U$. Suppose for
$a\le t\le b$, with fixed $c,C>0$ and $k\in\{-1,1\}$, that
\begin{gather*}
 cL\le s(t)\le CL,\qquad \delta_U(W(t))\le e^{-s(t)-cL},\\
 s(t)=s(a)-k(t-a)-\int_a^t W^*\alpha_U+O(e^{-cL}).
\end{gather*}
Set $W_*(t)=W(t)[e^{-s(t)}]$. Then
\begin{equation}\label{eq:earlymono12}
 \left|Q_H(W_*(b))-Q_H(W_*(a))-\int_a^b W^*\xi_H\right|
                                          \le b-a+o(L).
\end{equation}
More precisely, there are holomorphic $\widehat W$ into $U$
on rectangles over $[a-3,b+4]$ of every fixed smaller width,
with $-\log\delta_U(\widehat W)\asymp L$ there. On $[a,b]$,
for some $c'>0$,
\begin{equation}\label{eq:profilelift}
\begin{aligned}
 &|\widehat W-W|+|\widehat W'-W'|+
           |\widehat W^*\xi_H-W^*\xi_H|\le C e^{-c'L},\\
 &|\log\delta_U(\widehat W)+s|
        +|B_H(\widehat W)-B_H(W_*)|\le C e^{-c'L},\\
 &|Q_H(\widehat W)-Q_H(W_*)|\le C(1+\log L).
\end{aligned}
\end{equation}
No upper bound on the original logarithmic depth is required.
\end{lemma}

\begin{proof}
\emph{Step 1. Preparation.}
Extend $s$ by its endpoint values on the two added intervals.
On $[a,b]$ one has
$|s(t)-s(u)|\le C_1|t-u|+O(e^{-cL})$ by Cauchy's estimate
and the increment formula. For each fixed $d<\pi/2$,
\[
  \delta_U(W(x+iy))\le e^{-s(x)-cL/2}
        \quad(a-9/2\le x\le b+11/2,\ |y|\le d)
\]
eventually, by \eqref{logosc} along a bounded chain of discs
from the real segment. Even when the original
depth is arbitrarily small the upper estimate follows since
$u(1+|\log u|)^B$ is increasing near zero for each fixed $B$.

\smallskip\noindent\emph{Step 2. A holomorphic column with prescribed normal pairing.}
Write $\omega=W^*\alpha_U$ and $\mathcal N=L_U(W)$. On a rectangle
as above integrate $\omega$ from $a$ horizontally to $x$ and
then vertically to $x+iy$, and call the integral $A$. With
$\bar\partial$ denoting the scalar derivative in $\bar z$,
\eqref{eq:disc-row} gives
\[
  dA=\omega+O(e^{-c_1L}),\qquad
  \bar\partial\mathcal N-(\bar\partial A)\mathcal N=O(e^{-c_1L})
\]
for a fixed $c_1>0$. Indeed the first error is bounded by the
vertical integral of $|d\omega|$, and the second is bounded
using the first and the estimate on $\bar\partial\mathcal N$.
We seek a holomorphic column $E$ with
\begin{equation}\label{eq:earlycal12}
 e^{-A}\mathcal N E=1+O(e^{-c_2L}),\qquad |E|\le e^{A+o(L)}
\end{equation}
on the smaller rectangles.

Extend $h_0(x)=A(x,0)$ constantly past the ends of the real
interval. It is uniformly Lipschitz by Cauchy's estimate.
The entire function
\[
 J(z)=\pi^{-1/2}\int_\R e^{-(z-u)^2}h_0(u)\,du
\]
satisfies $|J(x+iy)-h_0(x)|\le C e^{y^2}$, since the normalized
kernel has integral one by analytic continuation and
$|h_0(u)-h_0(x)|\le C|u-x|$. The vertical integral defining $A$
is bounded by $C_d$ on each fixed smaller width. Thus
$|J-A|\le C_d$ there and
\[
     P_0=e^{J-A}\mathcal N,\qquad
     |P_0|+|P_0|^{-1}\le C_d,\qquad
     |\bar\partial P_0|\le C_d e^{-c_1L}.
\]
Subtract the Cauchy transform of $\bar\partial P_0$ to obtain
a holomorphic row $P$ with error $O_d((L+1)e^{-c_1L})$.
On a further smaller rectangle $P$ and its reciprocal norm
are bounded, and $|P'|\le C_d$ by Cauchy's estimate. The skew
matrix construction of Lemma~\ref{lem:disc-calibration}
gives a holomorphic right inverse $R$ with
$|R|\le C_d(L+1)$. Indeed the coefficient of its one Cauchy
transform is bounded by $C_d$ and the diameter is $O(L+1)$.
Taking $E=e^J R$ gives $e^{-A}\mathcal N E=P_0R$ and thus the asserted
pairing.

Here we may start with a fixed width larger than the one
required, leaving fixed intermediate margins horizontally
and vertically in the successive constructions. All constants
depending on widths are then independent of $L$. Taking the
widths to increase to $\pi/2$ sufficiently slowly makes these
constants $e^{o(L)}$ and gives \eqref{eq:earlycal12} with
a fixed $c_2>0$. In particular one choice of columns works
eventually on each fixed smaller width.

\smallskip\noindent\emph{Step 3. The displaced strip.}
Take
\[
              \widehat W(z)=W(z)+e^{-s(a)+k(z-a)} E(z).
\]
Write $\mu(z)=\exp(-s(a)+k(x-a)+A(z))$. On each fixed
smaller width over $[a-3,b+4]$ we have $\mu(z)\asymp_d e^{-s(x)}$.
Indeed $A(x)$ is the prescribed integral on $[a,b]$,
the added real intervals have bounded length, and the change
in $A$ on vertical segments is bounded by Cauchy's estimate.
The real normal pairing of the displacement is
\[
            \mu(z)\big(\cos y+O(e^{-c_2L})\big).
\]
The Taylor error in the depth is at most $\mu(z)^2 e^{o(L)}$.
This proves the assertion about the depths. On $[a,b]$ we have
$\mu(t)=e^{-s(t)}(1+O(e^{-cL}))$, so the original depth
bound gives the estimate for $\log\delta_U(\widehat W)$
in \eqref{eq:profilelift}.

On the real interval the complex normal component of
$\widehat W-W_*$ at $W$ is $O(e^{-s(t)-c_3L})$ for some
$c_3>0$, by the increment formula, the original depth bound
and \eqref{eq:earlycal12}. The tangential component is
$O(e^{-s(t)+o(L)})$. Hence the affine disc centred at $W_*(t)$
with velocity $e^{c_4 L}(\widehat W(t)-W_*(t))$ has depth
comparable to $e^{-s(t)}$ throughout for small fixed $c_4>0$,
by Taylor's formula and constancy of the normal on the normal
segment. The joining segment has exponentially small intrinsic
length, giving the bound on $B_H$ by \eqref{eq:Bunit}.
Apply \eqref{logosc} to the image of this disc, using
\eqref{hopf}, for the bound on $Q_H$. The remaining bounds in
\eqref{eq:profilelift} follow from the exponential smallness of
the displacement on fixed parameter discs, Cauchy's estimate
and \eqref{cutofftrace}.

\smallskip\noindent\emph{Step 4. The bound for $Q_H$.}
Apply Lemma~\ref{lem:ranksharp} on $[a,b]$ to
\eqref{eq:rankZ} with $X=\widehat W$, translating the parameter
by $a$. The change due to the endpoint shifts is $O(1+\log L)$
before division by $b-a$. Using \eqref{eq:profilelift} at
the endpoints and for the integral of $\xi_H$ proves
\eqref{eq:earlymono12}.
\end{proof}

For $y=H(x)$ put $L=-\log\delta_U(x)$ and
$R=-\log\delta_V(y)$, so $L\asymp R$ by \eqref{hopf}.
We say that $Q_H$ has maximal growth along a sequence if
$L\to\infty$ and $Q_H(x)=L+o(L)$.

\begin{proposition}\label{thm:fixed12}
For every $\delta>0$ there is $0<\theta_*<1$ such that
if $Q_K(y)\le(1-\delta)R$, then
\begin{equation}\label{eq:fixed12}
       Q_H(x)\le Q_H(x[e^{-(1-\theta)L}])+o(L)
                         \qquad(0\le\theta\le\theta_*)
\end{equation}
uniformly as $L\to\infty$. Consequently, along any sequence
with $L\to\infty$,
\begin{equation}\label{eq:both13}
       Q_H(x)=L+o(L)\quad\Longleftrightarrow\quad
       Q_K(y)=R+o(R).
\end{equation}
\end{proposition}

\begin{proof}
Set $Y(t)=y[e^{-t}]$, $W(t)=K(Y(t))$ and
$M(t)=-\log\delta_U(W(t))$. By \eqref{hopf} we have
$c_0t\le M(t)\le C_0t$ for all large $t$, with $M(R)=L$.
Prescribe a displacement of $W$ ending at the required height by
\[
 s(t)=(1-\theta)L+B_K(Y(t))-B_K(y)+R-t .
\]
The gap between the old and new heights is
\[
 \Delta(t)=M(t)-s(t)=\theta L-(R-t)+Q_K(y)-Q_K(Y(t)).
\]
Choose $0<r_0<\min(1/2,\delta/4)$ and take
$C_0\theta_*<\min(\delta/4,c_0 r_0/2)$.
By \eqref{eq:normalincrement},
\begin{align*}
 \Delta(r_0R)&\le\theta L-(\delta-2r_0)R+o(R)<0,\\
 \Delta(t)&\le\theta L+o(R)\qquad(r_0R\le t\le R).
\end{align*}
In particular $s(t)\ge c_0r_0R/3$ on this interval.

Consider a sequence with $\theta$ bounded below by a positive
constant. Fix $\varepsilon>0$ so small that
$\Delta(R)=\theta L\ge 2\varepsilon R$. Let $a$ be the last
point in $[r_0R,R]$ with $\Delta(a)=\varepsilon R$. Then
$R-a\asymp R$ since $\Delta(R)-\Delta(a)\le 2(R-a)+o(R)$ by
\eqref{eq:normalincrement}. On $[a,R]$ we have $s\asymp R$
and $\Delta\ge\varepsilon R$.

The holomorphic extension $Y(z)=\pi_V(y)+e^{-z}n_V(y)$
takes values in $V$ on the rectangles needed for
Lemma~\ref{lem:displacedstrip}, by Taylor's formula.
Along the axis the integral of $|Y^*\xi_K|$ is
$O(e^{-\tau a})$ by \eqref{transportpower}. Thus
$dB_K=\xi_K-K^*\alpha_U$ gives
\[
 s(t)-s(a)=-(t-a)-\int_a^t W^*\alpha_U+O(e^{-\tau a}),
\]
as required with $k=1$. In the other direction
$dB_H=\xi_H-H^*\alpha_V$ gives
\[
 \int_a^R W^*\xi_H
      =Q_H(x)-Q_H(W(a))+(R-a)+O(e^{-a}),
\]
since $H\circ W=Y$. The term $R-a$ cancels the loss in
the lower bound of \eqref{eq:earlymono12}. With
$W_*(t)=W(t)[e^{-s(t)}]$ we obtain
\[
 Q_H(W_*(R))-Q_H(x)
 \ge Q_H(W_*(a))-Q_H(W(a))-o(R)
 \ge -\varepsilon R-o(R)
\]
by \eqref{eq:normalincrement}. As $\varepsilon$ is arbitrarily
small, this proves \eqref{eq:fixed12}. For $\theta\to0$
the same conclusion follows from \eqref{eq:normalincrement}
alone, which proves uniformity by subsequences.

If $Q_H(x)=L+o(L)$, a subsequence with $Q_K(y)\le(1-\delta)R$
would give $L\le(1-\theta_*)L+o(L)$ by \eqref{eq:fixed12}
and \eqref{eq:normalincrement}. The upper bound on $Q_K$
in \eqref{eq:normalincrement} now gives one implication in
\eqref{eq:both13}. Interchange the maps for the other.
\end{proof}

\section{Exclusion of maximal growth}\label{sec:double13}

\begin{proposition}\label{thm:double13}
There is a $\delta>0$ such that
\[
           Q_H(x)\le (1-\delta)\log(1/\delta_U(x))
\]
for $x$ sufficiently close to $\partial U$.
\end{proposition}

The idea is as follows. If the assertion fails, there are strips in $U$
along which $Q_H$ grows at the maximal rate. We displace such a strip
first in $U$ and then, after mapping it to $V$, in $V$. We prescribe the
distance to the boundary at one endpoint in each of these operations.
The mean of $-\alpha_U(W')$ increases by at least one each time, which is
impossible by Cauchy's estimate.

By a \emph{family of maximal strips} of length $T\to\infty$ we mean a
sequence of holomorphic maps $W$ into $U$ on rectangles over $[-5,T+6]$
of every fixed smaller width, satisfying uniformly for $0\le t\le T$
\begin{equation}\label{eq:maxstrip}
 M(t)=-\log\delta_U(W(t))\asymp T,\qquad
 Q_H(W(t))=M(t)+o(T).
\end{equation}
All $o(T)$ estimates below are uniform on the indicated
intervals. In particular \eqref{eq:both13} applies uniformly
to such families, since otherwise we could select a violating
sequence of real parameters.
Set $A(t)=-\int_0^t W^*\alpha_U$. Cauchy's estimate gives
$|A'|\le C_1$ with $C_1$ independent of the family.

\begin{lemma}\label{lem:meanincrease}
Let $W$ be a family of maximal strips of length $T$ with
$A(T)\ge mT$ for some $m\ge0$. Then there is a family of maximal
strips, of lengths comparable to $T$, for which the corresponding
mean of $A'$ is at least $m+1$.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{thm:double13}]
By \eqref{eq:normalincrement}, failure of the assertion gives points
$x$ with $L=-\log\delta_U(x)\to\infty$ and $Q_H(x)=L+o(L)$. The
constant maps $W\equiv x$ with $T=L$ form a family of maximal strips
with $A=0$. Applying Lemma~\ref{lem:meanincrease} more than $C_1$ times
we contradict the bound $|A'|\le C_1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:meanincrease}]
\emph{Step 1. Choice of the interval.}
We may arrange that
\[
          M(t)\ge(C_1+10)T,\qquad t+A(t)\ge0
                                     \qquad(0\le t\le T).
\]
Indeed, divide $[0,T]$ into a sufficiently large fixed number
of equal intervals, using the lower bound in \eqref{eq:maxstrip}.
Keep one on which the average of $A'$ is at least $m$.
After translating and denoting the new length again by $T$
this gives the first inequality. Next retain the interval
from a minimum of $t+A(t)$ to the right endpoint.
The total increase of $t+A(t)$ there is at least $(m+1)T$,
so its length is at least $T/(1+C_1)$ and the average of
$A'$ is still at least $m$. Translate again, resetting $A$
to zero at the left endpoint. Both restrictions preserve
\eqref{eq:maxstrip} and the required margins.

\smallskip\noindent\emph{Step 2. The displacement in $U$.}
Fix $0<\sigma<\eta$, with $\eta$ as in \eqref{hopf}. Use
Lemma~\ref{lem:displacedstrip} for both $k=1$ and $k=-1$,
respectively at the heights
\[
                s_+(t)=3T-t+A(t),\qquad
                s_-(t)=\sigma T+t+A(t).
\]
Both are comparable to $T$ and at least $T$ below $M(t)$
by the choice of interval. By \eqref{eq:earlierjoint13},
$Q_H(W(t)[e^{-s_\pm(t)}])=s_\pm(t)+o(T)$ uniformly.
Applying \eqref{eq:earlymono12} on $[0,t]$ when $t\asymp T$
gives
\[
        \left|\int_0^t W^*\xi_H-A(t)+kt\right|\le t+o(T)
                                          \qquad(k=\pm1).
\]
The two signs force $\int_0^t W^*\xi_H=A(t)+o(T)$ uniformly
on $[0,T]$. For $t=o(T)$ this follows from \eqref{eq:Bunit}
and the bound on $|A'|$.

Let $X$ be the holomorphic displacement for $s_-$ on $[0,T]$
and put $Y=H\circ X$. Denote their respective heights by
$L(t),R(t)$. By \eqref{eq:profilelift}, $Q_H(X)=s_-+o(T)$.
Thus \eqref{hopf} and \eqref{eq:both13} give
\begin{equation}\label{eq:firstdispl13}
 \begin{aligned}
 L(t)&=\sigma T+t+A(t)+o(1),\qquad R(t)\asymp T,\\
 B_H(X(t))&=L(t)+R(t)+o(T),\\
 B_K(Y(t))&=L(t)+R(t)+o(T).
 \end{aligned}
\end{equation}
For a subinterval $[u,v]$ write $\Delta f=f(v)-f(u)$ and
$\Delta t=v-u$. By \eqref{eq:profilelift},
$\int_u^v X^*\xi_H=\Delta A+o(T)$ and
$\int_u^v X^*\alpha_U=-\Delta A+o(T)$. Integrating the
identities for $dB_H,dB_K$ therefore gives
\begin{equation}\label{eq:firstforms13}
\begin{aligned}
 \int_u^v Y^*\alpha_V
   &=\Delta A-\Delta L-\Delta R+o(T)=-\Delta R-\Delta t+o(T),\\
 \int_u^v Y^*\xi_K
   &=\Delta L+\Delta R-\Delta A+o(T)=\Delta R+\Delta t+o(T).
\end{aligned}
\end{equation}

\smallskip\noindent\emph{Step 3. The displacement in $V$.}
Set $b=T-3$ and fix a sufficiently small $\varepsilon>0$.
For $0\le t\le b$ prescribe the height
\begin{equation}\label{eq:rchoice13}
 r(t)=R(b)-\varepsilon T+t-b+\int_t^b Y^*\alpha_V
     =R(t)-\varepsilon T-2(b-t)+o(T).
\end{equation}
The first expression gives exactly the increments for $k=-1$.
The second follows from \eqref{eq:firstforms13}. By
\eqref{hopf} and \eqref{eq:firstdispl13},
$R(0)\le\sigma T/\eta+O(1)$ and
$R(b)\ge\eta\sigma T-O(1)$. Hence
$r(0)\le-cT$ and $r(b)\ge 2\varepsilon T$ for all large $T$.
Let $a$ be the last point with $r(a)=\varepsilon T$.
The derivative $r'$ is bounded by Cauchy's estimate for $Y$,
so $a\asymp T$ and $b-a\asymp T$. Throughout $[a,b]$,
\[
                 \varepsilon T\le r(t)\le R(t)-\varepsilon T/2 .
\]
Thus Lemma~\ref{lem:displacedstrip} applies to $Y$ with
$H,K$ interchanged. The rectangles over $[a-5,b+6]$ are
available since $X$ is defined over $[-3,T+4]$.

Write $\widehat Y$ for the displacement,
$\widehat X=K\circ\widehat Y$, and $\widehat R,\widehat L$
for their heights. By \eqref{eq:earlierjoint13},
$Q_K(Y(t)[e^{-r(t)}])=r(t)+o(T)$. Consequently
\eqref{eq:profilelift}, \eqref{hopf} and \eqref{eq:both13} give
\begin{gather*}
 \widehat R=r+o(1),\qquad \widehat L\asymp T,\\
 Q_H(\widehat X)=\widehat L+o(T),\qquad
 B_K(\widehat Y)=\widehat L+r+o(T).
\end{gather*}
Use $\Delta$ now on $[a,b]$. By \eqref{eq:profilelift},
\eqref{eq:firstforms13} and \eqref{eq:rchoice13},
\begin{align*}
 -\int_a^b\widehat X^*\alpha_U
   &=\Delta(B_K\circ\widehat Y)-\int_a^b\widehat Y^*\xi_K\\
   &=\Delta\widehat L+\Delta r-\Delta R-(b-a)+o(T)\\
   &=\Delta\widehat L+(b-a)+o(T).
\end{align*}
At $a$ we have $\widehat L(a)\le\varepsilon T/\eta+O(1)$
by \eqref{hopf}. At $b$, the two heights $r(b),R(b)$ differ
by $\varepsilon T$. On this normal $B_K$ changes by at most
$C\varepsilon T$ by \eqref{eq:Bunit}. Thus \eqref{eq:profilelift}
and \eqref{eq:firstdispl13} yield
\[
 \widehat L(b)\ge L(b)-C\varepsilon T-o(T)
            \ge (m+1+\sigma)T-C\varepsilon T-o(T),
\]
using $A(T)\ge mT$ and $|A'|\le C_1$. Here $C$ is independent
of $\varepsilon$. Choose $\varepsilon$ so small that
$\Delta\widehat L\ge(m+1)T$ for large $T$. The returned
strip therefore satisfies
\[
             -\int_a^b\widehat X^*\alpha_U
                       \ge (m+1)(b-a)+T/2
\]
for large $T$, since $b-a\le T$ and $m\ge0$.
Restrict to $[a+3,b-3]$ to restore the initial margins.
This costs only $O(1)$ in the integral by Cauchy's estimate.
After translation the new strip satisfies \eqref{eq:maxstrip}
with its own length, comparable to $T$, and has average
at least $m+1$. This proves the claimed increase.
\end{proof}

\begin{corollary}\label{cor:deficit13}
For each fixed $0<\theta<1$, uniformly near either boundary,
\[
 Q_H(x)-Q_H\big(x[\delta_U(x)^{1-\theta}]\big)
                         \le \tfrac12\theta\log(1/\delta_U(x)).
\]
In fact $\max(Q_H(x),0)=o(L)$ uniformly as
$L=-\log\delta_U(x)\to\infty$, and whenever $Q_H(x_j)=o(L_j)$
with $L_j=-\log\delta_U(x_j)\to\infty$, for each fixed $0<c<1$
we have
\begin{equation}\label{eq:profilezero}
     \sup_{cL_j\le l\le L_j}|Q_H(x_j[e^{-l}])|/l\longrightarrow0 .
\end{equation}
\end{corollary}

\begin{proof}
By Proposition~\ref{thm:double13} and \eqref{eq:normalincrement}
there exists $\delta>0$ such that $Q_K(y)\le(1-\delta)R$
uniformly for large $R$. Given $0<c<1$, iterate
\eqref{eq:fixed12} along the same normal, multiplying the
height by $1-\theta_*$ at each step and shortening the last
step to reach $l$. A bounded number of steps suffices, so
\[
             Q_H(x)\le Q_H(x[e^{-l}])+o(L)
                         \qquad(cL\le l\le L)
\]
uniformly. Taking $l=(1-\theta)L$ proves the first assertion.
Taking $l=cL$ and using \eqref{eq:normalincrement} gives
$Q_H(x)\le cL+o(L)$ for every $0<c<1$, proving the second.
The last follows by combining this uniform upper estimate
with the displayed inequality.
\end{proof}

\section{Transport along the imaginary normals}\label{sec:fouriernine}

Consider the graph of $F$. A point of the graph can be moved by
following the field $i n_D$ in the first coordinate, or $i n_G$
in the second. To compare the two orders of composition we must
also specify the speed of the second motion after the first.
For this purpose we adjoin two real variables $a,b$. Their
increments are the integrals of the D'Angelo forms along the
two projections of the path. The differential of the resulting
flow is nearly complex linear in the sense of \eqref{eq:ninetransport}.
The cancellation responsible for this fact is displayed in
\eqref{eq:ninephysical}.

Fix a pair $x_0,y_0=F(x_0)$ and keep the two units
$s_D=s=\delta_D(x_0)$ and $s_G=d=\delta_G(y_0)$ fixed
as the points move. By \eqref{hopf}, $|\log d|\asymp|\log s|$.
A bound $s^{-o(1)}$ means a bound by $C_\epsilon s^{-\epsilon}$
for every $\epsilon>0$. We call such a bound moderate.
Here $c$ in $O(s^c)$ is always positive and may decrease. These conventions also apply along sequences $s\to0$.
On $G\times\R^2$ write $p=(y,a,b)$ with projections
$\pr_G(p)=y$, $\pr_D(p)=x=h(y)$, and put
$p_0=(y_0,0,0)$. We control
\begin{equation}\label{eq:weightedlist}
          \delta_D(x)/s,\quad\delta_G(y)/d,\quad e^a,\quad e^b
                     \quad\text{and their reciprocals}.
\end{equation}
Set $P=s^{-\kappa}$ for a small fixed $\kappa>0$. In
Section~\ref{sec:weightednine} we shall stop the construction if
one of the quantities in \eqref{eq:weightedlist} reaches $P$.
In estimating individual factors and their differentials we allow
the larger bounds $s^{-C\kappa-o(1)}$. In such bounds $C$ may increase a
fixed number of times, independently of sufficiently small
$\kappa$. Thus an estimate $O(s^{c-C\kappa-o(1)})$ with $c>0$
independent of $\kappa$ gives an error $O(s^{c/2})$
by first decreasing $\kappa$, then $s$. We fix the number of
additional operations before choosing $\kappa$.

We use the Kobayashi--Buseman metric $k_U(z;\cdot)$, whose closed
unit ball is the closed convex hull of the disc velocities at $z$.
It is a norm, since the set of velocities is circled, bounded and
contains a neighbourhood of zero. It is invariant under
biholomorphisms. Convexification allows us to integrate vectors
at the same point.

If $k_U(z;v)\le1$ and
$u=\delta_U(z)$, we have
\[
 |v|\le C,\qquad |L_U(z)v|+Q_{\pi(z)}(v_T)
                    \le C_\epsilon u^{1-\epsilon}
\]
by \eqref{eq:sharpvel}. Here $v_T$ is the complex tangential
projection at the nearest boundary point. By \eqref{eq:dalphaunit},
\[
 |d\alpha_U(z)(v,w)|\le C u^{1/6}
                       \qquad(k_U(z;v),k_U(z;w)\le1).
\]

For a real tangent vector $V=(v,\dot a,\dot b)$ at $p$ set
\[
 \omega(V)=(\dot a-\alpha_D(h'(y)v),\ \dot b-\alpha_G(v)),
 \qquad \|V\|=k_G(y;v)+s^{-\theta}|\omega(V)|.
\]
Fix $0<\theta<\eta/16$. Write $v^H$ for the lift of $v$ with
$\omega=0$, call this lift horizontal, and put $JV=(iv)^H$.
Thus $\|J\|\le1$. Both projections have bounded
differentials in this norm and carry $J$ to multiplication by $i$.

Let $\Xi_D,\Xi_G$ be the horizontal vector fields determined by
\[
       D\pr_D \Xi_D=i s e^a n_D(x),\qquad
       D\pr_G \Xi_G=i d e^b n_G(y).
\]
We use $\Phi_t^U$ for
the real flow of $\Xi_U$, $U\in\{D,G\}$, and
$(\Phi_t^U)^*V=(D\Phi_t^U)^{-1}V\circ\Phi_t^U$ for pullback.
The depth in $G$ is constant along $\Xi_G$ since $n_G$ is orthogonal to
$i n_G$, and $b$ is constant since $\alpha_G(i n_G)=0$. We summarize the
properties of the two fields.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}
field & prescribed motion & constant & variable integral\\[2pt]
$\Xi_D$ & $x$, with velocity $i s e^a n_D(x)$ & $\delta_D(x)$, $a$ & $\Delta b=\int\alpha_G$\\
$\Xi_G$ & $y$, with velocity $i d e^b n_G(y)$ & $\delta_G(y)$, $b$ & $\Delta a=\int\alpha_D$
\end{tabular}
\end{center}
We prove three lemmas on these flows. The first bounds
\eqref{eq:weightedlist} along a flow, the second says that the flows
are almost isometric and almost commute with $J$, and the third
approximates the conjugates of $\Xi_D$ under the flow of $\Xi_G$ by a
holomorphic function of the time.

\subsection*{Growth on a single normal line}
Suppose that at $p=(y,a,b)$ the list \eqref{eq:weightedlist} is
bounded by $2\le M\le s^{-C\kappa-o(1)}$. Consider first $\Xi_G$. Write
\[
 \begin{gathered}
   z(t)=y+i d e^b t n_G(y),\qquad X(t)=h(z(t)),
                         \qquad l=\delta_G(y)/(d e^b),\\
   a_0(t)=a+B_h(y)-B_h(z(t)).
 \end{gathered}
\]

\begin{lemma}\label{lem:growth}
Let $c_0>0$ be a sufficiently small fixed number.
\begin{enumerate}
\item For $|t|\le 5P$, $\im t\le c_0 l$, the depth ratios
$\delta_D(X(t))/s$, $\delta_G(z(t))/d$, the number $e^{a_0(t)}$ and
their reciprocals are at most
\begin{equation}\label{eq:ninetgrowth}
                  C_1\big(M(1+|\log s|)(1+|t|)\big)^{C_1}.
\end{equation}
Moreover $da_0-X^*\alpha_D=O(s^c)$ there, even after multiplication
by $P$.
\item For real $|t|\le4P$ write $\Phi_t^G(p)=(y_t,a_t,b_t)$. Then
\[
  y_t=z(t)+O((d M t)^2),\qquad a_t=a_0(t)+O(s^c),\qquad b_t=b,
\]
and \eqref{eq:ninetgrowth}, with a larger $C_1$, bounds the list
\eqref{eq:weightedlist} at $\Phi_t^G(p)$.
\end{enumerate}
The same holds for $\Xi_D$ with the roles of the domains interchanged.
Consequently the list stays bounded by $s^{-C'\kappa-o(1)}$ during any
fixed number of these motions, where $C'$ depends on this number and
the initial $C$.
\end{lemma}

\begin{proof}
The depth of $z(t)$ is comparable to $d e^b(l-\im t)$ by Taylor's
formula. To bound the depth ratios, take the disc in the time plane with centre
$-iH_0$ and radius $H_0+l/4$, where
$H_0=C_2(1+|t|)^2(1+M)^2$. Since $M^{-2}\le l\le M^2$,
both $0$ and $t$ have distance at least $cl$ from its circle
if $C_2$ is large and $c_0<1/8$. The whole disc maps into $G$.
Indeed the real inward depth in the linear approximation is
at least $3\delta_G(y)/4$, and
$(d e^b(H_0+l))^2=o(\delta_G(y))$ by \eqref{hopf} for small
$\kappa$. In unit disc coordinates $z_1,z_2$ of the two points,
the identity
\[
 1-|\varphi_{z_1}(z_2)|^2
  =\frac{(1-|z_1|^2)(1-|z_2|^2)}{|1-\overline{z_1}z_2|^2},
 \qquad \varphi_{z_1}(w)=\frac{w-z_1}{1-\overline{z_1}w},
\]
bounds $(1-|\varphi_{z_1}(z_2)|)^{-1}$ by a fixed power of
$CM(1+|t|)$. Apply \eqref{eq:depthlarge} once on this disc
with the first point recentered at zero. This proves
\eqref{eq:ninetgrowth}, also with any fixed larger factor in
place of $5$ in the time range. We take $2c_0<1/8$ so that
the same bounds hold up to $\im t=2c_0 l$.

We turn to $a_0$. The Kobayashi speed of $z$ is at most $C/(l-\im t)\le CM^2$
by interior balls. Hence \eqref{transportpower} gives
\[
       da_0-X^*\alpha_D=-z^*\xi_h
                 =O\big((dM)^\tau (CM^2)^{1-\tau}\big).
\]
This is $O(s^c)$ even after multiplication by $P$.
To bound
$|a_0(t)-a|$ first go to imaginary height $-2(1+|t|)$,
then horizontally, then vertically to $t$. Integrating
$C/(l-\im t')$ along this path and using \eqref{eq:Bunit}
gives $C\log(CM(1+|t|))$. Thus \eqref{eq:ninetgrowth}
also bounds $e^{\pm a_0(t)}$ after increasing its exponent.

Let now $t$ be real, $|t|\le4P$. The depth of $y_t$ and $b_t$ are
constant, and $y_t=z(t)+O((dMt)^2)$ by Taylor's formula.
The remainder estimate also holds for first derivatives in
$(y,b)$. This follows by using $d e^b t$ as the time of the
smooth field $i n_G$. The straight segments joining $z(t)$
to $y_t$ have lengths $O(d^2 s^{-C'\kappa-o(1)})$ and depths
comparable to $\delta_G(y)$. Their images under $h$ have lengths
$O(d s^{-C''\kappa-o(1)})$ by interior balls. The depths of
$h(y_t)$ and $X(t)$ differ by at most logarithmic factors by
\eqref{logosc}. Along the flow the Kobayashi speed of $y_t$
is at most $1/l$. Integrating \eqref{transportpower} gives
\[
     a_t=a+B_h(y)-B_h(y_t)+O(s^c)=a_0(t)+O(s^c).
\]
For the last equality use \eqref{eq:Bunit} on the joining
segment, of Kobayashi length $O(dM^3t^2)$.
This proves the second part. The same proof applies to $\Xi_D$ with the
roles interchanged, and the last assertion follows by iteration.
\end{proof}

\subsection*{Transport of the norm}
\begin{lemma}\label{lem:transport}
Suppose that \eqref{eq:weightedlist} is bounded by $s^{-C\kappa-o(1)}$
at the initial point. For $U\in\{D,G\}$ and $|t|\le4P$ we have
\begin{equation}\label{eq:ninetransport}
    \|D\Phi_t^U V\|=(1+O(s^c))\|V\|,\qquad
    \|(D\Phi_t^U)J-J(D\Phi_t^U)\|\le Cs^c
\end{equation}
with $c>0$ independent of sufficiently small $\kappa$. The same
estimates hold for the composition of any fixed number of these maps.
\end{lemma}

\begin{proof}
It suffices to treat $\Xi_G$. The proof consists of three steps.

\smallskip\noindent\emph{Step 1. The differential on horizontal vectors.}
On horizontal vectors the differential in $G$, up to an error $O(s^c)$ in the norm at $y_t$
for unit data, is the complex linear map
\begin{equation}\label{eq:ninephysical}
 \mathrm{Id}+d e^b t K_y,\qquad
 K_yv=n_G(y)\big(R(v)-iR(iv)\big),\quad
 R(v)=-\re\big((dL_G)_y[v]\,i n_G(y)\big).
\end{equation}
Indeed $L_G Dn_G(v)=-i\alpha_G(iv)$ by the definitions
and the identity $\mathcal S N=0$ of Section~\ref{sec:nodisc}.
Differentiating $L_G n_G=1$ gives $R(v)=\alpha_G(iv)$.
Thus the first variation of the column has normal pairing
\[
  L_G\,i(Dn_G(v)+\alpha_G(v)n_G)
                   =\alpha_G(iv)+i\alpha_G(v)=L_G K_yv .
\]
This is complex linear in $v$. The remaining component is
tangential at $y$. Multiplying by $d e^b t$ costs
$O(\sqrt d\,s^{-C'\kappa-o(1)})$ by tangential balls at $y_t$
and the $O(d M|t|)$ change of the row. The second order
remainder costs $O(d\,s^{-C'\kappa-o(1)})$ by interior balls.

\smallskip\noindent\emph{Step 2. Comparison of unit balls.}
We check that \eqref{eq:ninephysical} sends the $k_G$ unit
ball at $y$ into $1+O(s^c)$ times the unit ball at $y_t$.
For a testing disc $g$ centred at $y$ apply \eqref{eq:largedisc}
with small parameter $\delta_G(y)$, exponent one, radius
loss $\delta_G(y)^{\kappa_0}$ and central value $i n_G(y)$. On this
smaller disc the column $W$ satisfies
\[
 |W|\le d^{-C_0\kappa_0}s^{-C'\kappa-o(1)},\qquad
 \|\re((L_G\circ g)W)\|_{C^1}\le d^{c_0}s^{-C'\kappa-o(1)}
\]
for a fixed $c_0>0$ independent of small $\kappa_0$.
The depth is at least $d^{1+C_1\kappa_0}s^{C'\kappa+o(1)}$
by \eqref{eq:depthlarge}. Translating by $d e^b t W$
and adding the constant $y_t-z(t)$ costs at most
\[
 C\big(d^{1+c_0}+d^{2-2C_0\kappa_0}\big)s^{-C''\kappa-o(1)}
\]
in depth. First take $\kappa_0$ so small that
$C_1\kappa_0<c_0$ and $(2C_0+C_1)\kappa_0<1$, then take
$\kappa$ small by \eqref{hopf}. The translated disc stays
inside $G$ and has centre $y_t$.

For $v=g'(0)$ the two real derivatives of the normal pairing
give
\[
 \begin{aligned}
 \re (L_G(y)W'(0))&=R(v)+O(d^{c_0}s^{-C'\kappa-o(1)}),\\
 \re (iL_G(y)W'(0))&=R(iv)+O(d^{c_0}s^{-C'\kappa-o(1)}).
 \end{aligned}
\]
Thus
$L_G(y)(W'(0)-K_yv)=O(d^{c_0}s^{-C'\kappa-o(1)})$.
The tangential component of this difference is bounded by
$C d^{-C_0\kappa_0}s^{-C'\kappa-o(1)}$ by Cauchy's estimate.
Multiplication by $d e^b t$ thus gives an error $O(s^c)$ in the
norm at $y_t$ as above. Rescaling the testing disc to unit
radius loses a factor $1+O(\delta_G(y)^{\kappa_0})$.
Convexity proves the assertion.

\smallskip\noindent\emph{Step 3. The vertical part.}
For a vertical vector of unit norm, $v=0$ and
$|\dot a|+|\dot b|\le C s^\theta$. The $G$ component of
its image under the differential has $k_G$ norm $O(s^{\theta-C'\kappa-o(1)})$ by the equation on its
own side. Thus the $k_G$ norm of the projected differential on
unit vectors is uniformly bounded along the path. By Cartan's formula, the
derivative of $\omega$ on a transported vector is given by
$(-h^*d\alpha_D,-d\alpha_G)$ on the flow and transported
velocities. The projected flow has speed in $k_G$ at most $C M^2$.
Integration of the curvature bound thus gives
\[
 s^{-\theta}|\omega(D\Phi_t^U V)-\omega(V)|
         \le C s^{\eta/6-\theta-C'\kappa-o(1)}\|V\|
\]
by \eqref{hopf} and \eqref{eq:ninetgrowth}. Adding the estimates for the two components gives
$\|D\Phi_t^G V\|\le(1+Cs^c)\|V\|$. Applying the same inequality
at $\Phi_t^G(p)$ for time $-t$ gives the reverse estimate. The commutator
with $J$ is small by the same vertical estimate and complex
linearity of \eqref{eq:ninephysical}. This proves
\eqref{eq:ninetransport}. The last assertion follows by composition.
\end{proof}

\subsection*{Holomorphic approximation of the conjugates}
For real $|t|\le P$ let
\[
     \Theta_t=(\Phi_t^G)^*\Xi_D,\qquad
     \|\Theta_t\|\le C\big(M(1+|\log s|)(1+|t|)\big)^{C_6}.
\]
The bound follows from \eqref{eq:ninetgrowth}, interior balls
for $\Xi_D$ and reverse transport. Also $s^{-\theta}\omega(\Theta_t)$
is $O(s^c)$ by the last curvature estimate. Write
$(\Theta_t)_y=D\pr_G \Theta_t$ for its component in $G$.
We approximate this component in the fixed norm at $y$, up to a power
of $s$, by a function holomorphic in $t$.

\begin{lemma}\label{lem:holapprox}
There is a holomorphic column $E$ on $|t|<3P/2$, $\im t<c_0 l/2$ with
\begin{equation}\label{eq:columnflow}
         L_D(X(t))E(t)=e^{a_0(t)}+O(s^c),\qquad
                  |E(t)|\le s^{-C_7\kappa-o(1)} .
\end{equation}
Put $c_*=c_0/4$ and, with $K_y$ from \eqref{eq:ninephysical},
\begin{equation}\label{eq:ninehol}
       \mathcal V(t)=(\mathrm{Id}-d e^b t K_y)\,i s F'(X(t))E(t).
\end{equation}
For $|t|\le P$, $\im t\le c_*l$ we have $k_G(y;\mathcal V(t))\le s^{-C'}$ with a
fixed $C'>0$, and on the real axis
\begin{equation}\label{eq:gaugeprop}
      k_G(y;(\Theta_t)_y-\mathcal V(t))+s^{-\theta}|\omega(\Theta_t)|
            \le C s^c\qquad (t\in[-P,P]).
\end{equation}
\end{lemma}

\begin{proof}
On $|t|<2P$, $\im t<c_0 l$, the estimate on $da_0-X^*\alpha_D$
and \eqref{eq:disc-row} on time discs of radius $c\min(P,l)$
give, by \eqref{eq:ninetgrowth},
\[
             \bar\partial(e^{-a_0}L_D(X))=O(s^c).
\]
Here and below the positive exponent may decrease, remaining
independent of sufficiently small $\kappa$. To construct $E$, subtract the Cauchy transform of the last row error
at cost $O(Ps^c)$. The resulting holomorphic row $Q_0$
has norm and reciprocal length at most $s^{-C\kappa-o(1)}$.
Its first derivative on the smaller region has a bound
of the same form by the available margin $c\min(P,l)$.
Apply the holomorphic right inverse construction in
Lemma~\ref{lem:disc-calibration} to $Q_0$ on this smaller
region. The Cauchy transform used there costs at most $CP$
times the supremum of its integrand, so the resulting column
$E$ with $Q_0 E=1$ has the stated bound. The row correction
multiplied by $E$ and $e^{a_0}$ is still $O(s^c)$.
This proves \eqref{eq:columnflow}.

The bound $k_G(y;\mathcal V(t))\le s^{-C'}$ follows from interior balls,
\eqref{eq:ninetgrowth} and \eqref{hopf}. To compare at real $t$,
first work in the norm at $y_t$. On the ball of radius $d^{5/4}$
about $y_t$ the norms are uniformly comparable to this one.
Indeed translate testing discs restricted to half their radii
in both directions, using the lower bound in \eqref{logosc}
and $\delta_G(y_t)=d e^{O(\log M)}$. The holomorphic matrix
$s F'(h(\cdot))$ on this ball thus has norm at most
$s^{-C\kappa-o(1)}$ from Euclidean space to the norm at $y_t$
by invariance, interior balls and \eqref{logosc} applied to $h$.
By Cauchy's estimate, replacing $z(t)$ by $y_t$ in the matrix
costs $O(d^{3/4}s^{-C\kappa-o(1)})$.

By \eqref{eq:columnflow} and the comparisons of paths and
integrals above, the difference
$E(t)-e^{a_t}n_D(h(y_t))$ has complex normal component
$O(s^c)$ at $h(y_t)$. Its tangential component costs at most
$C\sqrt{s}\,s^{-C\kappa-o(1)}$ after applying $sF'(h(y_t))$,
by tangential balls and invariance. To carry these errors from
the norm at $y_t$ to the norm at $y$ apply
\eqref{eq:ninephysical} to the reverse motion. The vector
$\Xi_D$ at $\Phi_t^G(p)$ is horizontal of norm at most
$s^{-C\kappa-o(1)}$, so the error is still a power. The
reverse linear map $\mathrm{Id}-d e^{b_t}tK_{y_t}$ has
bounded norm between the two norms.
Replacing $b_t,K_{y_t}$ by $b,K_y$ in this map costs
$O(d^2 s^{-C\kappa-o(1)})$ in Euclidean operator norm, hence
$O(s^c)$ in the final norm. Together with the estimate for
$\omega(\Theta_t)$ above this proves \eqref{eq:gaugeprop}.
\end{proof}

\section{Cauchy integrals and polynomial approximation}
\label{sec:weightednine}

The holomorphic approximation $\mathcal V$ of the preceding section is
defined on a lower half-disc. To estimate its derivatives by
Cauchy's formula we have to control the integral on the diameter.
The conjugate kernel has no pole in the lower half-disc. Its
integral gives the relation $B=JA+O(s^c)$ below. This relation
allows us to construct a map of a large disc into the graph of
$F$ which satisfies the Cauchy--Riemann equations with a small
error. Cauchy's estimate at the centre of this disc will then
give the required bound for the original kernel.

Let $b_0$ denote any coordinate of $\pr_G$ or $\pr_D$.
The differential $db_0$ has bounded norm and satisfies
$db_0(JV)=i\,db_0(V)$.

We first give the differentiability estimate needed below. The
norm of a pullback is always taken at the initial point. This
convention matters since the norm varies with the point.

\begin{lemma}\label{lem:conjugates}
Fix $\epsilon>0$. Suppose all quantities in \eqref{eq:weightedlist}
are at most $2P$. If $\kappa>0$ is
sufficiently small, depending on $\epsilon$, then
we have, for $t,l,r\in[-P,P]$,
\begin{equation}\label{eq:ninebrackets}
  \|[\Theta_t,\Theta_l]\|+\|[\Theta_r,[\Theta_t,\Theta_l]]\|
       +\|\partial_t \Theta_t\|\le C s^{-\epsilon}.
\end{equation}
The same bound holds for $\Theta_l(\Theta_t b_0)$. For bounded times
and initial point $p_0$, every fixed order time derivative of the
projections of a fixed finite composition of the original flows
is $O(s^{-o(1)})$.
\end{lemma}

\begin{proof}
Consider a pullback of $\Theta_l$ by one or two
flows of $\Theta_t,\Theta_r$ at times in $[-1,1]$. At a fixed initial
point this is a function of the flow times taking values in
a single normed space. Its supremum there is at most
$s^{-C\kappa-o(1)}$ by \eqref{eq:ninetgrowth} and
\eqref{eq:ninetransport}. The same holds for $\Theta_t$ itself
as a function of $t$. For each fixed order $N$ we claim
that the derivatives of these expressions in the fixed norm
are bounded by
\begin{equation}\label{eq:ninecrude}
                        C_N s^{-C_{11}-C_N'\kappa-o(1)} .
\end{equation}
Only the conversion of the final vector from ordinary
coordinates to the initial norm requires the fixed loss
$s^{-C_{11}}$. In fact $C_{11}=2/\eta+1$ suffices by
\eqref{hopf} and the interior ball estimates for $k_G,h'$.
The exponent $C'_N$ can depend on $N$ but is independent
of $\kappa$.

To verify the ordinary coordinate estimates we keep the
scaled displacements as independent variables until after
using Cauchy's estimates. Estimating successive derivatives of
$F$ and $h$ separately would incur a fixed inverse power of
depth at each stage.

\smallskip\noindent\emph{Independent increments.}
Expand each conjugated flow by
\[
       \Phi_z^{\Theta_t}=\Phi_{-t}^G\circ\Phi_z^D\circ\Phi_t^G .
\]
For a finite composition $W$ and a field $\Theta_l$ we use
\[
  W^*\Theta_l(p)=
   \left.\frac{d}{d\tau}\right|_{\tau=0}
             W^{-1}\circ\Phi_\tau^{\Theta_l}\circ W(p).
\]
The right hand side is a time derivative of a composition
that returns to $p$ when $\tau=0$. Thus we first consider finite
compositions of the original motions, with the times
independent. The number of factors is bounded in this step.
For example the two pullbacks and the inserted flow require
at most fifteen elementary motions.

At a prescribed tuple of real times replace the displacement
in the domain $U$ of each factor by a translation
$s_Uw_j$, where the $w_j\in\C^n$ are independent.
Between translations pass to the opposite domain
by $F$ or $h$ as required. The central value of $w_j$ is
the actual displacement divided by $s_U$, of size at most
$s^{-C\kappa-o(1)}$. Both projections of every partial
composition are bounded holomorphic functions of the
increments on a ball about this tuple of radius at least
$s^{C\kappa+o(1)}$.

Here are details of the induction. Take the maximum norm on the
tuple of increments. Let $R\le1$ be a radius already obtained
for the first $j-1$ increments, with $R=1$ initially. Write
$z=z(\mathbf w)$ for the projection on the side $U$ of the next
translation and use a superscript $*$ for central values.
By Lemma~\ref{lem:growth} there is a fixed $A>0$ such that
$|w_j^*|\le P^A$ and both scaled distances at each central point
are between $P^{-A}$ and $P^A$. This follows by absorbing the
fixed powers of $1+|\log s|$ into $P$ for small $s$. We may take
$A$ independent of sufficiently small $\kappa$, since the number
of factors is fixed. On the half ball, \eqref{logosc} gives
\[
  \delta_U(z)/s_U\ge P^{-A-1},\qquad
  |z-z^*|\le C R^{-1}|\mathbf w-\mathbf w^*|.
\]
The second inequality follows from boundedness and Cauchy's
estimate. For the signed distance consider
\[
   E(z,w)=\frac{\rho_U(z+s_U w)-\rho_U(z)}{s_U}.
\]
We have $E(z^*,w_j^*)=0$, since the actual motion preserves
the distance in $U$. In a fixed neighbourhood of the boundary
$|D_z E|\le C|w|$ and $|D_w E|\le C$ by the bounded Hessian.
Take $R'=RP^{-2A-4}$. For the enlarged tuple in the ball of
radius $R'$ the segments in this calculation lie in that
neighbourhood, since $s_U P^A=o(1)$ by \eqref{hopf} and the
choice of $\kappa$. Consequently
\[
       |E(z,w_j)|\le C(P^A R'/R+R')<\tfrac12 P^{-A-1}.
\]
The new endpoint lies in $U$. Its other projection, obtained
by $F$ or $h$, is therefore holomorphic and bounded on the same
ball. After $j$ steps the radius is at least $P^{-j(2A+4)}$.
Cauchy's estimates give bounds $C_N P^{C_N'}$ for derivatives
through order $N$ in the independent variables.

In an actual composition each increment is a smooth function
of the incoming point, its own real parameter and the time.
For instance on the $G$ side, if $\phi_\sigma$ is the flow
of $i n_G$, the increment is
\[
       w_j=i e^b t\int_0^1 n_G(\phi_{\tau d e^b t}(y))\,d\tau .
\]
This expression and its derivatives through fixed order
have bounds $s^{-C_N'\kappa-o(1)}$. In particular the
division by $d$ has introduced no fixed inverse power.
Use the bounds for the holomorphic functions of the
increments, substituting the actual $w_j$ successively.
At each step the other real parameter is obtained by
integrating $\alpha$ on the opposite path. For
its derivatives apply the same estimates with the last
time replaced by $\tau t$, $0\le\tau\le1$, using also
one derivative in $\tau$. The earlier increments are
independent of $\tau$, so they still require only $N$
derivatives. Induction over the fixed number
of factors bounds all ordinary derivatives through order
$N$ by $s^{-C_N'\kappa-o(1)}$ after increasing $C_N'$.

\smallskip\noindent\emph{Conversion to the initial norm.}
Taking one more derivative for the inserted flow and
converting to the initial norm gives \eqref{eq:ninecrude}.
For bounded times and initial point $p_0$,
\eqref{eq:ninetgrowth} gives a bound $s^{-o(1)}$ at each of the
finitely many intermediate points. The proof with independent
increments then gives radii $s^{o(1)}$ and the asserted derivative
estimates for the projections, without conversion to the initial norm.

\smallskip\noindent\emph{Interpolation.}
Set $\rho=s^{\epsilon/4}$.
For a derivative of order $j=1,2$ of one of the preceding
expressions $W$ in the fixed norm, the bound is
\[
 C_N\left(\rho^{-j}\sup\|W\|
          +\rho^{N-j}s^{-C_{11}-C'_N\kappa-o(1)}\right).
\]
Indeed interpolate the Taylor polynomial of degree $N-1$ on
a time interval of length $\rho$ and apply the estimate of
order $N$ to the remainder. The estimate holds also on a
one-sided interval. Use polarization for mixed derivatives
at the centre of a time cube, and duality in the fixed norm.
Choose $N$ with $\epsilon(N-2)/4>C_{11}+2$. Take $\kappa$
so small that $C_N'\kappa<1$ and the losses $C\kappa$ in
the undifferentiated bounds are less than $\epsilon/4$.
The second term is then $O(s)$, and the first is
$O(s^{-\epsilon})$. Differentiation of a pullback at zero
gives the Lie derivative $\mathcal L_X V=[X,V]$. One
derivative, or two successive derivatives for the nested
bracket, now gives \eqref{eq:ninebrackets}. For $\Theta_l(\Theta_t b_0)$
take the mixed derivative at zero of $b_0$ after the two
conjugated flows. Use the ordinary derivative estimate of
order two, decreasing $\kappa$ so that $C'_2\kappa<\epsilon/2$.

\end{proof}

\subsection*{Averages of the conjugated fields}
Take $\kappa$ sufficiently small and let $C_6,C'$ be the exponents in
the bounds for $\Theta_t,\mathcal V$ above. We fix a constant $C$ and call a complex
weight $\chi$ on $[-P,P]$ \emph{admissible} if
\begin{equation}\label{eq:admissible}
   \int_{-P}^P |\chi(t)|(1+|t|)^{C_6}\,dt\le C
\end{equation}
and the conjugate of $\chi$ on the diameter extends holomorphically
across the closed lower half-disc of radius $P$ with modulus
at most $C s^{C'+1}/P$ on the semicircle.
With coefficients held fixed as the point varies, put
\begin{equation}\label{eq:ninepair}
  A=\int_{-P}^P 2\re \chi(t)\,\Theta_t\,dt,\qquad
  B=-\int_{-P}^P 2\im \chi(t)\,\Theta_t\,dt .
\end{equation}

\begin{lemma}\label{lem:pair}
Wherever the quantities in \eqref{eq:weightedlist} are at most
$2P$, we have $\|B-JA\|\le Cs^c$ for some $c>0$, uniformly for
admissible weights.
\end{lemma}

\begin{proof}
In coordinates the signs in \eqref{eq:ninepair} give
\[
 A_y+iB_y=2\int_{-P}^P\overline{\chi(t)}(\Theta_t)_y\,dt
         =2\int_{-P}^P\overline{\chi(t)}\mathcal V(t)\,dt+O(s^c)
\]
in the fixed norm by \eqref{eq:gaugeprop}. Closing downwards
and using the semicircle bound shows that the last integral
has norm $O(s)$. The estimate for the vertical defect in
\eqref{eq:gaugeprop} now gives the assertion. More explicitly, $A_y+iB_y$
small implies $B_y-iA_y$ small by multiplication by $-i$,
and the remaining component of $B-JA$ is $\omega(B)$.
\end{proof}

There are two further issues. One has to control the differential
of the products of flows used to integrate the two fields and to
show that the resulting map exists on a large disc. Both conditions
are necessary for the argument below. For instance, on $\D$ the
complete fields $(1-|z|^2)\partial_x$ and $(1-|z|^2)\partial_y$
are related by the usual complex structure and have bounded
iterated brackets of each fixed order. The first field has length
one at the origin.

\begin{proposition}\label{prop:testfield}
For some $c'>0$ we have
\[
                 |db_0(A)(p_0)|\le C s^{c'}
\]
uniformly for all admissible weights and coordinates $b_0$.
\end{proposition}

The proof consists of two lemmas. In the first we approximate
the flows of $A,B$ by products of flows of the $\Theta_t$ and estimate the
differentials of these products. In the second we continue the
resulting map to large discs.

\subsection*{The approximate holomorphic disc}
We use a parameter $\sigma>0$ chosen
so that $\theta$ and the exponents in \eqref{eq:ninetransport},
\eqref{eq:gaugeprop} and Lemma~\ref{lem:pair}
all exceed $100\sigma$. This is possible uniformly for small
$\kappa$. Fix $0<\epsilon<\sigma/100$ and then take
$\kappa<\min(\sigma/100,\eta/4)$ small enough for
Lemma~\ref{lem:conjugates}. In particular the order $N$ in the
interpolation argument is chosen before $\kappa$. The exponent
$\lambda$ specifying the final radius will be chosen last.
The reason for the separation of these exponents is that a step
of length $s^{10\sigma}$ will consist of $O(Ps^{-20\sigma})$
flows. The errors in \eqref{eq:ninetransport} must remain small
after summation over all steps.

Replace the integrals defining $A,B$ by sums on a
partition of mesh at most $s^{20\sigma}$ using
$O(P s^{-20\sigma})$ intervals and the exact integrals
of the weights as coefficients. In particular these
coefficients do not depend on the initial point. Use the same letters for the two sums until the end of the
proof of Proposition~\ref{prop:testfield}. By \eqref{eq:ninebrackets} with
$\epsilon<\sigma/100$ the error is $O(s^{18\sigma})$.
Indeed the total absolute sum of coefficients is bounded
by $4\int|\chi|$, and only $\Theta_t$ is sampled. No derivative of
$\chi$ occurs.
Consequently the discretized fields satisfy
\[
           \|B-JA\|\le Cs^{18\sigma}.
\]

Write the two sums as $A=\sum_j a_j \Theta_{t_j}$ and
$B=\sum_j b_j \Theta_{t_j}$. A step $P_t$ performs in succession
the flows of $\Theta_{t_j}$ with times $ta_j$. Define $Q_t$ with
$tb_j$ in place of $ta_j$. The step size is at most
$h_0=s^{10\sigma}$. For a longer positive or negative time $u$
write $u=n\,\operatorname{sgn}(u)h_0+t$, with $n\ge0$ integral,
$|t|<h_0$ and $tu\ge0$. Use $n$ full steps with the indicated
sign followed by $P_t$. Denote the result by $P_u$, and
similarly define $Q_v$. These maps depend continuously and
piecewise smoothly on time. No group law is used. Put
\[
                    Z(u,v)=Q_v P_u p_0 .
\]

Suppose the quantities in \eqref{eq:weightedlist} are at most $P$
at the start of a step. To control the endpoints within the step,
stop the product of conjugated flows if one of these quantities
reaches $2P$, also testing at partial times of
each factor. Until that stop each factor has speed at most
$s^{-C\kappa-o(1)}$ in the lifted norm. This follows from
the bound for $\Theta_t$, with the enlarged ranges on its internal
$\Xi_G,\Xi_D,\Xi_G$ motions supplied by \eqref{eq:ninetgrowth}. The total
absolute time is $O(h_0)$. Thus the real parameters and the
logarithms of both depths change by $o(1)$, by the definition
of $\omega$ and \eqref{eq:sharpvel}, taking $C\kappa<\sigma$.
This excludes the stop. Only the internal motions require the
larger bounds $s^{-C'\kappa-o(1)}$.

The following observation explains why the number of terms in
the two sums entails no loss in estimating the brackets.

\begin{flowlemma}
Let $X_1,\ldots,X_m$ be smooth real vector fields on a manifold
with a norm on each tangent space. Write $A=\sum a_jX_j$,
$S=\sum|a_j|$ for constant real coefficients, and set
$R_0=\mathrm{Id}$, $R_j=\Phi^{X_j}_{ta_j}\circ R_{j-1}$,
$R=R_m$. Suppose that along this path at a given point all first
and double brackets of the $X_j$ have norm at most $M$, and that
the inverse differentials of all partial products, including
partial times of the last factor, have norm at most $K$. Then
\[
 \|R^*A-A\|\le K M S^3 t^2,\qquad
 \|(DR)^{-1}\partial_t R-A\|\le K M S^2 |t|.
\]
\end{flowlemma}

\begin{proof}
For any field $Y$, integration of the Lie derivative gives
\[
 R^*Y-Y=\sum_j\int_0^{ta_j}
 R_{j-1}^*(\Phi^{X_j}_r)^*[X_j,Y]\,dr .
\]
This identity holds also for any partial product. For $Y=A$
replace each transported bracket by its initial value. The error
in the integrand is at most $K M S^2|t|$ by the same identity
applied to $[X_j,A]$ along the part already traversed.
The initial terms sum to $t[A,A]=0$. This proves the first bound.
For the second use
\[
 (DR)^{-1}\partial_t R=\sum_j a_j R_{j-1}^*X_j
\]
and apply the integral identity to each $X_j$.
\end{proof}

\begin{lemma}\label{lem:products}
On every disc centred at zero of radius at most $P$ on which
$Z$ is defined and the quantities in \eqref{eq:weightedlist} are at
most $P$, we have, off the subdivision lines,
\begin{equation}\label{eq:ninedisc}
 \|Z_v-JZ_u\|\le Cs^{3\sigma},\qquad
 \|Z_u\|+\|Z_v\|\le C(1+|\log s|)^C.
\end{equation}
Moreover
$\|Z_u(u,0)-A(Z(u,0))\|\le Cs^{3\sigma}$ along the real diameter.
\end{lemma}

\begin{proof}
\emph{Step 1. The differential of a product.} The number of
steps is $O((1+|u|+|v|)s^{-10\sigma})$, each with at most
$CPs^{-20\sigma}$ factors. By \eqref{eq:ninetransport} applied
to the three motions of each conjugated flow, the distortion
in either direction for the entire product or any part of it is
bounded by
\[
(1+Cs^{100\sigma})^{C s^{-30\sigma-2\kappa}}\le 2 .
\]
This bound concerns the differential from the norm at the
initial point of the product to the norm at its final point,
and its inverse.
Telescoping the commutator with $J$ along the product
and using the same bounds on both sides of each factor
gives
\[
           \|DQ_v\,J-J\,DQ_v\|\le Cs^{60\sigma}.
\]

\smallskip\noindent\emph{Step 2. A single step.}
Apply the lemma on products of flows with $X_j=\Theta_{t_j}$,
$S\le 4\int|\chi|$, $K=2$ and $M=Cs^{-\epsilon}$ by
\eqref{eq:ninebrackets}. For $|t|\le h_0$ this gives
\[
 P_t^*A=A+O(t^2 s^{-\epsilon}),\qquad
 (DP_t)^{-1}\partial_t P_t=A+O(|t|s^{-\epsilon}).
\]
The same formulas apply to $Q_t$ with $B$.

\smallskip\noindent\emph{Step 3. Summation.}
Summing the first estimate over steps costs at most
$C(1+|u|+|v|)h_0s^{-\epsilon}=O(s^{8\sigma})$. Only the last
partial step is differentiated. Pulling its derivative back
through the full steps therefore gives
\[
 \begin{aligned}
 P_u^*A&=A+O(s^{8\sigma}),&
 (DP_u)^{-1}\partial_u P_u&=A+O(s^{8\sigma}),\\
 Q_v^*B&=B+O(s^{8\sigma}),&
 (DQ_v)^{-1}\partial_v Q_v&=B+O(s^{8\sigma}).
 \end{aligned}
\]
In particular $\partial_u P_u(p_0)=A(p')+O(s^{8\sigma})$ at
$p'=P_u(p_0)$, proving the real diameter estimate. The
weighted integral bound, the estimate on $\Theta_t$ with $M=2$
and the quadrature error give $\|A(p_0)\|\le C(1+|\log s|)^C$.
The same bound holds at $p'$ by transport through $P_u$. Now
\[
   Z_u=DQ_v(p')A(p')+O(s^{8\sigma}),\qquad
   Z_v=DQ_v(p')B(p')+O(s^{8\sigma}).
\]
Use the bound on $B-JA$ at $p'$ and the commutator estimate
for $DQ_v$ to obtain \eqref{eq:ninedisc}.
\end{proof}

In particular the components $Y$ of $Z$ and $X=h(Y)$
satisfy
\begin{equation}\label{eq:ninecr}
 k_G(Y;Y_v-iY_u)+k_D(X;X_v-iX_u)\le C s^{2\sigma}.
\end{equation}
The derivatives of the two real parameters agree with
the pullbacks of the respective forms to the same accuracy,
since $|\omega(V)|\le s^\theta\|V\|$ and $\theta>100\sigma$.

\subsection*{Continuation to large discs}
\begin{lemma}\label{lem:largedisc}
There exists $0<\lambda<\kappa$ such that for all sufficiently
small $s$ the map $Z$ is defined on the closed disc of radius
$L=s^{-\lambda}$, with all quantities in \eqref{eq:weightedlist}
less than $P$. In particular \eqref{eq:ninedisc} and
\eqref{eq:ninecr} hold there off the subdivision lines.
\end{lemma}

\begin{proof}
\emph{Step 1. Gradient bounds.}
Take $0<\lambda<\kappa$ and let $L=s^{-\lambda}$. We first
work on a closed disc of radius $R\le L$ on which the assumptions
of Lemma~\ref{lem:products} hold. For $Y_D=X$, $Y_G=Y$ we then have
\[
          s_U^2\le\delta_U(Y_U)\le s_U^{1/2}
\]
by \eqref{hopf}, taking $\kappa<\eta/4$. The gradients of
$\log\delta_U(Y_U)$ and of $a,b$, and the ordinary speeds of
both projections, are bounded by $M=L$ for small $s$. Indeed,
apply \eqref{eq:ranklogeps} on the convex hull of disc velocities
with exponent $\eta\lambda/8$. The loss is at most
$C_\lambda s^{-\lambda/4}$, which together with the logarithmic
factor in \eqref{eq:ninedisc} is less than $L$ for small $s$.
For the real parameters use the definition of $\omega$.
Only the threshold for $s$ in these bounds depends on $\lambda$.

\smallskip\noindent\emph{Step 2. The depths.}
We first control the depths on any closed disc of radius
$R\le L$ under the assumed bounds. The
depth estimate will use the smooth plurisuperharmonic
barrier only near the boundary. Put
\[
 \beta=s_U^{-\eta}\delta_U(Y_U)^\eta
                 \exp(-\eta C_0 |Y_U|^2),\qquad Y_D=X,\quad Y_G=Y ,
\]
where $C_0$ is the constant denoted by $A$ in the proof of
Lemma~\ref{n-barrier}.
Treat each side separately. Then
\begin{equation}\label{eq:ninesuper}
             \Delta \beta\le e+\operatorname{div} E,
                       \qquad |e|+|E|\le s^{\sigma}
\end{equation}
in distributions. To check this let $\psi$ denote the
same function of the variable before composition
and use $d^c\psi=-d\psi\circ i$. We have $\psi\le CP^\eta$.
In the norm $k_U$ the first differential and the form
$dd^c\psi$ have norm at most $P^{\eta}s^{-o(1)}$.
Indeed, write $\delta=\delta_U$ at
the point of evaluation. By \eqref{eq:sharpvel},
$|d\delta(v)|+|d^c\delta(v)|\le C_\epsilon\delta^{1-\epsilon}$
for each unit vector. Also
\[
  |dd^c\delta(v,w)|\le C_\epsilon\delta^{1-\epsilon}
\]
on pairs of such vectors. To see this, discard their normal
components, change the Hessian to that at the nearest boundary point at
cost $O(\delta)$, and apply Levi Cauchy--Schwarz on the
complex tangent space using \eqref{eq:sharpvel}. Thus
$d\log\psi$ and $dd^c\log\psi$ on unit data are bounded by
$C_\epsilon\delta^{-2\epsilon}$ for every $\epsilon>0$.
This proves the assertion by differentiation and \eqref{hopf}.

The form $d^c \beta-Y_U^*d^c\psi$ has small coefficients by
\eqref{eq:ninecr}. The two-form $Y_U^*dd^c\psi$ evaluated
on the coordinate pair is nonpositive up to a small
error, by replacing $(Y_U)_v$ by $i(Y_U)_u$ and using
plurisuperharmonicity of $\psi$. Each error is
$O(s^{2\sigma-\eta\kappa-o(1)})$ by
\eqref{eq:ninedisc}--\eqref{eq:ninecr}, hence at most $s^\sigma$.
The identity
$d_{\rm ext}(Y_U^*d^c\psi)=Y_U^*dd^c\psi$ holds across
subdivision lines by the matching tangential traces of the
pullback. A possible jump of $d^c\beta$ is included in
$\operatorname{div} E$. More precisely, if
$d^c\beta-Y_U^*d^c\psi=A_1\,du+A_2\,dv$, then
$E=(A_2,-A_1)$. The distributional divergence accounts for
the entire exterior derivative of this difference.

Consequently $\beta$ differs from a positive superharmonic
function by $O(s^{\sigma/2})$ on the disc. Indeed extend the
errors by zero, take the logarithmic potential of the
first and the gradient kernel for the second, and subtract
these potentials. Their suprema are $O(s^{\sigma}(1+L)^3)$
by local integrability, hence $O(s^{\sigma/2})$ since
$\lambda<\kappa<\sigma/100$. Add a constant of the same size
for positivity. Call the resulting function $\beta_1$.
At zero $\beta_1$ is between fixed positive constants, and
on the disc $|\nabla\log \beta|\le C M$. For $R<1/M$ the
logarithmic gradient already suffices. Otherwise put
$r=1/(10M)$. On the circle of radius $r$ the lower
bound for $\beta_1$ is a fixed positive number. Comparison
on the annulus with the harmonic function proportional
to $\log(R/|z|)/\log(R/r)$ gives on $|z|\le R-r$ a
lower bound $c r/(R\log(R/r))$. This is at least $c'L^{-3}$
since $M=L$. As $3\lambda<\sigma/2$, the bound transfers, up to a
constant factor, to $\beta$ and then to the outermost layer by the logarithmic
gradient estimate. For the upper bound integrate $\beta_1$
over the disc by the supermean inequality at zero.
On a ball of radius $r$ intersected with this disc, $\beta$
is comparable to its value at the centre, so
$\beta\le C R^2/r^2$ throughout. These estimates put the
depth ratios and their reciprocals below a fixed power
of $C(1+L)M$, independently of the assumed ranges.

\smallskip\noindent\emph{Step 3. The real parameters.}
For the two real parameters, the Cauchy transform of the ordinary
$\bar\partial$ errors in \eqref{eq:ninecr} gives bounded
holomorphic approximations to $X,Y$ on the disc with
uniform error $O(Ls^{2\sigma})$. Along each radius up to
distance $r$ from the outer circle the length of the
holomorphic comparison path is $O(1+\log(R/r))$ by
Cauchy's estimate. Its integral of $\alpha$ differs
from the actual one by $O(L^3s^{2\sigma})=o(1)$ by Stokes' formula on
the straight homotopy, since the actual length is
at most $ML$ and the forms are smooth on neighbourhoods of the
boundaries. The remaining piece costs $O(1)$ directly.
Thus $|a|+|b|\le C(1+\log(10LM))$,
also for $R<1/M$ by direct integration. Here $a=b=0$ at the
centre and the integrated errors in the real parameter
derivatives cost $O(Ls^{2\sigma})$.
On radii contained in subdivision lines the same integral
bounds hold using the matching tangential derivatives.

\smallskip\noindent\emph{Step 4. Continuation.}
We have proved that all quantities in \eqref{eq:weightedlist}
are bounded by $C L^{B_0}$, with $B_0\ge1$ independent of $\lambda$.
Indeed the two bounds for $\beta$ are $c L^{-3}$ and $C L^4$,
and the integral estimate in Step~3 is at most $C(1+\log L)$.
Now fix $\lambda=\kappa/(2B_0)$. Since $C L^{B_0}=C P^{1/2}<P/2$
for small $s$, no first contact with $P$ is possible.
More explicitly, the prefixes needed for $(u,v)$ are
evaluated at points along the two coordinate segments
from zero through $(u,0)$ to $(u,v)$ inside the same
disc. Partial-step endpoints have the additional margin
proved above. As long as these bounds hold the finite
products continue locally, by smooth dependence of the
flows, including at a step boundary by continuity and
the next partial-step formula. Compactness at each
fixed $s$ therefore gives the construction through
radius $L$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:testfield}]
Take $L=s^{-\lambda}$ from Lemma~\ref{lem:largedisc} and
let $f(u+iv)=b_0(Z(u,v))$.
The function is bounded. By \eqref{eq:ninedisc} and the
identity $db_0\circ J=i\,db_0$, it satisfies
$|\bar\partial f|\le C s^{2\sigma}$, also in distributions
since the values agree on the subdivision lines.
Subtracting the Cauchy transform gives a holomorphic function
$f_0$ on this disc with
\[
       \|f-f_0\|_\infty\le C Ls^{2\sigma},\qquad
       |f_0'(0)|\le C/L,\qquad
       \sup_{|z|\le1/2}|f_0''(z)|\le C .
\]

We use a difference quotient to recover the desired derivative.
On the positive real segment of length $\rho=s^{\sigma}$,
the derivative of $f$ differs from $db_0(A)(Z)$ by
$O(s^{3\sigma})$ off the step endpoints. To estimate the
variation of $db_0(A)$ along this segment, follow the
individual factors of each full and partial step from
$p_0$. The variation along any such factor is at most
its absolute time times $Cs^{-\epsilon}$ by the estimate
for $\Theta_l(\Theta_t b_0)$ and the bound on $\sum_j|a_j|$.
The total absolute time is at most $C\rho$. Consequently
\[
 |db_0(A)(p_0)|\le C\big(L^{-1}+\rho
         +\rho^{-1}Ls^{2\sigma}+s^{3\sigma}+\rho s^{-\epsilon}\big)
       \le C/L+O(s^{\sigma/2}).
\]
The same estimate holds for the original integral $A$ by
the $O(s^{18\sigma})$ quadrature error.

Since $0<\lambda<\kappa<\sigma/100$, we obtain
$|db_0(A)(p_0)|\le C s^\lambda$, as asserted.
\end{proof}

\subsection*{Polynomial approximation}
\begin{proposition}\label{prop:hor9rise}
Let $P=s^{-\kappa}$ with $\kappa$ as above.
For a coordinate $b_0$ of $\pr_G$ or $\pr_D$, put
\[
      f(t)=(\Theta_t b_0)(p_0),\qquad \mathcal F(z)=\ell \mathcal V(z),
\]
where $\mathcal V$ is given by \eqref{eq:ninehol} at $p_0$ and
$\ell$ is the corresponding component of the identity or of
$h'(y_0)$, respectively. Write $\psi(y)=\exp Q_h(y)$ and
$\Phi_t^G(p_0)=(y_t,a_t,0)$. For real $|t|\le P$,
\begin{equation}\label{eq:actiontenapprox}
 \begin{gathered}
     f(t)=\mathcal F(t)+O(s^c),\qquad
     |\mathcal F(t)|\le C(1+|\log s|)^C(1+|t|)^{C_6},\\
     \|\Theta_t(p_0)\|\le C\frac{\psi(y_0)}{\psi(y_t)} .
 \end{gathered}
\end{equation}
There are $m\ge1$, $0<\gamma<\kappa$ and $c>0$ such that
for $|z|\le 2s^{-\gamma}$, $\im z\le0$,
\begin{equation}\label{eq:hor9poly}
       |\mathcal F^{(m)}(z)|+|\mathcal F(z)-Q_*(z)|\le C s^c ,
\end{equation}
where $Q_*$ is the Taylor polynomial of degree $m-1$ at zero.
In particular $|f(t)-Q_*(t)|\le C s^c$ on the real diameter
$|t|\le 2s^{-\gamma}$.
For $y_u^*=y_0+du n_G(y_0)$ we have
\begin{equation}\label{eq:hor9normal}
         |\mathcal V(-iu)|\le C\frac{\psi(y_0)}{\psi(y_u^*)}+Cs^c
                         \qquad(0\le u\le 2s^{-\gamma}).
\end{equation}
All constants are uniform for the indicated coordinates.
\end{proposition}

\begin{proof}
The dual norm of $\ell$ is bounded by invariance.
Thus \eqref{eq:gaugeprop} and the estimate on $\Theta_t$ for
$M=2$ give the first line of \eqref{eq:actiontenapprox}.
By reverse transport and the interior ball in $D$,
\[
  \|\Theta_t(p_0)\|\le C\frac{s e^{a_t}}{\delta_D(h(y_t))}
                        \le C\frac{\psi(y_0)}{\psi(y_t)}
\]
since $a_t=B_h(y_0)-B_h(y_t)+O(s^c)$.
Also $|\mathcal F(z)|\le Cs^{-C'}$ for $|z|\le P$, $\im z\le c_*$
since $l=1$ at $p_0$.

With $\kappa$ now fixed choose an integer $m>C_6+2$
such that $\kappa m>C'+2$. Set $r=(1+|\log s|)^{-1}$.
For $|t_0|\le P/3$ and $r/2\le u\le P/3$ let $\tau=t_0-iu$
and use
\[
 \chi(t)=\frac{-1}{2\pi i(t-\tau)^{m+1}}\,
           \frac{r^m}{(1+|t_0|)^{C_6}} .
\]
The pole of $\overline{\chi(\bar t)}$ is in the upper half-plane.
On the lower semicircle both kernels have modulus at most
$C_m P^{-m-1}$ since $|\tau|\le\sqrt2 P/3$. In particular
the semicircle bound for admissible weights holds.
On the real axis $|t-\tau|\ge c(r+|t-t_0|)$, so the weighted
integral is bounded by
\[
 C_m\int_{\R}\frac{r^m(1+|v|)^{C_6}}{(r+|v|)^{m+1}}\,dv
       \le C'_m .
\]
All bounds are uniform in the location of the pole. Multiplying
$\chi$ by a fixed positive constant depending on $m$ if necessary
makes it admissible. By linearity the conclusion of
Proposition~\ref{prop:testfield} holds for the displayed kernel
with a constant depending on $m$.

The integral of $(\chi+\bar \chi)f$ on the diameter is exactly
$db_0(A)(p_0)$ because $\chi+\bar \chi$ is real. Replacing $f$
by $\mathcal F$ costs an error $O(s^c)$. Close both contours downwards.
The semicircle terms cost $O(s^{\kappa m-C'})$ and only $\chi$
contributes a residue. The clockwise orientation cancels the
minus sign in $\chi$. Proposition~\ref{prop:testfield} now gives
\[
   \frac{r^m}{(1+|t_0|)^{C_6}}
          \frac{\mathcal F^{(m)}(\tau)}{m!}
     =db_0(A)(p_0)+O(s^c)=O(s^{c_1})
\]
for some $c_1>0$. Choose $0<\gamma_0<\kappa$ with
$C_6\gamma_0<c_1/4$. Since $r^{-m}$ is moderate, it follows
that $|\mathcal F^{(m)}(\tau)|\le C s^{c_1/2}$ when
$|t_0|\le3s^{-\gamma_0}$ and $r/2\le u\le P/3$.

For $|t_0|\le 2s^{-\gamma_0}$ apply the three-circles theorem
to $\mathcal F^{(m)}$ about $t_0-ir$ with radii $r/4,r,c_*/3$.
The inner estimate just proved applies on the first circle.
Cauchy's estimate gives $C_m s^{-C'}$ on the outer one.
The coefficient of the outer logarithmic bound at radius
$r$ is $\log 4/\log(4c_*/(3r))$, tending to zero. This proves
a power bound throughout the disc of radius $r$, including
$t_0$. We now have $|\mathcal F^{(m)}|\le C s^{c_2}$ on the lower
half-disc of radius $2s^{-\gamma_0}$ for some $c_2>0$.
Taking $0<\gamma<\gamma_0$ with $m\gamma<c_2/2$ and integrating
along the segment from zero proves \eqref{eq:hor9poly}.

At $t=-iu$ we have $X(t)=h(y_u^*)$ and
$a_0(t)=B_h(y_0)-B_h(y_u^*)$. By \eqref{eq:columnflow} the
complex normal component of $E(t)$ has length at most
$e^{a_0(t)}+Cs^c$. Applying $sF'(X(t))$ costs at most
$Cs/\delta_D(X(t))$ on this component. The resulting main
term is at most $C\psi(y_0)/\psi(y_u^*)$ and the error is
still a power by \eqref{eq:ninetgrowth}. The tangential
component contributes $O(\sqrt{s}\,s^{-C\kappa-o(1)})$ by
tangential balls. The prefactor $\mathrm{Id}-dtK_{y_0}$ in
\eqref{eq:ninehol} is bounded in Euclidean norm.
This proves \eqref{eq:hor9normal}.
\end{proof}

\section{Comparison of complex normal displacements}
\label{sec:actionten}

Fix $x=h(y)$ and put $s=\delta_D(x)$, $d=\delta_G(y)$,
$p_0=(y,0,0)$. We use the horizontal fields $\Xi_D,\Xi_G$ of
Section~\ref{sec:fouriernine}, with $s,d$ kept fixed, and write
$e^{t\Xi_G}b=b\circ\Phi_t^G$ for the action on functions. Set
\[
  \pr_D(y,a,b)=h(y),\qquad \pr_G(y,a,b)=y,\qquad
  \psi(y)=e^{Q_h(y)}=\delta_D(h(y))e^{B_h(y)} .
\]
For $R=d^{-\sigma}$ with any fixed $0<\sigma<1$,
Corollary~\ref{cor:deficit13} gives
\begin{equation}\label{eq:defratio}
                \frac{\psi(y)}{\psi(y[dR])}\le R^{1/2}
\end{equation}
uniformly for sufficiently small $d$. We shall use this bound
in both orientations.

The distinction between the linear term and the higher terms of
the polynomial in Proposition~\ref{prop:hor9rise} is important.
On the imaginary radius \eqref{eq:defratio} gives growth of
order $R^{1/2}$ up to logarithmic factors. On the real diameter
we obtain only $R^{7/4}$. The first estimate suffices for the
linear term in one projection. Antisymmetry of the Lie bracket
then gives the linear term in the other projection.

\begin{lemma}\label{thm:commuteeleven}
For some $\gamma,c>0$ and all $|t|,|v|\le s^{-\gamma}$,
\begin{equation}\label{eq:elevencomm}
\begin{aligned}
  (e^{v\Xi_D}e^{t\Xi_G}\pr_D)(p_0)&=(e^{t\Xi_G}\pr_D)(p_0)+O(s^c),\\
  (e^{t\Xi_G}e^{v\Xi_D}\pr_G)(p_0)&=(e^{v\Xi_D}\pr_G)(p_0)+O(s^c).
\end{aligned}
\end{equation}

\end{lemma}

\begin{proof}
Set $\Theta_t=e^{t\Xi_G}\Xi_D e^{-t\Xi_G}$ as a derivation and let
\[
        f_D(t)=(\Theta_t\pr_D)(p_0),\qquad f_G(t)=(\Theta_t\pr_G)(p_0).
\]
Choose $0<\sigma<\tau$ so small that the lower half-disc of
radius $2R$, $R=d^{-\sigma}$, lies in the range of
Proposition~\ref{prop:hor9rise}, using \eqref{hopf}.
By \eqref{eq:actiontenapprox} and \eqref{eq:hor9poly} there
are vector polynomials $P_D,P_G$ of uniformly bounded degree
such that for $I=D,G$,
\[
 \begin{aligned}
 f_I(t)&=P_I(t)+O(s^{c_0}) &&(|t|\le 2R,\ t\in\R),\\
 \mathcal V(-iu)&=P_G(-iu)+O(s^{c_0}) &&(0\le u\le 2R)
 \end{aligned}
\]
for some $c_0>0$. Here $\mathcal V$ is the column in \eqref{eq:ninehol}.
Write $\ell_s=1+|\log s|$.

We may also compare the first derivatives at zero.
Indeed $f_I(t)$ is the derivative at $v=0$ of
$(e^{t\Xi_G}e^{v\Xi_D}e^{-t\Xi_G}\pr_I)(p_0)$. The ordinary time derivative
bounds for the projections in
Lemma~\ref{lem:conjugates}, applied to these three motions
on $|t|,|v|\le1$, give $\sup_{[-1,1]}|f_I''|\le s^{-o(1)}$.
Indeed for bounded times the depth ratios and multipliers
in that argument have moderate bounds by \eqref{eq:ninetgrowth}.
The polynomials are bounded by $C\ell_s^C$ on $[-1,1]$ by
\eqref{eq:actiontenapprox}, hence so are their second
derivatives there by fixed-degree interpolation. A forward
difference with step $s^{c_0/2}$ gives
\begin{equation}\label{eq:projbrackets}
  ([\Xi_G,\Xi_D]\pr_I)(p_0)=f_I'(0)=P_I'(0)+O(s^{c_0/3}).
\end{equation}

For $R/2\le u\le R$ the depth $d(1+u)$ is comparable to $dR$.
Thus \eqref{eq:hor9normal}, \eqref{eq:tenwedge} and
\eqref{eq:defratio} give
\[
 |P_G(-iu)|\le C\frac{\psi(y)}{\psi(y[d(1+u)])}+O(s^c)
             \le C\ell_s^C R^{1/2}.
\]
Interpolating $P_G(-iRz)$ at a fixed set of distinct points
in $[1/2,1]$ yields $|P_G'(0)|\le C\ell_s^C R^{-1/2}$.
By \eqref{eq:projbrackets} and \eqref{hopf},
$([\Xi_G,\Xi_D]\pr_G)(p_0)$ is $O(s^c)$. In the coordinates
$(h(y),b,a)$ the two fields and the projections exchange roles
when we exchange the domains. This proves the same estimate
for $([\Xi_D,\Xi_G]\pr_D)(p_0)$. By antisymmetry and
\eqref{eq:projbrackets} we obtain $|P_D'(0)|\le Cs^{c_1}$
for some $c_1>0$.

Take real $R/2\le t\le R$ and write
$\Phi_t^G(p_0)=(y_t,a_t,0)$. Since the depth of $y_t$ is $d$
and $|y_t-y|\le dR$, the points $y[dR],y_t[dR]$ have separation
$O(dR)$. Along their joining segment the depth is
$dR+O((dR)^2)$ by Taylor's formula at equal endpoint depths.
A bounded chain of balls gives a change of $O(1)$ in $B_h$
by \eqref{eq:Bunit} and of $O(1+\log\ell_s)$ in
$\log(\delta_D\circ h)$ by \eqref{logosc} and \eqref{hopf}.
Using \eqref{eq:actiontenapprox} for $\|\Theta_t(p_0)\|$, the
bounded differential of $\pr_D$, \eqref{eq:defratio} and
\eqref{eq:tenwedge} with $\lambda=1/4$, we find
\begin{equation}\label{eq:realgrowth}
 |f_D(t)|\le C\frac{\psi(y)}{\psi(y[dR])}
    \frac{\psi(y[dR])}{\psi(y_t[dR])}
    \frac{\psi(y_t[dR])}{\psi(y_t)}
 \le C\ell_s^C R^{7/4}.
\end{equation}
Interpolating $P_D(Rz)$ on $[1/2,1]$ bounds its coefficients
by $C\ell_s^C R^{7/4}$. Thus the coefficient of degree $j\ge2$ in
$P_D$ is at most $C\ell_s^C R^{7/4-j}$ in norm. The constant term
is $i s n_D(x)+O(s^{c_0})$. Together with the linear estimate
and \eqref{hopf}, this gives, for some $\beta,c_2>0$,
\[
       |(\Theta_t\pr_D)(p_0)|\le Cs^{c_2}\qquad(|t|\le s^{-\beta}).
\]
Indeed we may take $\beta<c_1/2$ so small that
$s^{-2\beta}\le R^{1/8}$.

Take $|t|,|v|\le s^{-\gamma}$ with $\gamma$ small and set
$\widetilde p=\Phi_t^G\Phi_v^D(p_0)=(\widetilde y,\widetilde a,
\widetilde b)$. At this point reset the units to the new depths
$\widetilde s,\widetilde d$ and translate $a,b$ by
$-\widetilde a,-\widetilde b$. In these coordinates
$\Xi_D=A\widetilde \Xi_D$, $\Xi_G=B\widetilde \Xi_G$, where
\[
        A=s e^{\widetilde a}/\widetilde s,\qquad
        B=d e^{\widetilde b}/\widetilde d
\]
are constant for this change of coordinates. By
\eqref{eq:ninetgrowth}, $A,B$, both depth ratios and their
reciprocals are at most $s^{-C\gamma-o(1)}$.
Thus $|Bt|\le\widetilde s^{-\beta}$ and
$A\widetilde s^{c_2}\le s^{c_2/2}$ for sufficiently small
$\gamma$. The last estimate for the conjugated field in
the new units now gives
\[
\begin{aligned}
 \frac{\partial}{\partial v}(e^{v\Xi_D}e^{t\Xi_G}\pr_D)(p_0)
   &=(e^{v\Xi_D}e^{t\Xi_G}\Theta_{-t}\pr_D)(p_0)
     =(\Theta_{-t}\pr_D)(\widetilde p)\\
   &=A(\widetilde\Theta_{-Bt}\pr_D)(\widetilde y,0,0)
     =O(s^{c_2/2}).
\end{aligned}
\]
Integrate in $v$, taking also $\gamma<c_2/4$, and exchange
the domains to obtain \eqref{eq:elevencomm}. A final $\Xi_D$
motion changes $\pr_D$ by at most $s^{1-C\gamma-o(1)}$,
and a final $\Xi_G$ motion changes $\pr_G$ by at most
$d s^{-C\gamma-o(1)}$, by \eqref{eq:ninetgrowth}.
This proves the assertion about the two orders upon
decreasing $\gamma$ once more.
\end{proof}

For $\zeta$ in the closed right half-plane put
\[
  y_\zeta^*=y+d\zeta n_G(y),\qquad X_\zeta=h(y_\zeta^*),
  \qquad v_\zeta=s e^{B_h(y)-B_h(y_\zeta^*)}
\]
whenever the segment $[y,y_\zeta^*]$ is in the region where $B_h$ is defined.
The following comparison transports a normal displacement in $D$ while its centre is
moved by a normal displacement in $G$.

\begin{corollary}\label{cor:elevenprop}
There are $\gamma,c>0$ such that uniformly for all
sufficiently small $s$,
\begin{equation}\label{eq:elevenprop}
 F(X_\zeta+v_\zeta w n_D(X_\zeta))
           =F(x+s w n_D(x))+O(s^c)
\end{equation}
for $\re\zeta,\re w\ge0$, $|\zeta|,|w|\le s^{-\gamma}$.
The assertion also holds with the domains interchanged.
\end{corollary}

\begin{proof}
We first take $\zeta=it$, $w=iv$ with $t,v$ real and of
modulus at most $2s^{-\gamma}$. In the proof $\gamma$ can
be decreased a finite number of times. We compare the two
sides of \eqref{eq:elevenprop} to the two expressions for the
$G$ projection in \eqref{eq:elevencomm}.

Along $\Xi_D$ from $p_0$ the multiplier remains $s$. The endpoint
in $D$ differs from $x+isv n_D(x)$ by $O(s^2v^2)$ at depth $s$.
Thus $(e^{v\Xi_D}\pr_G)(p_0)=F(x+isv n_D(x))+O(sv^2)$ by interior
balls.

If $\Xi_G$ acts first, write its endpoint as $(y_t,a_t,0)$.
Then $y_t-y_{it}^*=O(d^2t^2)$ and the segment joining
these points has depth comparable to $d$. Lift this segment
horizontally, starting at $(y_t,a_t,0)$. Its lifted length
is $O(dt^2)$ by interior balls. The changes of both real
coordinates and of $B_h$ are of the same order, by invariance,
boundedness of disc velocities and \eqref{eq:Bunit}.
The flow path in $G$ has Euclidean speed $d$ and Kobayashi
speed at most one. Hence \eqref{transportpower} gives
$a_t=B_h(y)-B_h(y_t)+O(d^\tau |t|)$. At the end of the lift
the first real coordinate therefore satisfies
\[
          \widetilde a=\log(v_{it}/s)+O(dt^2+d^\tau |t|).
\]

By \eqref{eq:ninetransport} the $\Xi_D$ flow of time $v$
carries the lift to a path of length $O(dt^2)$. Indeed
\eqref{eq:ninetgrowth} continues to bound the depth ratios
and the multipliers along the lift, up to logarithmic factors
by \eqref{logosc} applied to $h$ on the joining ball.
Consequently we may start $\Xi_D$ at the other end of the lift
at cost $O(dt^2)$ in the final $G$ projection. This time
its multiplier in $D$ is the constant $s e^{\widetilde a}$.
Its endpoint in $D$ differs from $X_{it}+iv v_{it}n_D(X_{it})$
by at most
\[
 C\big(s^2 e^{2\widetilde a}v^2+
       s e^{\widetilde a}|v|(dt^2+d^\tau |t|)\big).
\]
By \eqref{eq:ninetgrowth} we have
$e^{|\widetilde a|}\le s^{-C\gamma-o(1)}$ and the endpoint
depth is at least $s^{1+C\gamma+o(1)}$. Thus the displayed
error divided by the depth is a positive power of $s$
for small enough $\gamma$. Interior balls and
\eqref{eq:elevencomm} prove the result on the product of
the two imaginary diameters.

To apply the two-constants theorem we need joint holomorphy.
Use \eqref{eq:columnflow} with argument $-i\zeta$ and initial
point $p_0$. We can choose its radius exponent independently
of the one in the polynomial approximation, for instance
$2\gamma$ with $\gamma$ sufficiently small. On the right
half-disc of radius $2s^{-\gamma}$ the column
$E_*(\zeta)=E(-i\zeta)$ satisfies
\[
  L_D(X_\zeta)E_*(\zeta)=v_\zeta/s+O(s^{c_3}),\qquad
  |E_*(\zeta)|\le s^{-C\gamma-o(1)}
\]
with fixed $c_3>0$. Both $\delta_D(X_\zeta)$ and
$v_\zeta$ lie between $s^{1+C\gamma+o(1)}$ and
$s^{1-C\gamma-o(1)}$ by \eqref{eq:ninetgrowth}.

Replace $v_\zeta w n_D(X_\zeta)$ by $s w E_*(\zeta)$.
For $|w|\le2s^{-\gamma}$, $\re w\ge0$, the first vector
has nonnegative real normal component. The difference has
complex normal component $O(s^{1+c_3-\gamma})$ and length
$O(s^{1-C\gamma-o(1)})$ at $X_\zeta$. By Taylor's formula
the joining segment of the displaced points has depth at least
$\delta_D(X_\zeta)/2$. The change of the normal along the
segment costs $O(s^{2-C'\gamma-o(1)})$ in the normal component
of the difference. The affine disc estimate of
Section~\ref{sec:nodisc} now gives a Kobayashi length of
$O(s^{c_4})$ for some $c_4>0$. Its image
has Euclidean length of the same order.

It remains to estimate the bounded holomorphic
difference
\[
       F(X_\zeta+s wE_*(\zeta))-F(x+s w n_D(x))
\]
on the product of half-discs. It is continuous on the
diameters and bounded by a power of $s$ on their product.
In a half-disc the harmonic measure of the diameter has a
positive lower bound on the concentric half-disc of half
the radius, independently of the radius by dilation.
Apply the two-constants theorem to each component, first
in $\zeta$ with $w$ on the diameter, then in $w$.
The resulting power estimate and the replacement above
give \eqref{eq:elevenprop}, including both diameters.
\end{proof}

\section{Iteration along the two normals}\label{sec:iterates12}

For $y=H(x)$ consider $w\mapsto K(y+vw n_V(y))$, initially
with $v=\delta_V(y)$. By Corollary~\ref{cor:elevenprop} we may
move $x$ along its inward normal provided we change $v$ so as
to keep $\log v+B_H(x)$ fixed. The new $v$ may be much larger
than the distance of the new centre to $\partial V$. A short
translation in $w$ corrects this discrepancy. We shall bound
the sum of the translations as well as the change of the
differential at the origin.

\begin{proposition}\label{thm:iterates12}
There are constants $C,c>0$ such that, for $x$ near $\partial U$,
\begin{equation}\label{eq:iterpower12}
             \Lambda_K(H(x))\le C e^{-c|Q_H(x)|} .
\end{equation}
\end{proposition}

\subsection*{One step of the iteration}
Set $s=\delta_U(x)$, $y=H(x)$, $d=\delta_V(y)$ and
$L=-\log s$. We use Corollary~\ref{cor:elevenprop} with $F=K$
and inverse $H$. By \eqref{hopf} we may measure both the
range $s^{-\gamma}$ and the error $O(s^{c_0})$ in terms
of $s$, with fixed $\gamma,c_0>0$. Choose
\[
 0<\theta<\tfrac1{100}\min(1,\gamma,c_0,\eta),
                       \qquad \epsilon=\theta/100 ,
\]
where $\eta$ is the exponent in \eqref{hopf}.

The data of a step are $x$ and a number $v>0$ with
\begin{equation}\label{eq:iterv12}
                           v/d\le e^{2\epsilon L}.
\end{equation}
Write
\[
 \Phi(w)=K(y+v w n_V(y)),\qquad 0\le w\le 2 .
\]
First we move along the normal in $U$ and transport $v$ by setting
\[
 \widetilde x=x[s^{1-\theta}],\quad
 \widetilde y=H(\widetilde x),\quad
 \widetilde d=\delta_V(\widetilde y),\quad
 \widetilde v=v e^{B_H(x)-B_H(\widetilde x)} .
\]
This preserves $\log v+B_H(x)$. Define $\widetilde\Phi$ as $\Phi$, using
the new data. Then we advance by a short interval on the normal in $V$,
\[
 \omega=e^{-\epsilon L},\qquad
 y_+=\widetilde y+\omega\widetilde v n_V(\widetilde y),
 \qquad x_+=K(y_+),\qquad v_+=\widetilde v .
\]
Thus $d_+=\delta_V(y_+)=\widetilde d+\omega\widetilde v$, and the map
$\Phi_+$ defined by $y_+,v_+$ satisfies
$\Phi_+(w)=\widetilde\Phi(w+\omega)$ on the common interval. Set
$L_+=-\log\delta_U(x_+)$.

\begin{lemma}\label{lem:onestep}
For some $c_1>0$ and all sufficiently large $L$,
\begin{equation}\label{eq:stepC1}
               \|\widetilde\Phi-\Phi\|_{C^1[0,2]}
                             \le C e^{-c_1 L}.
\end{equation}
Suppose moreover that $|\widetilde\Phi'|\le C_*$ on $[0,\omega]$. Then,
with constants depending on $C_*$ and for all sufficiently large $L$,
\begin{equation}\label{eq:iterinvar12}
 \big|(\log v_++B_H(x_+))-(\log v+B_H(x))\big|
                     \le C\omega^\tau
\end{equation}
and
\begin{equation}\label{eq:itercontract12}
       L/2\le L_+\le (1-\theta/4)L,\qquad
            v_+/d_+\le 1/\omega\le e^{2\epsilon L_+}.
\end{equation}
\end{lemma}

Thus $\log v+B_H(x)$ is almost preserved, the height decreases by a
definite fraction and \eqref{eq:iterv12} is restored.

\begin{proof}
For all large $L$, Corollary~\ref{cor:deficit13} gives
\begin{equation}\label{eq:iterass12}
 Q_H(x)-Q_H(x[s^{1-\theta}])\le\tfrac12\theta L .
\end{equation}
By \eqref{eq:iterass12} and \eqref{eq:iterv12},
\begin{equation}\label{eq:iterratio12}
 \log(\widetilde v/\widetilde d)
  =\log(v/d)+Q_H(x)-Q_H(\widetilde x)
  \le(\theta/2+2\epsilon)L .
\end{equation}
In particular both lengths tend uniformly to zero by
\eqref{hopf}, so the indicated normal intervals stay in the
region of normal coordinates.
In \eqref{eq:elevenprop} the parameters
$\zeta=s^{-\theta}-1$ and $(v/d)w$ lie in the allowed range.
The coefficient of $w$ in the new argument of $K$ is exactly
$\widetilde v$. Thus $\|\widetilde\Phi-\Phi\|_{C^0[0,2]}
\le C e^{-c_0L}$. By interior balls the second derivatives
of the two maps are bounded by
\[
      C\max\big((v/d)^2,(\widetilde v/\widetilde d)^2\big)
                           \le C e^{(\theta+4\epsilon)L}.
\]
One-sided differences of step $e^{-c_0L/2}$ at every point
of the interval therefore give \eqref{eq:stepC1}.

Assume now that $|\widetilde\Phi'|\le C_*$
on $[0,\omega]$. The paths $w\mapsto\widetilde y+w\widetilde v
n_V(\widetilde y)$ and $\widetilde\Phi(w)$, $0\le w\le\omega$,
then have bounded Euclidean speeds. Their Kobayashi speeds
are at most $\widetilde v/(\widetilde d+w\widetilde v)\le1/w$
for $w>0$. For each of the two corrections the derivative
is therefore bounded by $C(1+w^{\tau-1})$ by
\eqref{transportpower} and the formula for $dB$. Hence
\begin{equation}\label{eq:iterchange12}
 |B_H(x_+)-B_H(\widetilde x)|
     +|B_K(y_+)-B_K(\widetilde y)|\le C\omega^\tau .
\end{equation}
Together with the transport formula for $\widetilde v$ this
gives \eqref{eq:iterinvar12}.

The change of $Q_K$ along this
second normal is the change of $B_K$ minus $L_+-(1-\theta)L$.
By \eqref{eq:tenwedge} for $K$ with $\lambda=1/4$ in both
orders and by \eqref{eq:iterchange12},
\[
 |L_+-(1-\theta)L|\le\tfrac54\log(d_+/\widetilde d)
                                +O(1+\log L).
\]
Here $-\log\widetilde d=O(L)$ by \eqref{hopf}, and
\[
  \log(d_+/\widetilde d)=\log(1+\omega\widetilde v/\widetilde d)
                  \le(\theta/2+\epsilon)L+O(1)
\]
by \eqref{eq:iterratio12}. Since
$\tfrac54(\theta/2+\epsilon)<3\theta/4$, this proves
\eqref{eq:itercontract12} for all large $L$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:iterates12}]
We iterate the step just described. Start with $v=d$. Write $a=\min(1,\Lambda_K(y))>0$ for the
initial value and set
\[
                         L_*=A(1+\log(1/a))
\]
with $A$ large, independent of the initial point. We iterate
as long as $L\ge L_*$. It suffices to show that at the initial point
\[
                    |Q_H(x)|\le C(1+\log(1/a)).
\]
Indeed this gives $a\le e\exp(-|Q_H(x)|/C)$, and
$\Lambda_K(y)\le C'a$ by the Cauchy estimate on an interior ball. It holds
immediately if $L<L_*$ there, by the logarithmic bounds
on the corrections and \eqref{hopf}.

Denote the initial map by $\Phi_0$. Its first two derivatives
are uniformly bounded on $[0,2]$ by interior balls. A tangential
ball of radius $c\sqrt d$ gives
$d\|K'(y)|_{\ker L_V(y)}\|\le C\sqrt d$. Splitting into normal
and tangential components, we obtain
\[
       |\Phi_0'(0)|=d|K'(y)n_V(y)|\ge a-C\sqrt d\ge a/2
\]
when $L\ge L_*$ and $A$ is sufficiently large, by \eqref{hopf}.

Choose $C_*$ larger by two than the uniform bound on
$|\Phi_0'|$. Suppose the first $j$ steps have been justified
and the current height $L_j$ is at least $L_*$. Reading the
first inequality pair of \eqref{eq:itercontract12} backwards
from $L_j$ gives, for any fixed $b>0$,
\[
 \sum_{i=0}^j e^{-b L_i}
   \le \sum_{k\ge0}\exp\big(-b L_*(1-\theta/4)^{-k}\big)
   \le C_b e^{-b L_*}.
\]
This uses no information about the next height.
Set $\Omega_j=\sum_{i<j}\omega_i$. The translation identity
for each completed step and \eqref{eq:stepC1} give
\[
 \left\|\widetilde\Phi_j-\Phi_0(\,\cdot+\Omega_j)\right\|
       _{C^1[0,2-\Omega_j]}
                \le C\sum_{i=0}^j e^{-c_1 L_i}.
\]
Indeed each translation restricts the interval by its length
at the right endpoint. By increasing $A$ we make
$\Omega_j+\omega_j<1/2$, the displayed error at most $a/8$,
and $\|\Phi_0''\|_\infty(\Omega_j+\omega_j)\le a/8$.
This verifies the assumed bound $C_*$ on $[0,\omega_j]$
and gives $|\Phi_{j+1}'(0)|\ge a/4$. The same verification
applies for $j=0$, so the induction is complete.

By \eqref{eq:itercontract12} the process stops in finitely
many steps at a height between $L_*/2$ and $L_*$.
At the final point $|B_H|\le C(1+L_*)$ and
$\|K'\|\le C e^{C L_*}$ by \eqref{hopf} and interior balls.
The derivative lower bound and \eqref{eq:iterv12} at this
point therefore give
\[
                 c a e^{-C L_*}\le v\le C e^{2\epsilon L_*}.
\]
Summing \eqref{eq:iterinvar12}, with the same bound on the
exponential sums, proves the desired estimate for
$|\log d+B_H(x)|$ at the initial point. Rearrangement gives
\eqref{eq:iterpower12}, using also $\Lambda_K\le C$.
\end{proof}

\subsection*{The alternatives on a fixed normal}
\begin{proposition}\label{prop:alternatives}
The function $Q_H$ is bounded above near $\partial U$.
For $q\in\partial V$ put
\[
  Y_q(r)=q+e^{-r}\nu_q,\quad X_q(r)=K(Y_q(r)),\quad
  J_q(r)=Q_H(X_q(r))=B_H(X_q(r))-r .
\]
There are uniform $r_0,M>0$ with $|J_q(r_0)|<M$ such that,
if
\[
          r_q=\inf\{r\ge r_0:J_q(r)=-M\},
                   \qquad \inf\varnothing=\infty ,
\]
then $|J_q(r)|\le M$ for $r_0\le r\le r_q$. If $r_q<\infty$,
then for every $r\ge r_q$,
\begin{equation}\label{eq:normal-tail}
 J_q(r)\le-M-\tfrac12(r-r_q),\qquad
 \Lambda_K(Y_q(r))\le C\exp(-c(r-r_q)).
\end{equation}
In this case $K$ has an inward normal limit at $q$.
If $r_q=\infty$, the limit fails to exist and
\begin{equation}\label{eq:iteruniform12}
           B_H(K(q+e^{-r}\nu_q))=r+O(1)\qquad(r\ge r_0)
\end{equation}
with a uniform constant.
\end{proposition}

\begin{proof}
The two paths $Y_q,X_q$ have Kobayashi speeds at most one.
Since $|X_q'|\le\Lambda_K(Y_q)$, \eqref{transportpower} gives
\[
 |J_q'(r)+1|\le C\big(|X_q'(r)|^\tau+e^{-r}\big)
           \le C'\big(e^{-c\tau |J_q(r)|}+e^{-r}\big).
\]
Fix $r_0$ and then $M$ so large that $|J_q(r_0)|<M$
for all $q$ and $J_q'\le-1/2$ whenever $r\ge r_0$ and
$|J_q|\ge M$. An upward crossing of $M$ is impossible.
This proves the upper bound on $Q_H$, since $H$ is proper.
Upon reaching $-M$ the function decreases at rate at least
$1/2$ thereafter. This and \eqref{eq:iterpower12} prove
\eqref{eq:normal-tail}, which implies integrability of the
Euclidean speed of $X_q$.

If the normal limit exists, then $X_q'(r)\to0$. Indeed the
maps $z\mapsto K(q+e^{-r-z}\nu_q)$ are defined eventually
on every compact subset of $\Sigma$, and every subsequential
limit is constant by its restriction to the real axis.
The preceding derivative estimate then gives $J_q'\to-1$,
forcing $r_q<\infty$. The remaining alternative and
\eqref{eq:iteruniform12} follow.
\end{proof}

\section{Rescaling a normal}\label{sec:record13}

Let $\mathbb H=\{\lambda\in\C:\re\lambda>0\}$. In the second
alternative of Proposition~\ref{prop:alternatives} the natural scale
for displacements in $V$ is $e^{-B_H(x)}$, which is comparable
to $\delta_V(H(x))$ along the given normal.

For $x$ in $U$ near $\partial U$ write
\[
  \Psi_x(w)=K\big(H(x)+e^{-B_H(x)}w n_V(H(x))\big)
\]
whenever the argument belongs to $V$. The transport of
Corollary~\ref{cor:elevenprop} takes the coefficient
$e^{-B_H(x)}$ exactly to the corresponding coefficient at
the new centre. We first give the estimate for a single
step in logarithmic height.

\begin{lemma}\label{lem:normal-step}
There are $\mu,c>0$ with the following property.
Let $x_1=p+e^{-l}\nu_p$, $x_2=p+e^{-l'}\nu_p$, where
$p\in\partial U$ and $l-1\le l'\le l$. Suppose
$Q_H(x_1)\ge-\mu l$.
For $w$ in any fixed compact subset of $\overline{\mathbb H}$,
both maps below are defined for $l$ sufficiently large and
\begin{equation}\label{eq:stepPsi}
           \Psi_{x_1}(w)-\Psi_{x_2}(w)=O(e^{-c l})
\end{equation}
uniformly in these choices.
\end{lemma}

\begin{proof}
Apply Corollary~\ref{cor:elevenprop} with $F=K$, inverse $H$
and parameters $\zeta=e^{l-l'}-1$ and $e^{-Q_H(x_1)}w$.
The first takes $x_1$ to $x_2$. The second has size
$O(e^{\mu l})$, within range for small enough $\mu$ since
$\delta_V(H(x_1))\le C e^{-\eta l}$ by \eqref{hopf}.
The normal coefficient at $H(x_1)$ is
$\delta_V(H(x_1))e^{-Q_H(x_1)}=e^{-B_H(x_1)}$, so the new
coefficient is $e^{-B_H(x_2)}$. Both arguments therefore
belong to $V$ and \eqref{eq:elevenprop} gives \eqref{eq:stepPsi}.
\end{proof}

Suppose now that $K$ has no inward normal limit at a point
$q\in\partial V$. We abbreviate $Y_q(r),X_q(r)$ from
Proposition~\ref{prop:alternatives} to $Y(r),X(r)$.
We shall choose a sequence of heights at which rescaling this
normal gives a nonconstant half-plane in $\partial U$.
To identify the action of $\Psi$ on this half-plane, the
estimate in Lemma~\ref{lem:normal-step} will be needed at
all intermediate heights, even those which are a vanishing
fraction of the chosen heights.

\begin{proposition}\label{prop:record13}
Set $\mathcal D(r)=r+B_K(Y(r))$. There are $\kappa>0$ and
$R_j\to\infty$ such that
\begin{equation}\label{eq:recordpast13}
       \mathcal D(R_j)-\mathcal D(r)\ge\kappa(R_j-r)
                              \qquad(r_0\le r\le R_j)
\end{equation}
and
\[
        \Gamma_j(\lambda)=K(q+e^{-R_j}\lambda\nu_q)
                          \longrightarrow \Gamma(\lambda)
\]
locally uniformly in $\mathbb H$, with $\Gamma:\mathbb H\to\partial U$
nonconstant and holomorphic. On compact subsets of $\mathbb H$,
\begin{equation}\label{eq:limitheight}
 B_H(\Gamma_j(\lambda))-R_j\longrightarrow h_\infty(\lambda)
                            \quad\text{in }C^1
\end{equation}
for a real function $h_\infty$. With $r=\re\lambda$ we have
\begin{equation}\label{eq:recordxi13}
 \begin{aligned}
 r\,|\nabla h_\infty(\lambda)|&\le C(r|\Gamma'(\lambda)|)^\tau,\\
 |h_\infty(e^{-u})-u|&\le C\qquad (u\in\R).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:normalincrement}
and \eqref{hopf},
\[
 \mathcal D(r)=r+Q_K(Y(r))-\log\delta_U(X(r))\ge\eta r-o(r).
\]
Also $|\mathcal D'|\le C$ by \eqref{eq:Bunit}, since $Y$ has
Kobayashi speed at most one. Choose $0<\kappa<\eta$.
Maximizers of $\mathcal D(r)-\kappa r$ on increasing intervals
$[r_0,A]$ tend to infinity as $A\to\infty$. Thus we can
choose $R_j\to\infty$ with \eqref{eq:recordpast13}.

On each compact subset of $\mathbb H$ the argument of $K$ in $\Gamma_j$ has depth $e^{-R_j}\re\lambda+O(e^{-2R_j})$.
Extract a subsequence on which $\Gamma_j$ converges locally uniformly
and $B_H(X(R_j))-R_j$ converges, using \eqref{eq:iteruniform12}.
Properness gives $\Gamma(\mathbb H)\subset\partial U$.
On compact sets the velocities of $\Gamma_j$ converge uniformly
and have bounded Kobayashi norm. Hence
\[
 d(B_H\circ \Gamma_j)=\Gamma_j^*\xi_H-(H\circ \Gamma_j)^*\alpha_V
\]
is uniformly Cauchy by \eqref{cutofftrace}, since the last
term is $O(e^{-R_j})$. Integration from $1$ proves
\eqref{eq:limitheight}. At $\lambda$ with $\re\lambda=r$,
$\Gamma_j$ on the disc of radius $r/2$ gives
$\kappa_U(\Gamma_j(\lambda);r\Gamma_j'(\lambda))\le2$ for large $j$.
Thus \eqref{transportpower} gives the first bound of
\eqref{eq:recordxi13} on passing to the limit. The second
follows from $\Gamma_j(e^{-u})=X(R_j+u)$ and \eqref{eq:iteruniform12}.
Together these bounds imply that $\Gamma$ is nonconstant.
\end{proof}

To pass to the limit in Lemma~\ref{lem:normal-step} we have to verify
its hypothesis on the normals at $\Gamma_j(\lambda)$ at all heights.

\begin{lemma}\label{lem:allheights}
Let $L_j(\lambda)=-\log\delta_U(\Gamma_j(\lambda))$. Uniformly for
$\lambda$ in each compact subset of $\mathbb H$,
\begin{equation}\label{eq:recordall13}
 Q_H\big(\Gamma_j(\lambda)[e^{-l}]\big)=o(l)
         \qquad(l\to\infty,\ l\le L_j(\lambda)).
\end{equation}
Consequently $Q_H(p+e^{-l}\nu_p)=o(l)$ at $p=\Gamma(\lambda)$. Moreover,
\begin{equation}\label{eq:qrealizing}
       Q_H(\Gamma_j(\lambda))\longrightarrow h_\infty(\lambda)+\log\re\lambda .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{hopf} we have $L_j(\lambda)\asymp R_j$, and
since $q+e^{-R_j}\lambda\nu_q$ has depth
$e^{-R_j}\re\lambda+O(e^{-2R_j})$, \eqref{eq:limitheight} gives
\eqref{eq:qrealizing}.
Thus whenever $l/R_j$ stays bounded below by a positive
constant, \eqref{eq:recordall13} follows from \eqref{eq:profilezero}.

Suppose now that $l/R_j\to0$. Use the actual normal through
the argument of $K$, writing
\[
 q+e^{-R_j}\lambda\nu_q=q'+e^{-b}\nu_{q'},\qquad
 \widehat Y(r)=Y_{q'}(r),\quad \widehat X(r)=K(\widehat Y(r)).
\]
Here $b=R_j+O(1)$ and $|q'-q|=O(e^{-R_j})$ uniformly on the
given compact set. For $r_0\le r\le b$ the points $\widehat Y(r),Y(r)$
at depth $e^{-r}$ are at distance $O(e^{-R_j})$. Their joining
segment has depth $e^{-r}+O(e^{-2R_j})$ by Taylor's formula,
so its Kobayashi length is bounded by $C e^{r-R_j}\le C'$.
By \eqref{eq:Bunit}, invariance and \eqref{eq:iteruniform12},
\[
 \widehat{\mathcal D}(r)\coloneqq r+B_K(\widehat Y(r))=\mathcal D(r)+O(1),\qquad
 B_H(\widehat X(r))=r+O(1).
\]
Since $\mathcal D$ is Lipschitz and $b=R_j+O(1)$, \eqref{eq:recordpast13}
gives $\widehat{\mathcal D}(b)-\widehat{\mathcal D}(r)\ge\kappa(b-r)-C$ throughout this interval.

Fix $0<\varepsilon<1/2$ and set $s(r)=l+\widehat{\mathcal D}(r)-\widehat{\mathcal D}(b)$.
Then $s(b)=l$ and $s(r)\le l-\kappa(b-r)+C$, so there is a
last $a<b$ with $s(a)=\varepsilon l$. By this upper bound
and $|\widehat{\mathcal D}'|\le C$ from \eqref{eq:Bunit},
\[
 b-a\asymp l,\qquad \varepsilon l\le s(r)\le l+C
                          \quad(a\le r\le b).
\]
In particular $a/R_j\to1$. The map
$\zeta\mapsto K(q'+e^{-\zeta}\nu_{q'})$ extends $\widehat X$ holomorphically
to all rectangles in Lemma~\ref{lem:displacedstrip} for each
fixed smaller width and $j$ sufficiently large. Its depth
there is at most $e^{-cR_j}$ by \eqref{hopf}, hence at most
$e^{-s(r)-c'l}$ on the real interval. Integrating
$dB_K=\xi_K-K^*\alpha_U$ along $\widehat Y$ gives
\[
 s(r)=s(a)+(r-a)-\int_a^r \widehat X^*\alpha_U+O(e^{-\tau a}),
\]
since the integral of $|\xi_K(\widehat Y')|$ beyond $a$ is
$O(e^{-\tau a})$ by \eqref{transportpower}. Thus
Lemma~\ref{lem:displacedstrip} with scale $l$ and $k=-1$ gives
\begin{equation}\label{eq:recordtilt13}
  Q_H\big(\widehat X(b)[e^{-l}]\big)
       \ge Q_H\big(\widehat X(a)[e^{-\varepsilon l}]\big)
          +\int_a^b \widehat X^*\xi_H-(b-a)-o(l).
\end{equation}
The loss $b-a$ cancels since
\[
 \int_a^b\widehat X^*\xi_H
  = B_H(\widehat X(b))-B_H(\widehat X(a))+\int_a^b\widehat Y^*\alpha_V
  = b-a+O(1).
\]
The initial term is at least
$-\varepsilon l-o(l)$ by \eqref{eq:normalincrement} at fixed $\varepsilon$. Since
$\widehat X(b)=\Gamma_j(\lambda)$, dividing by $l$, letting $j\to\infty$
and then $\varepsilon\downarrow0$ gives the required lower bound.
The upper bound follows from Proposition~\ref{prop:alternatives}.

Any sequence with $l\to\infty$ and $l\le L_j(\lambda)$ has a
subsequence in one of the two cases, proving the uniformity
in \eqref{eq:recordall13}. In particular for
each $\varepsilon'>0$ the absolute value in
\eqref{eq:recordall13} is bounded by $\varepsilon'l$ whenever
$l$ exceeds a fixed threshold and $l\le L_j(\lambda)$ for
large $j$. For any fixed such $l$ pass to the limit in $j$
using the nearest point projection. This proves the corresponding
$o(l)$ bound on the normals at $p=\Gamma(\lambda)$.
\end{proof}

\begin{proposition}\label{prop:equivariance}
At $p=\Gamma(\lambda)$ the limit
\begin{equation}\label{eq:limitmotion12}
   \Psi_p^0(w)=\lim_{l\to\infty}\Psi_{p+e^{-l}\nu_p}(w)
\end{equation}
exists locally uniformly on the closed half-plane $\re w\ge0$.
Moreover,
\begin{equation}\label{eq:equivmotion12}
 \Psi^0_{\Gamma(\lambda)}(w)=\Gamma\big(\lambda+e^{-h_\infty(\lambda)}w\big)
                  \qquad(\lambda\in\mathbb H,\ \re w\ge0).
\end{equation}
\end{proposition}

\begin{proof}

Lemma~\ref{lem:normal-step} now applies uniformly both at the
limiting centres and at the moving centres up to their heights
$L_j(\lambda)$. On a limiting normal, sum \eqref{eq:stepPsi}
over unit steps and a last shorter step. The sum of the errors
above any sufficiently large height $l_0$ is $O(e^{-c l_0})$
on each compact subset of $\overline{\mathbb H}$. This proves
\eqref{eq:limitmotion12}.

For $x=\Gamma_j(\lambda)$ the same sum compares $\Psi_x$ with
$\Psi_{x[e^{-l_0}]}$ to within $O(e^{-c l_0})$. At fixed
$l_0$ the latter converges by continuity to
$\Psi_{p+e^{-l_0}\nu_p}$, since the displaced arguments of
$K$ stay in the interior at that fixed height. Letting
$l_0\to\infty$ gives
\[
             \Psi_{\Gamma_j(\lambda)}(w)\longrightarrow
                         \Psi^0_{\Gamma(\lambda)}(w).
\]
On the other hand
$n_V(q+e^{-R_j}\lambda\nu_q)=\nu_q+O(e^{-R_j})$.
By \eqref{eq:limitheight}, replacing this normal by $\nu_q$
changes the argument of $K$ by $O(e^{-2R_j})$ at depths
at least $c e^{-R_j}$, locally uniformly for $\lambda\in\mathbb H$
and $w\in\overline{\mathbb H}$. Interior balls give
\[
       \Psi_{\Gamma_j(\lambda)}(w)
        =\Gamma_j\big(\lambda+e^{R_j-B_H(\Gamma_j(\lambda))}w\big)
           +O(e^{-R_j}).
\]
The shifted parameters remain in a compact subset of
$\mathbb H$ for each such compact set of pairs. Passing
to the limit by \eqref{eq:limitheight} proves
\eqref{eq:equivmotion12}.
\end{proof}

\section{Polynomial arcs tangent to a boundary curve}\label{sec:jetsn}

At an interior parameter of a holomorphic curve in $\partial U$
one obtains a disc in $U$ by translating a piece of the curve
inwards. As the parameter approaches the imaginary axis the radius
of this piece may tend to zero. We need an estimate uniform up to
an interval of the axis. For each prescribed $N$ we shall find
polynomial arcs having contact of order at least $N$ with
$\partial U$ and tangent to the curve. The interval on which
the coefficients are bounded may depend on $N$.

Let $U\Subset\C^n$ be pseudoconvex with $C^\infty$ boundary.
Suppose $\Gamma:\mathbb H\to\partial U$ is holomorphic, is continuous
up to an open arc $iI$ of the imaginary axis, and satisfies
\begin{equation}\label{eq:ngprime}
             |\Gamma'(r+it)|\le C r^{\beta-1}\qquad(0<r<r_0)
\end{equation}
locally uniformly for $t\in I$, with $\beta>0$.
Write $N_s(p)=p+e^{-s}\nu_p$ for $p\in\partial U$.

\begin{proposition}\label{thm:njets}
For any integer $N\ge2$ and any nonempty open subinterval
of $I$ there exist a smaller nonempty open interval $I_*$
and $r_*>0$ such that
\begin{equation}\label{eq:njets}
       \kappa_U(N_s(\Gamma(z));\Gamma'(z))\le C_N e^{s/N}|\Gamma'(z)|
\end{equation}
for $z=r+it$, $t\in I_*$, $0<r\le r_*$ and $s\ge s_N$.
\end{proposition}

We use polynomial coordinates centred at $\Gamma(z)$. At each step a weighted homogeneous part of
the defining function determines which variables can still
be used to increase the order of contact. Lemmas~\ref{lem:symmetriesN}--\ref{lem:weightedkernelN}
allow us to make this choice holomorphically in $z$ with
continuous coefficients up to a subarc.

\subsection*{Negative weights and the rank at the edge}

Write $\xi=(w,X,Y)\in\C\times\C^m\times\C^q$, where $q\ge1$
and $m$ may be zero. Give the coordinates and their conjugates
the weights
\[
  (b_j)_{j=0}^{m+q}=(1,w_1,\ldots,w_m,\lambda,\ldots,\lambda),
  \qquad 0<\lambda<1,\qquad \lambda<w_j<1\quad(1\le j\le m).
\]
The weight of a monomial is the sum of the weights of its
factors, counted with multiplicities. For $\kappa>0$ let
$\mathcal V_\kappa$ consist of holomorphic polynomial vector
fields $D=\sum_j D_j(\xi)\partial_{\xi_j}$ whose coefficients
$D_j$ have weight $b_j-\kappa$. A coefficient is zero if there
is no monomial of that weight. Thus $D$ lowers weight by
$\kappa$. By a symmetry of negative weight of a real polynomial
$P$ we mean a field in some $\mathcal V_\kappa$ for which
$DP=0$ as a complex polynomial identity. In particular both
real directions of its complex flow preserve $P$.

\subsection*{Standing assumptions}
In the next three lemmas $S$ is an open right half-disc and $I$ an open
subinterval of its vertical diameter. The polynomial
\[
                  P(z,\xi)=-\re w+p(z,X,Y)
\]
is real, of weight one in $\xi,\bar\xi$, with coefficients
smooth on $S$ and continuous on $S\cup I$. We assume that $P$ is
jointly plurisubharmonic on $S\times\C^{1+m+q}$, and that at each
$z\in S\cup I$ the polynomial $P_0(z,w,X)=P(z,w,X,0)$ has no
nonzero symmetry of negative weight in $(w,X)$.

\begin{lemma}\label{lem:symmetriesN}
Let $z\in S\cup I$. Every nonzero symmetry of negative weight of
$P(z,\cdot)$ has weight $-\lambda$ and is determined by its $Y$
component, which is constant. Any two such symmetries commute.
\end{lemma}

\begin{proof}
Suppose $D\in\mathcal V_\kappa$ annihilates
$P$ and its $Y$ component is zero. If $D\ne0$, expand its
remaining components in $Y$ and take a nonzero coefficient field
of a monomial $Y^\alpha$ of lowest ordinary degree. The coefficient
of $Y^\alpha\bar Y^0$ in $DP$ is this field applied to $P_0$.
The field has weight $-\kappa-\lambda|\alpha|$, contradicting
the hypothesis on $P_0$. Thus the $Y$ component determines
$D$. Its weight $\lambda-\kappa$ is below the least variable
weight, so if nonzero it is constant and $\kappa=\lambda$.
Two such fields commute, since their
bracket would be a symmetry of weight $-2\lambda$.
\end{proof}

The symmetries of $P(z,\cdot)$ thus form the kernel of the linear map
\[
 A_z:\mathcal V_\lambda\longrightarrow\C[\xi,\bar\xi],
                 \qquad A_zD=DP(z,\cdot).
\]
It takes values in a fixed finite dimensional space, since all the
weights are positive.

\begin{lemma}\label{lem:edgerankN}
The maximum rank of $A_z$ on $S$ is attained on a nonempty subarc of
$I$ and throughout an adjacent neighbourhood in $S$.
\end{lemma}

\begin{proof}
The rank on the diameter cannot be inferred from continuity
alone. We construct a subharmonic function whose value is
$-\infty$ wherever the rank drops. Take $z_*\in S$ of maximal rank and a fixed vector space
complement $W$ of $\ker A_{z_*}$ in $\mathcal V_\lambda$.
If $W=0$ the rank is zero everywhere by continuity. Otherwise
we shall detect the injectivity of $A_z|_W$ by a fibre integral.

Set $M=\lfloor1/\lambda\rfloor$ and introduce the coefficient
space and polynomial substitutions
\[
 \mathcal U=W\oplus\bigoplus_{k=2}^M\mathcal V_{k\lambda},
 \qquad
 F_{\mathbf u}(\xi,s)=\xi+\sum_{k=1}^M s^k u_k(\xi),
 \qquad \mathbf u=(u_1,\ldots,u_M)\in\mathcal U .
\]
Here a field is identified with its column of coefficients.
Giving $s$ weight $\lambda$ makes the $j$th component of
$F_{\mathbf u}$ homogeneous of weight $b_j$. The higher
coefficients allow composition with the polynomial flows
of the symmetries.

Fix linear coordinates and Lebesgue measure on $\mathcal U$.
For $z\in S\cup I$ set
\[
 \varphi(z,\mathbf u)
    =\max_{|\xi|\le1,\ |s|\le1}P(z,F_{\mathbf u}(\xi,s)),
 \qquad
 J(z)=\int_{\mathcal U} e^{-\varphi(z,\mathbf u)}\,dV(\mathbf u).
\]
The maximum is continuous, nonnegative by the choice
$(\xi,s)=(0,0)$, and plurisubharmonic in $(z,\mathbf u)$
on $S\times\mathcal U$. In fact each fixed $(\xi,s)$ gives
a holomorphic substitution, and a maximizer at the centre
of a testing disc gives the submean inequality there.

We show that $-\log J$ is subharmonic, allowing the value
$-\infty$. Let $B_R$ be the ball of radius $R$ in the direct sum
$\mathcal U$ with the summands orthogonal. Write $J_R$ for the
integral over $B_R$. The weighted Bergman kernel on this ball at
the origin equals $1/J_R(z)$. Indeed the rotations
$(u_k)\mapsto(e^{ik\theta}u_k)$ preserve the ball, volume and
weight, since they replace $s$ by $e^{i\theta}s$ in the maximum.
For $f$ holomorphic on $B_R$, the submean inequality applied to
$\zeta\mapsto f((\zeta^k u_k)_k)$ and integration give
\[
 |f(0)|^2J_R(z)\le\int_{B_R}|f|^2e^{-\varphi(z,\mathbf u)}\,dV,
\]
with equality for constants. The product $S\times B_R$ is convex
and $\varphi$ is jointly plurisubharmonic. Berndtsson's theorem
\cite[Theorem~1.1]{BerndtssonN}, restricted to $(z,0)$, shows that
$-\log J_R$ is subharmonic. The decreasing limit is $-\log J$,
hence subharmonic or identically $-\infty$. Set
$\mathcal B=1/J$, with $1/\infty=0$.

We claim that
\begin{equation}\label{eq:kernelrankN}
                \mathcal B(z)>0\quad\Longleftrightarrow\quad
                        W\cap\ker A_z=\{0\}.
\end{equation}
Suppose first that the intersection is trivial. All
coefficients of the polynomial
$B(\xi,s)=P(z,F_{\mathbf u}(\xi,s))$ in the variables and
their conjugates have size at most $C\varphi(z,\mathbf u)$.
Indeed $P(z,\cdot)$ is plurisubharmonic even at $z\in I$ by
locally uniform convergence in the fibre. Hence $B$ is
plurisubharmonic and $B(0,0)=0$. Its integral over a fixed
ball about zero inside the product of unit balls is nonnegative.
There $\int |B|\le2\int B^+\le C\varphi(z,\mathbf u)$.
Since the degrees are bounded independently of $\mathbf u$,
this integral norm controls every coefficient.

In particular the coefficient of $s^k\bar s^0$, viewed as
a polynomial in $\xi,\bar\xi$, has this bound. It equals
\[
       u_kP(z,\cdot)+R_k(z,\cdot,u_1,\ldots,u_{k-1}),
\]
where $R_k$ is polynomial in the preceding coefficients.
The linear map $u_k\mapsto u_kP(z,\cdot)$ is injective on
its summand, for $k=1$ by the choice of the case and for
$k\ge2$ by Lemma~\ref{lem:symmetriesN}.
Successive bounded inversions on these finite dimensional
ranges give $|\mathbf u|\le C_z(1+\varphi(z,\mathbf u))^a$
for some $a>0$. Thus $J(z)<\infty$.

Conversely, let $0\ne D\in W\cap\ker A_z$. Iterated applications
of $D$ to any polynomial eventually give zero, since each
application lowers weight by $\lambda$. Its complex flow
$\exp(tD)$ is therefore polynomial in $t$ and the coordinates.
The identities $DP=0$ and $\overline D P=0$ show that the
flow preserves $P$ for every complex time. Define
$\mathcal T_c$ for $c\in\C$ by
\[
 F_{\mathcal T_c\mathbf u}(\xi,s)
           =\exp(csD)\big(F_{\mathbf u}(\xi,s)\big).
\]
The right hand side preserves weights and equals $\xi$ at
$s=0$, so no power of $s$ above $M$ occurs. Its first
coefficient is $u_1+cD\in W$. Each subsequent coefficient
is $u_k$ plus a polynomial in $c$ and the earlier coefficients.
This defines an action on $\mathcal U$ preserving $\varphi(z,\cdot)$.
The Jacobian is one. The images of a small ball
under $\mathcal T_{j c}$, $j=1,2,\ldots$, are disjoint
when $|c|$ is sufficiently large, by the translation in
the first component. Their integrals of $e^{-\varphi}$
are equal and positive. Thus $J(z)=\infty$, proving
\eqref{eq:kernelrankN}.

By \eqref{eq:kernelrankN}, $\log\mathcal B(z_*)$ is finite.
Thus $\log\mathcal B$ is subharmonic on $S$. Fatou's lemma gives
lower semicontinuity of $J$ up to $I$, hence upper semicontinuity
of $\log\mathcal B$ there.

If $\mathcal B$ vanished on $I$, take a rectangle $0<x<A$, $0<y<B$
in coordinates $z=x+i(y+y_0)$, with closure in $S\cup I$
and left side in $I$. Let $C_0$ bound $\log \mathcal B$ above on its
closure. For all $L>0$ the maximum principle gives
\[
         \log \mathcal B(z)\le C_0-
            L\sinh\!\big(\pi(A-x)/B\big)\sin(\pi y/B).
\]
The right hand side is harmonic and equals $C_0$ on the
other three sides. Letting $L\to\infty$ contradicts local
integrability of $\log \mathcal B$ in $S$. Thus $\mathcal B>0$ somewhere
on $I$. There the rank is at least $\dim W$ by
\eqref{eq:kernelrankN}, and at most $\dim W$ by continuity
of the minors from $S$. A nonvanishing minor gives the
neighbourhood of constant maximal rank.
\end{proof}

\begin{lemma}\label{lem:weightedkernelN}
After shrinking $S$ and $I$ to a neighbourhood as in
Lemma~\ref{lem:edgerankN}, let $d=\dim\ker A_z$.
After a further shrinking there is a polynomial automorphism
$\xi=T_z(w,X,Y',Y'')$, $\dim Y''=d$, preserving weights,
holomorphic in $z$ and continuous up to the subarc, such that
\[
              P(z,T_z(w,X,Y',Y''))=P_1(z,w,X,Y').
\]
It carries the fields $\partial_{Y''_j}$ to a basis of
$\ker A_z$, fixes $(w,X,0)$ and changes $w$ only by the
addition of a polynomial in the other variables. The polynomial
$P_1$ has no nonzero symmetry of negative weight in $(w,X,Y')$,
including at the points of the subarc.
\end{lemma}

\begin{proof}
In a smaller such neighbourhood choose $d$ of the constant
$Y$ components on which projection of $\ker A_z$ is an
isomorphism. Indeed the full projection to the $Y$ components
is injective by Lemma~\ref{lem:symmetriesN}, and an invertible minor at an edge point stays
invertible nearby. Denote the selected coordinates by $Y''$,
and the rest by $Y'$. Normalize a basis $D_1,\ldots,D_d$ of
the kernel by prescribing the successive coordinate vectors
for its $Y''$ components. A nonsingular linear system gives
smooth coefficients in $S$ and continuous coefficients up to
the subarc.

For a normalized field $D$ the identity $DP=0$ differentiated
in $\bar\xi$ gives
$\sum_j D_j P_{\xi_j\bar\xi_k}=0$ for every $k$, where here
$D_j$ denotes the $j$th coefficient of $D$. Thus $(0,D)$
has zero Levi norm for the full polynomial. Positivity of the
joint Levi matrix gives $\sum_j D_j P_{\xi_j\bar z}=0$.
Differentiating $DP=0$ in $\bar z$ now yields
$(\partial_{\bar z}D)P=0$. All normalized components of
$\partial_{\bar z}D$ vanish, so this field is zero.
This proves holomorphicity in $z$.

Use the commuting flows to define
\[
 T_z(w,X,Y',Y'')=
       \exp\left(\sum_{j=1}^d Y''_jD_j\right)(w,X,Y',0).
\]
The $Y''_j$ in the exponent are time parameters. The last
$d$ coordinates of the result are exactly those parameters,
so flowing back for the times read off from the output gives
a polynomial inverse. The time weights offset the weight
decrease of the fields. Both maps therefore preserve weights.
The coefficients of every $D_j$ are independent of $w$ since
their weights are less than one. This gives the asserted form
of the change in $w$. Commutation gives
$(T_z)_*\partial_{Y''_j}=D_j$, and invariance gives
$P_1(z,w,X,Y')=P(z,w,X,Y',0)$.

Finally, a symmetry of negative weight of $P_1$ extends with
zero $Y''$ component and coefficients independent of $Y''$
to a symmetry of $P\circ T_z$. Its pushforward is a symmetry
of $P$ of the same weight with zero $Y''$ component, since
$T_z$ leaves these coordinates unchanged. By
Lemma~\ref{lem:symmetriesN} the pushforward is a linear combination of
the normalized fields $D_j$, and hence vanishes. This applies also on the subarc.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:njets}]
\emph{Step 1. The first chart.}
Choose an open right half-disc $S$ with vertical diameter
$J$ in the given arc. In this proof shrinking means passing
to a smaller such half-disc with closure in $S\cup J$.
A chart $\Phi(z,\xi)$ is polynomial in the $n$ fibre variables
$\xi$, with coefficients holomorphic in $z$ on $S$ and continuous
up to $J$. We require
\[
        \Phi(z,0)=\Gamma(z),\qquad \det\Phi_\xi(z,0)\ne0
                                   \quad(z\in S\cup J).
\]
The parameter $z$ stays fixed under changes of fibre coordinates.

Differentiating $\rho_U\circ \Gamma=0$ shows that $\Gamma'$ is complex
tangent and Levi null. Thus $\Gamma^*\alpha_U$ is closed by
\eqref{eq:gauditreal}. Take a real primitive $a$ on $S$.
Since $|\nabla a|\le C|\Gamma'|$, integration along horizontal
segments using \eqref{eq:ngprime} gives continuous values of
$a$ on $J$, locally uniformly there. By the boundary case
of \eqref{eq:disc-row} the row
\[
             L=e^{-a}L_U(\Gamma)=-2e^{-a}\partial\rho_U(\Gamma)
\]
is holomorphic in $S$. It is nonzero also on $J$.
After a permutation and an initial shrinking suppose $L_1\ne0$
on $S\cup J$. With $e_j$ the standard coordinate columns set
\[
 E=e_1/L_1,\qquad V_j=e_{j+1}-L_{j+1}E\quad(1\le j\le n-1).
\]
Our first chart and the function to be expanded are
\[
 \Phi(z,w,Y)=\Gamma(z)+wE(z)+\sum_j Y_j V_j(z),\qquad
 R(z,\xi)=e^{-a(z)}\rho_U(\Phi(z,\xi)).
\]
Since $LE=1$ and $LV_j=0$, the linear term in $R$ is $-\re w$
at every parameter. We keep the same factor $e^{-a}$ in all
subsequent charts.

\smallskip\noindent\emph{Step 2. The induction hypothesis and the direction of the curve.}
Write $\xi=(w,X,Y)$. The weights of $w,X$ are fixed at
$1,w_1,\ldots,w_m$, with $0<w_j<1$. The remaining variables
$Y$ all have weight $\mu>0$, no larger than any fixed weight.
We impose two conditions on $S\cup J$.
\begin{enumerate}
\item All terms of the fibre Taylor expansion of $R$ at zero
have weight at least one.
\item The part of weight one is $P_0(z,w,X)=-\re w+p_0(z,X)$.
It is independent of $Y$ and has no nonzero symmetry of
negative weight in $(w,X)$.
\end{enumerate}
Initially $X$ is empty, $\mu=1$, and $P_0=-\re w$. At any
given stage only finite Taylor polynomials are needed to
check the two conditions.

We first show why the remaining variables are the ones relevant
to the metric. In any chart satisfying these conditions,
\begin{equation}\label{eq:velocityN}
 \Gamma'(z)\in\Phi_\xi(z,0)\bigl(\{0\}\times\{0\}
                   \times\C^{\dim Y}\bigr)\qquad(z\in S).
\end{equation}
At an interior parameter let $B$ be the holomorphic vector
field germ in $\xi$ whose coefficient column is
$(\Phi_\xi)^{-1}\Phi_z$. The chain rule gives
\begin{equation}\label{eq:recenterN}
                           BR=R_z+a_z R .
\end{equation}
In fact the derivative of the positive factor in $R_z$
contributes $-a_z R$, and the derivative of $\overline\Phi$
with respect to $z$ vanishes. The right hand side has no
terms below weight one because those coefficients vanish
identically on $S$.

Give each monomial of $B$ the weight of its coefficient
minus the weight of the variable differentiated. Only finitely
many have negative weight. If such terms occur let $-\kappa$
be the least weight and $B_{-\kappa}$ the corresponding part.
Comparing weight $1-\kappa$ in \eqref{eq:recenterN} yields
$B_{-\kappa}P_0=0$. Each coefficient of $Y^\sigma$ in its
$(w,X)$ components therefore annihilates $P_0$ and has weight
$-\kappa-\mu|\sigma|$ as a field in $(w,X)$. All these
components vanish by the second condition. The $Y$ components
have coefficient weight $\mu-\kappa<\mu$, so the field must
be a constant translation in $Y$ and $\kappa=\mu$.
A constant coefficient in any fixed direction would have
weight at most $-\mu$. This is impossible by minimality and
the description of the entire part of weight $-\mu$, even
when some fixed weights equal $\mu$. If there are no negative
terms then $B(z,0)=0$. Evaluating $\Phi_\xi B=\Phi_z$ at zero
now gives \eqref{eq:velocityN}. The same argument with no
$Y$ variables gives $\Gamma'=0$.

\smallskip\noindent\emph{Step 3. Lowering the common weight.}
Consider the monomials of $R$ with positive total degree $k$
in $Y,\bar Y$ and weight $b<1$ in the fixed variables and
their conjugates. Retain only monomials whose coefficients
are nonzero somewhere in $S$. If the set is nonempty put
\begin{equation}\label{eq:weightstepN}
                         \lambda=\max\frac{1-b}{k}.
\end{equation}
For each positive lower bound on this quotient there are
only finitely many candidate monomials. Thus the maximum is
attained. Both conditions imply $b+k\mu>1$ for every
candidate, so $0<\lambda<\mu$. With this new weight for $Y$,
no term has weight below one. This remains true on $J$ by
continuity. The polynomial $P$ of weight one restricts to
$P_0$ at $Y=0$ and depends on $w$ only through $-\re w$.

We verify the joint plurisubharmonicity needed in
Lemma~\ref{lem:weightedkernelN}. For $h>0$ put
$\Delta_h\xi=(h^{b_j}\xi_j)_j$, using the new list of weights.
On compact subsets of $S\times\C^n$,
\begin{equation}\label{eq:jointlimN}
       R_h(z,\xi)=h^{-1}R(z,\Delta_h\xi)
                 \longrightarrow P(z,\xi)\quad\text{in }C^2 .
\end{equation}
Indeed expand in the fibre variables through an ordinary
degree $k_0\ge2$ with $(k_0+1)\lambda>1$. After division by
$h$ the remainder is $O(h^{(k_0+1)\lambda-1})$, also for
derivatives of order at most two. Each fibre derivative
reduces the Taylor order by one and supplies a factor
$h^{b_j}\le h^\lambda$ for $0<h<1$. Parameter derivatives
have the same Taylor remainder bounds on compact subsets,
and all coefficients below weight one vanish identically
there. This argument uses no parameter derivatives on $J$.

On $R_h=0$ the Levi form of $R_h$ is nonnegative on complex
tangents. Indeed the substitution $(z,\xi)\mapsto
\Phi(z,\Delta_h\xi)$ is holomorphic, and on this level set
and these vectors only the multiple of the pulled back
Levi form survives differentiation of $h^{-1}e^{-a}\rho_U$.
Since $P_w=-1/2$, varying $\re w$ approximates every zero
of $P$ by zeros of $R_h$. At the approximating zeros a
change tending to zero in the $w$ component makes any
given complex tangent vector to $P=0$ tangent to $R_h=0$.
By \eqref{eq:jointlimN} we obtain Levi semipositivity on the
complex tangents to $P=0$. Now fix $(z,X,Y)$, choose $w$
with $P=0$ and lift an arbitrary vector in the $(z,X,Y)$
variables to a complex tangent there. The Levi matrix of
$P$ is independent of $w$ and its $w$ row and column vanish.
Thus $P$ is plurisubharmonic in all the variables together.

Use Lemma~\ref{lem:weightedkernelN} on $S$ with diameter $J$.
Replace $\Phi$ by $\Phi(z,T_z(\cdot))$, append $Y'$ to $X$
with the fixed weight $\lambda$, and retain $Y''$ as the new
$Y$ with $\mu=\lambda$. Since $T_z$ preserves weights and has
a polynomial inverse preserving weights, the two conditions
are restored with the polynomial $P_1$ of the lemma.

Perform such a step only if a candidate exists and
the maximum in \eqref{eq:weightstepN} exceeds $1/N$.
The number of fixed variables can increase at most $n-1$
times. While they stay unchanged, the maxima decrease strictly
and are taken from a fixed finite set above $1/N$.
Thus only finitely many steps and shrinkings are needed.
Take a smaller closed half-disc in the last $S\cup J$ with
a diameter of positive length in $J$.

\smallskip\noindent\emph{Step 4. The polynomial arcs.}
If there are no remaining variables we have already
proved $\Gamma'=0$. Otherwise, with $w=X=0$ all Taylor terms
of degree below $N$ vanish, since a term of positive degree
$k<N$ would give the quotient $1/k>1/N$. On the closed
half-disc the chart coefficients and the inverse of
$\Phi_\xi(z,0)$ are bounded, with constants depending on $N$.

At an interior parameter where $\Gamma'(z)\ne0$ take $v$ supported
in the remaining coordinates with
$\Phi_\xi(z,0)v=\Gamma'(z)/|\Gamma'(z)|$, possible by
\eqref{eq:velocityN}. The uniform bound on the inverse gives
$|v|\le C_N$. For $p=\Gamma(z)$ the polynomial arc
$\gamma_z(\zeta)=\Phi(z,\zeta v)$ satisfies
\[
  \gamma_z(0)=p,\qquad \gamma_z'(0)=\Gamma'(z)/|\Gamma'(z)|,\qquad
           |\rho_U(\gamma_z(\zeta))|\le C_N|\zeta|^N
\]
on a disc of radius independent of $z$. This follows by
Taylor's formula, since the finite chart and the factor
$e^a$ are bounded there and signed distance is smooth on a
fixed neighbourhood of the boundary. For $\delta=e^{-s}$ the Lipschitz bound on
$\nabla\rho_U$ and $\rho_U(p+\delta\nu_p)=-\delta$ give
\[
 \rho_U(\gamma_z(\zeta)+\delta\nu_p)
     \le -\delta+C_N\bigl(|\zeta|^N+\delta|\zeta|\bigr).
\]
The right hand side is negative on $|\zeta|<c_N\delta^{1/N}$
for small $c_N>0$ and large $s$. Rescaling this translated
disc gives \eqref{eq:njets}. At a zero of $\Gamma'$ the estimate
is automatic. A rectangle with $t$ in a smaller open interval
of the diameter and $0<r\le r_*$ fits in the chosen half-disc.
\end{proof}

\section{Existence of the normal limits}\label{sec:edge13}

\begin{proposition}\label{thm:edge13}
For each of the two biholomorphisms the inward normal limit
exists at every boundary point.
\end{proposition}

\begin{proof}
Suppose that $K:V\to U$ has no inward normal limit at
$q\in\partial V$. Use $\Gamma_j,\Gamma,h_\infty$ from
Proposition~\ref{prop:record13} and write $H=K^{-1}$.
For $r>0$ and real $t$, \eqref{eq:equivmotion12} gives
\[
           \Gamma(r)=\Psi^0_{\Gamma(r+it)}
                 \big(-it\,e^{h_\infty(r+it)}\big).
\]
It suffices to find one $t\ne0$ for which the right hand side
has a limit as $r\downarrow0$. We first find an interval on which
$h_\infty$ has continuous boundary values. The choice of $t$
within this interval will be made using Proposition~\ref{thm:njets}.

\smallskip\noindent\emph{Step 1. Boundary values of $\Gamma$ and $h_\infty$ on an interval.}
For $\lambda=r+it$ set $b(\lambda)=h_\infty(\lambda)+\log r$.
There are constants independent of $r,t$ such that
\begin{equation}\label{eq:edgegrowth}
\begin{aligned}
 r|\Gamma'(r+it)|&\le C e^{-c|b(r+it)|},\\
 |\partial_u b(e^{-u}+it)+1|
             &\le C\big(e^{-u}|\Gamma'(e^{-u}+it)|\big)^\tau .
\end{aligned}
\end{equation}
For the first inequality fix $\lambda$ and put
$y_j=q+e^{-R_j}\lambda\nu_q$. We have
$e^{R_j}\delta_V(y_j)\to r$ and
$|\Gamma_j'(\lambda)|\le e^{-R_j}\|K'(y_j)\|$. Apply
\eqref{eq:iterpower12} at $\Gamma_j(\lambda)$ and use
\eqref{eq:qrealizing}. For the second inequality the left
hand side is $|r\partial_r h_\infty(r+it)|$ with $r=e^{-u}$.
Apply \eqref{eq:recordxi13}.

Use the Cayley map $\phi:\D\to\mathbb H$,
$\phi(z)=(1+z)/(1-z)$, and write $\Gamma(\phi(z))=\sum a_jz^j$.
Orthogonality on circles gives
\[
  \int_\D(1-|z|^2)|(\Gamma\circ\phi)'(z)|^2\,dA
       =\pi\sum_{j\ge1}\frac{j}{j+1}|a_j|^2
       \le\pi\|\Gamma\|_\infty^2.
\]
Since $1-|\phi^{-1}(\lambda)|^2=4r/|\lambda+1|^2$,
$\int_1^2\int_0^1 r|\Gamma'(r+it)|^2\,dr\,dt<\infty$.
Fix $t\in(1,2)$ for which $e^{-u}\Gamma'(e^{-u}+it)$ belongs
to $L^2([0,\infty))$. Integrating the second inequality
of \eqref{eq:edgegrowth} and using H\"older's inequality gives
$b(e^{-u}+it)=-u+O_t(1+u^{1-\tau/2})\to-\infty$.
Choose $M$ so large that by both inequalities
$\partial_u b\le-1/2$ whenever $b<-M$. At some finite
$u_0$ this strict bound $b<-M$ holds for every $t$ in
a nonempty open interval $I\subset(1,2)$ by continuity.
It persists and $b(e^{-u}+it)\le-M-(u-u_0)/2$ for all
$u\ge u_0$ there. Thus for some $\beta>0$,
\begin{equation}\label{eq:edgeholder13}
                 |\Gamma'(r+it)|\le C r^{\beta-1}
            \qquad(t\in I,\ 0<r\le e^{-u_0}).
\end{equation}
Horizontal integration gives continuous boundary values of
$\Gamma$ on $iI$. Moreover \eqref{eq:edgegrowth} gives
\[
 |\partial_r h_\infty(r+it)|
      \le C r^{\tau-1}|\Gamma'(r+it)|^\tau
      \le C' r^{\beta\tau-1}.
\]
Thus $h_\infty$ also has finite continuous values there.

\smallskip\noindent\emph{Step 2. A lower bound for $Q_H$ uniform up to the edge.}
Allow $t$ to vary in a fixed open interval relatively
compact in $I$. Set $p_r=\Gamma(r+it)$, including $p_0=\Gamma(it)$,
and $F_s(r)=Q_H(N_s(p_r))$. We will show that for one $t$
and some $r_0>0$, with $\mu$ from Lemma~\ref{lem:normal-step},
\begin{equation}\label{eq:edgeuniform13}
       F_s(r)\ge -\mu s\qquad (0\le r\le r_0,\ s\text{ large}).
\end{equation}
First choose $r_0$ so small that on the
disc $|\lambda-(r_0+it)|<r_0$ all values of $\Gamma$ are close
enough to $p_0$ that $\re L_U(\Gamma(\lambda))\nu_{p_0}\ge1/2$.
This is possible by uniform continuity along the chosen compact arc. The holomorphic map
\[
                X_s(\lambda)=\Gamma(\lambda)+e^{-s}\nu_{p_0}
\]
then has depth comparable to $e^{-s}$ by Taylor's formula.
The same estimates hold on the segments joining $X_s(r+it)$
to $N_s(p_r)$ for $0<r\le r_0$. These segments have length
$O(e^{-s})$. Covering each by a bounded chain of balls of
radius comparable to $e^{-s}$ costs $O(1)$ in $B_H$ by
\eqref{eq:Bunit}, and $O(1+\log s)$ in $\log(\delta_V\circ H)$
by \eqref{logosc} applied to $H$ on the balls and \eqref{hopf}.

Along the radius from $r_0+it$ to $r+it$ the change of
$B_H\circ X_s$ is at most $C\log(r_0/r)$ by parameter discs
of radius equal to the current real part. For $H\circ X_s$
apply \eqref{eq:depthlarge} with normalized radius $1-r/r_0$.
Its central depth $d_0$ satisfies $\Lambda(d_0)=O(s)$ by
\eqref{hopf}. Together these comparisons give
\[
      |F_s(r)-F_s(r_0)|\le C(1+\log s+\log(r_0/r))
                                  \qquad(0<r\le r_0).
\]
The coefficient $C$ is independent of $t$ and of further
decreases in $r_0$. Choose $\gamma>0$ with $C\gamma<\mu/2$,
then an integer $N$ with $2/N<\beta\gamma$. Apply
Proposition~\ref{thm:njets} for this order, fix $t$ in
the resulting interval and decrease $r_0$ to be at most
$r_*$. Since $F_s(r_0)=o(s)$ by Lemma~\ref{lem:allheights},
we have $F_s(r)\ge-\mu s/2$ for $e^{-\gamma s}\le r\le r_0$
and sufficiently large $s$.

For $0<r<e^{-\gamma s}$ we have
\[
    |F_s'(r)|\le C_N e^{2s/N}|\Gamma'(r+it)|.
\]
Indeed $dB_H$ is bounded on Kobayashi unit vectors by
\eqref{eq:Bunit}. The differential of $\log(\delta_V\circ H)$
on these vectors costs at most $C_N e^{s/N}$ by
\eqref{eq:ranklogeps} in $V$ with exponent $\eta/N$,
\eqref{hopf} and invariance. Apply these estimates separately
to $\Gamma'(r+it)$ and $e^{-s}Dn_U(p_r)[\Gamma'(r+it)]$ in the
derivative of $N_s(p_r)$, using \eqref{eq:njets} on the
first and the interior ball on the second. By
\eqref{eq:edgeholder13} the remaining variation down to
zero is bounded by
\[
    C_N e^{2s/N}\int_0^{e^{-\gamma s}}r^{\beta-1}\,dr
                   =O_N(e^{(2/N-\beta\gamma)s})=o(1).
\]
Here $F_s$ is continuous at zero for each fixed $s$.
This proves \eqref{eq:edgeuniform13}.

\smallskip\noindent\emph{Step 3. The limit of $\Gamma(r)$ and the contradiction.}
By \eqref{eq:edgeuniform13}, Lemma~\ref{lem:normal-step}
applies uniformly to all $p_r$, $0\le r\le r_0$. On a fixed
compact subset of $\re w\ge0$ the maps
$(r,w)\mapsto\Psi_{N_s(p_r)}(w)$ are therefore defined and
continuous for all sufficiently large $s$. The errors in
\eqref{eq:stepPsi} are summable uniformly for successive steps
of length one and a final step of length at most one.
Taking the limit as $s\to\infty$ gives a jointly continuous map
\[
         (r,w)\longmapsto\Psi^0_{p_r}(w)
                  \qquad(0\le r\le r_0,\ \re w\ge0).
\]
For $r>0$ this is the limit in \eqref{eq:limitmotion12}.
As $r\downarrow0$, the arguments $-it\,e^{h_\infty(r+it)}$
converge to a finite point of the imaginary axis. The identity
at the start of the proof therefore gives a limit of $\Gamma(r)$
as $r\downarrow0$.

Finally put $g(z)=\Gamma(e^{-z})$ on $\Sigma$. Every subsequential
limit of the translates $g(u+\cdot)$ as $u\to+\infty$ equals
this constant on the real axis and hence on $\Sigma$.
Normality gives locally uniform convergence, and the derivatives
tend locally uniformly to zero. Consequently \eqref{eq:recordxi13} gives
\[
  \left|\frac{d}{du}h_\infty(e^{-u})\right|
                   \le C|g'(u)|^\tau\longrightarrow0 .
\]
This implies $h_\infty(e^{-u})=o(u)$, contrary to the
second bound of \eqref{eq:recordxi13}. The proof applies
in both orientations.
\end{proof}

\section{Proof of the main theorem}
\label{sec:final}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Step 1. H\"older continuity.}
It remains to make the estimate on a normal uniform in its
initial point. In the notation of Proposition~\ref{prop:alternatives}
the open sets
\[
       \{q\in\partial V:J_q(r)<-M\},\qquad r>r_0,
\]
increase with $r$ by \eqref{eq:normal-tail}. By
Proposition~\ref{thm:edge13} they cover $\partial V$.
Compactness gives a single $r$ for which the set is $\partial V$.
Thus \eqref{eq:normal-tail} gives for some $\nu>0$
\[
              \|K'(y)\|\le C\delta_V(y)^{\nu-1}
\]
near $\partial V$. Decreasing $\nu$ if necessary, take $0<\nu<1/2$
for both maps and increase $C$ on compact subsets.

We give the integration argument for $H:U\to V$. For $x,x'\in U$
at small distance $r>0$, if one depth is at least $2r$, then
the entire segment has depth at least $r$. Its image has
length at most $Cr^\nu$. Otherwise translate both points by
$4r\nu_{\pi(x)}$. On both translations depth increases at
rate at least $3/4$, by uniform continuity of the normal.
Each image path has length at most
$C\int_0^{4r} u^{\nu-1}du$, and the segment between the
translated points has depth at least $2r$. Boundedness
handles larger distances. Hence $F,h$ extend by uniform
continuity, and their compositions on the closures are the
identity by continuity.

\smallskip\noindent\emph{Step 2. Linear comparison of the distances.}
With $t=\delta_U(x)$,
take $\epsilon=\eta\nu/4$ in \eqref{eq:ranklogeps} for $V$.
Invariance, interior balls and \eqref{hopf} give
\[
          \|d\log d_H(x)\|\le Ct^{-1-\nu/4}.
\]
By holomorphicity and \eqref{n-levi} applied to each $H'(x)e_j$,
\begin{equation}\label{eq:scalarlap}
 \Delta d_H\le C\big(d_H\|H'\|^2+\|\nabla d_H\|\,\|H'\|\big)
                       \le C d_H t^{-2+3\nu/4}.
\end{equation}
Here $|L_V(H(x))H'(x)e_j|$ is determined by the two real
derivatives of $d_H$ in directions $e_j,ie_j$.
For $w=t+t^{1+\nu/2}$ one has
$\Delta w\ge c t^{-1+\nu/2}$ near the boundary. Take
$a>0$ small enough that $d_H\ge aw$ on its inner edge.
A negative minimum of $d_H-aw$ would be interior since both
functions vanish on $\partial U$. There we would have
\[
      ca t^{-1+\nu/2}\le\Delta d_H
                  \le 2Ca t^{-1+3\nu/4},
\]
impossible if we are sufficiently close to the boundary, independently of $a$.
Apply the lower bound in both orientations and enlarge the
constants on compact sets to obtain \eqref{goal}.

\smallskip\noindent\emph{Step 3. The estimate \eqref{eq:goalder}.}
The normal part follows from the bound on $\|H'\|$ in Step~1.
Write $t=\delta_U(x)$ and split $v=v_T+v_N$ into its complex
tangential and complex normal components at $\pi(x)$.
For a unit complex tangent $v$ and $0\le u\le a$ with $a$
fixed and small, the segment $x+u n_U(x)$ has constant normal.
At each point of this segment a complex disc of radius
$c\sqrt{t+u}$ in the direction $v$ stays at depth comparable
to $t+u$. By symmetry of $H''$ we can differentiate
$H'(\cdot)n_U(x)$ along this disc. The Cauchy estimate gives
\[
 \left|\frac{d}{du} H'(x+u n_U(x))v\right|
                  \le C(t+u)^{\nu-3/2}.
\]
Integration from $0$ to $a$ proves the tangential part of
\eqref{eq:goalder} since $\nu<1/2$.
\end{proof}

\section{Boundary modulus and higher derivatives}\label{sec:boundaryjets}

We continue to denote the extension by $H$. The different orders in
\eqref{eq:goalder} give the following modulus on the boundary.

\begin{corollary}\label{cor:bdrymod}
For $p,q\in\partial U$ one has
\begin{equation}\label{eq:bdrymod}
 |H(q)-H(p)|\le C\big(|L_U(p)(q-p)|+|q-p|^2\big)^\nu .
\end{equation}
The map $H$ takes holomorphic discs in $\partial U$ to
holomorphic discs in $\partial V$, preserving nonconstancy.
The correction $B_H$ extends to the boundary with
H\"older exponent $\min(\nu,\tau)$.
\end{corollary}

\begin{proof}
Set $r=|L_U(p)(q-p)|+|q-p|^2$ and assume $0<r\ll1$.
Translate both points by $Ar\nu_p$ for a fixed sufficiently
large $A$. The change in their images is $O(r^\nu)$.
The translated segment has depth comparable to $r$, by
Taylor's formula at $p$ with remainder $O(|q-p|^2+A^2r^2)$.
On it the vector $q-p$ has complex normal component $O(r)$,
since the normal changes by $O(\sqrt r)$, and tangential
component $O(\sqrt r)$. Integrate \eqref{eq:goalder} along
the segment. This proves \eqref{eq:bdrymod}.

On a small parameter disc about any parameter value, a
holomorphic map into $\partial U$ can be translated into
$U$ by small positive multiples of the inward normal at
the central value. After composition with $H$ we have local
uniform convergence to the required map. The assertion on
nonconstancy follows by injectivity. Finally,
$\xi_H=dB_H+H^*\alpha_V$ and \eqref{transportpower} give
\[
             \|dB_H(x)\|\le C(t^{\tau-1}+t^{\nu-1}).
\]
The same integration argument as above gives the assertion.
\end{proof}

For a smooth function $f$ near the boundary, let
$|D^{a,b} f(x)|$ denote the supremum of its real differential
of order $k=a+b$ on $a$ unit complex tangential and $b$ unit
complex normal vectors at $x$. We use constant vectors when
taking the differential. Write $\ell(t)=\log(e/t)$ for $0<t<1$.

\begin{proposition}\label{thm:jets-final}
For each $k=a+b\ge1$ one has sufficiently close to the boundary
\begin{align}
 |D^{a,b}H(x)|&\le C_k t^{\nu-a/2-b},                 \label{eq:mapjets}\\
 |D^{a,b}d_H(x)|&\le C_k t^{1-a/2-b}\ell(t)^k .       \label{eq:distancejets}
\end{align}
In particular,
\begin{equation}\label{eq:conormal}
 |L_V(H(x))H'(x)v|
       \le C\ell(t)(\sqrt t\,|v_T|+|v_N|).
\end{equation}
For $v$ complex tangential at $x$ and $w=H'(x)v$ one has
\begin{equation}\label{eq:levicompare}
  0\le\mathcal L_{\rho_V}(\pi(H(x));w_T)
                       \le C\ell(t)^2|v|^2 ,
\end{equation}
where $w_T$ is complex tangential at $\pi(H(x))$.
\end{proposition}

\begin{proof}
Let $S_t z=c(\sqrt t\,z_T+t z_N)$ using the splitting at
$x$. Take $c>0$ small enough that for $|z|\le3$ the point
$x+S_tz$ has depth comparable to $t$. At that point the normal
component of $S_t v$ is $O(t|v|)$, since the normal has
changed by $O(\sqrt t)$. Thus \eqref{eq:goalder} gives
\[
  Y(z)=H(x+S_tz),\qquad \sup_{|z|\le3}\|Y'(z)\|\le Ct^\nu .
\]
The usual Cauchy estimates followed by undoing $S_t$ give
\eqref{eq:mapjets}.

Use $-\rho_V$ as the smooth extension of the depth across
$\partial V$. Let $P$ be its real Taylor polynomial at $Y(0)$
of degree $N\ge k$ with $(N+1)\nu>1$. On $|z|\le 3$,
\[
   |P(Y(z))|\le Ct+C_Nt^{(N+1)\nu}\le C_N't
\]
by \eqref{goal}. The derivatives through order $k$ at zero
agree with those of $d_H(x+S_tz)$. The function $P(Y(z))$
need not be holomorphic. For any real unit direction $e$ in
the parameter space, however, its restriction to $z=ue$,
$u$ real, has a holomorphic continuation $f$ to $|u|<3$.
Indeed express $P$ in the coordinates and their conjugates,
replacing $\overline{Y(ue)}$ by $\overline{Y(\bar u e)}$.
This continuation is uniformly bounded on $|u|\le2$.
Write $B$ for a uniform bound. On the upper and lower
unit half-discs, respectively, use the harmonic functions
$b_\pm(x+iy)=x^2-y^2\pm2y$. They are nonnegative on the
diameter and at least one on the semicircle. On the diameter
we already have $|f|\le C_k t$, so the maximum principle gives
\[
           \log |f|\le \log(C_k t)+b_\pm\log(B/(C_k t)).
\]
On $|u|\le1/\ell(t)$ this gives $|f|\le C'_k t$.
Cauchy's estimate yields $|f^{(k)}(0)|\le C''_kt\ell(t)^k$.
Real polarization and undoing $S_t$ prove
\eqref{eq:distancejets}.

Apply the first derivative estimate to $v$ and $iv$ to obtain
\eqref{eq:conormal}. For unit complex tangential $v$ take the
Laplacian along $x+\zeta v$ at zero. Holomorphicity gives
$4|\mathcal L_{\rho_V}(H(x);w)|\le C\ell(t)^2$.
Changing the Hessian to its value at the nearest boundary point costs
$O(t|w|^2)=O(t^{2\nu})$. Removing the normal part of $w$
costs $O(|w_N||w|)=O(t^\nu\ell(t))$ by
\eqref{eq:conormal} and \eqref{eq:goalder}. Pseudoconvexity
now proves \eqref{eq:levicompare}.
\end{proof}

\begin{corollary}\label{cor:loglip}
For $x,x'\in\cl U$ with $0<r=|x-x'|\le1/2$,
\[
                    |d_H(x)-d_H(x')|\le C r\log(e/r).
\]
\end{corollary}

\begin{proof}
If both depths are less than $2r$, use \eqref{goal}.
Otherwise the segment has depth at least $r$. Near the boundary
use \eqref{eq:conormal}, and on the remaining compact part
use local Lipschitz continuity with a uniform constant, since
distance to a closed set is $1$-Lipschitz.
\end{proof}

\section{A first-order limit for the boundary distance}
\label{sec:slope}

The logarithm in \eqref{eq:conormal} leaves open the pointwise
behaviour of the conormal row. There is nevertheless a
first order limit in an integral sense at every boundary
point. We include the argument since it uses only the first
derivative estimates, comparison of depths and pseudoconvexity
on the target side.

\begin{proposition}\label{thm:slope}
Let $H:U\to V$ be either map. For $p\in\partial U$ set
\[
 \lambda_H(p)=\liminf_{U\ni x\to p}
                  \frac{d_H(x)}{\delta_U(x)},\qquad
 D_p(Z)=\re L_U(p)Z,\qquad \mathcal H_p=\{Z:D_p(Z)>0\}.
\]
The function $\lambda_H$ is lower semicontinuous and
$0<c\le\lambda_H\le C$. As $t\downarrow0$ one has
\begin{align}
  t^{-1}d_H(p+tZ)&\longrightarrow\lambda_H(p)D_p(Z)
             &&\text{in } W^{1,2}_{\rm loc}(\mathcal H_p),\label{eq:slope}\\
  L_V(H(p+tZ))H'(p+tZ)&\longrightarrow\lambda_H(p)L_U(p)
             &&\text{in } L^2_{\rm loc}(\mathcal H_p).\label{eq:slopeL}
\end{align}
Both convergences are strong. In fact, even on intersections with full balls,
\begin{equation}\label{eq:fullball}
 \lim_{r\downarrow0}\frac{1}{r^{2n}}
     \int_{U\cap B(p,r)}
     \left|L_V(H(x))H'(x)-\lambda_H(p)L_U(p)\right|^2\,dV_x=0 .
\end{equation}
Moreover, for $K=H^{-1}$,
\[
                 \lambda_H(p)\lambda_K(H(p))\le1 .
\]
Equality holds precisely when $d_H(x)/\delta_U(x)$ has a limit
as $U\ni x\to p$.
\end{proposition}

\begin{proof}

Take $\beta=\nu/2$. Near the boundary write $s=\delta_U(x)$.
By \eqref{eq:scalarlap} and \eqref{goal},
$\Delta d_H\le C s^{-1+3\nu/4}$.
On the other hand,
\[
          \Delta(\delta_U^{1+\beta})
             =(1+\beta)\beta s^{\beta-1}+O(s^\beta).
\]
Thus $u=d_H-\delta_U^{1+\beta}$ is superharmonic and comparable
to $s$ near the boundary. It extends
continuously by zero to $\partial U$.

Write $\lambda=\lambda_H(p)=\liminf_{x\to p}u(x)/s(x)$.
The bounds on $\lambda_H$ follow from \eqref{goal}, and lower
semicontinuity follows from the definition by neighbourhood
infima. Set $w=s+As^2$ with $A$ large enough that
$\Delta w\ge0$ near the boundary. For $0<\epsilon<\lambda$
the function
\[
                   v=u-(\lambda-\epsilon)w
\]
is nonnegative and superharmonic in $U$ near $p$.

Given $E\Subset\mathcal H_p$, choose $R$ large and then
$0<\gamma<1/8$ small so that $E\subset B(R\nu_p,(1-4\gamma)R)$.
For small fixed $t>0$ put $h=tR$. Choose a sequence
$x_j=p_j+s_j\nu_{p_j}\to p$ with $u(x_j)/s_j\to\lambda$.
On $B(c_j,h)$ with $c_j=p_j+h\nu_{p_j}$, the function $v$
is nonnegative and superharmonic for all large $j$. Denote its
minimum on $\cl{B(c_j,\gamma h)}$ by $m_j$. Comparison on
the concentric annulus, with the radial harmonic function, gives
\[
             v(x_j)\ge c_\gamma m_j\,s_j/h
                       \qquad(s_j<h/2).
\]
Indeed, for $m=2n$ the comparison function at distance $r$
from $c_j$ is
\[
 m_j\,\frac{(r/h)^{2-m}-1}{\gamma^{2-m}-1}.
\]
At $r=h-s_j$ this gives the stated bound with a constant
independent of $h$.
As $j\to\infty$ the minima converge by continuity to the
minimum on $\cl{B(p+h\nu_p,\gamma h)}$. It is at most
$C_\gamma\epsilon h$, since $v(x_j)/s_j\to\epsilon$.
The ball of radius $(1-2\gamma)h$ about a minimizer contains
$p+tE$ and lies in the tangent ball at $p$. By the supermean
inequality and $v\ge0$,
\[
                 \int_E t^{-1}v(p+tZ)\,dV_Z\le C_E\epsilon .
\]
Since $t^{-1}w(p+tZ)\to D_p(Z)$ uniformly on $E$,
letting $t\downarrow0$ and then $\epsilon\downarrow0$
gives $u_t=t^{-1}u(p+tZ)\to\lambda D_p$ in $L^1_{\rm loc}$
on $\mathcal H_p$.

\smallskip\noindent\emph{The energy up to the boundary.}
Work on bounded sets in $Z$, and integrate over
$U_t=\{Z:p+tZ\in U\}$ unless indicated otherwise.
Write $s_t=t^{-1}s(p+tZ)$ and $V_t=u_t-\lambda s_t$.
We have $|V_t|\le Cs_t$, $|\Delta s_t|\le Ct$.
Extending $u_t,s_t$ by zero, we have
$s_t\to D_p^+=\max(D_p,0)$ locally uniformly by Taylor's
formula. Hence $u_t\to\lambda D_p^+$ locally in $L^2$
on the whole space, by the interior convergence, local
boundedness and the bound near the limiting plane.

Let $\chi\ge0$ be smooth with compact support and let
$\mu_t=-\Delta u_t\ge0$ in $U_t$. Integration by parts gives
\[
 \int\chi s_t\,d\mu_t
     =-\int u_t\Delta(\chi s_t)\,dV
     \longrightarrow -\lambda\int_{\mathcal H_p}D_p\Delta(\chi D_p)\,dV=0 .
\]
Here the interior gradients of $s_t$ converge to $\nu_p$
on bounded sets, and the last equality follows from harmonicity
and the zero boundary values of $D_p$. Consequently
\[
 \int\chi|\nabla V_t|^2\,dV
    =\tfrac12\int V_t^2\Delta\chi\,dV
         +\int\chi V_t\,d\mu_t+\lambda\int\chi V_t\Delta s_t\,dV
              \longrightarrow0 .
\]
For both identities one may first multiply $\chi$ by
$\theta(s_t/b)$, with $\theta$ smooth, nondecreasing, zero
below one and one above two. Terms differentiating this
cutoff are $O(b)$ after integration since $u_t,|V_t|\le Cb$
on a layer of volume $O(b)$ and $|\nabla s_t|=1$.
Let $b\downarrow0$, using monotone convergence in the first
identity and then $|V_t|\le Cs_t$ in the second.

Adding back $t^\beta s_t^{1+\beta}$ costs $O(t^\beta)$ in
value and gradient on bounded sets inside $U_t$. This proves
\eqref{eq:slope}. The real differential of the rescaled
distance is the real part of the row in \eqref{eq:slopeL}.
Evaluation on $e_j,ie_j$ gives \eqref{eq:slopeL} and,
using a cutoff equal to one on the unit ball,
\eqref{eq:fullball}. Finally
\[
       \limsup_{U\ni x\to p}\frac{d_H(x)}{\delta_U(x)}
                       =\frac{1}{\lambda_K(H(p))}
\]
by the homeomorphism of the closures, giving the last assertion.
\end{proof}

\section{The D'Angelo form along boundary curves}\label{sec:periods}

\begin{proposition}\label{thm:periods}
Let $H:U\to V$ be either map. Let $S$ be a connected Riemann
surface and $g:S\to\C^n$ a holomorphic map with image in
$\partial U$. Then $f=H\circ g$ is holomorphic with image
in $\partial V$, the function $\lambda_H\circ g$ is smooth,
and
\begin{equation}\label{eq:periods}
       d\log(\lambda_H\circ g)= f^*\alpha_V-g^*\alpha_U .
\end{equation}
The same identity holds for
$\lambda_H^+(p)=\limsup_{U\ni x\to p} d_H(x)/\delta_U(x)$.
In particular $\lambda_H^+/\lambda_H$ is constant along $g$,
and for each piecewise $C^1$ closed curve $\Gamma$ on $S$,
\[
           \int_\Gamma f^*\alpha_V=\int_\Gamma g^*\alpha_U .
\]
\end{proposition}

\begin{proof}
Holomorphicity follows locally from Corollary~\ref{cor:bdrymod}.
On a small coordinate disc $B$ of $S$ with coordinate $z$
take real primitives $a_g,a_f$ of $g^*\alpha_U,f^*\alpha_V$,
respectively. These exist by \eqref{eq:disc-row}. The row
$e^{-a_g}L_U(g)$ is holomorphic and nonzero. As in the
construction of the normal coordinate in
Section~\ref{sec:jetsn}, after shrinking $B$ choose a holomorphic
invertible matrix $M(z)$ such that
\[
 L_U(g(z))M(z)(w,\theta)=e^{a_g(z)}w,
              \qquad (w,\theta)\in\C\times\C^{n-1}.
\]
Our aim is to show that $A(z)=e^{a_g(z)-a_f(z)}\lambda_H(g(z))$
is constant on $B$.

Work on $\mathcal P=B\times\mathbb H\times\C^{n-1}$, writing
$\zeta=(w,\theta)$. Set
\[
      X_t=g(z)+tM(z)\zeta,\qquad Y_t=H(X_t),\qquad
      u_t=t^{-1}e^{-a_f(z)}\delta_V(Y_t).
\]
On each relatively compact open subset of $\mathcal P$ these
functions are defined for all sufficiently small $t>0$. Indeed,
$\delta_U(X_t)=te^{a_g(z)}\re w+O(t^2)$ there. Thus $u_t$
is bounded above and away from zero by \eqref{goal}.
For each fixed $z$ the change of variables $Z=M(z)\zeta$
is invertible. Applying \eqref{eq:slope} at $g(z)$ gives
\[
      u_t(z,\cdot)\longrightarrow A(z)\re w
                    \quad\text{in }L^1_{\rm loc}
                        (\mathbb H\times\C^{n-1}).
\]
This is the reason for retaining $\theta$ in the definition
of $X_t$. Restriction of an integral limit to a single
complex normal line would require a separate argument.
Local boundedness and Fubini's theorem now give convergence
in $L^1_{\rm loc}(\mathcal P)$ as well.

Since $H$ is H\"older continuous, $Y_t=f(z)+O(t^\nu)$ on
compact subsets of $\mathcal P$. Both maps are holomorphic
in all the parameters, so the estimate holds also for their
first two differentials by Cauchy's inequalities. Thus
\[
        e_t=Y_t^*\alpha_V-da_f=O(t^\nu)
                       \quad\text{in } C^1_{\rm loc}(\mathcal P).
\]
Here $a_f$ is pulled back from $B$. Restrict to any affine
complex line with unit direction, using its Euclidean
parameter. On this line
\[
     Z_t=-d\log(\delta_V\circ Y_t)+Y_t^*\alpha_V
                          =-d\log u_t+e_t .
\]
On each compact set we can use parameter discs of a fixed
radius, independently of the direction. By \eqref{eq:ranklogeps}
and \eqref{goal} we have $|Z_t|\le C_\epsilon t^{-\epsilon}$.
Applying \eqref{corrected} to $Y_t$ and using boundedness
of its first derivatives gives
\[
 \begin{aligned}
 \frac{\Delta u_t}{u_t}
   &=\operatorname{div}e_t-\operatorname{div}Z_t+|e_t-Z_t|^2\\
   &\le C\big(t^\nu+t(1+|Z_t|^2)+t^\nu|Z_t|\big)=o(1)
 \end{aligned}
\]
for $0<\epsilon<\min(\nu,1/2)$. The upper error tends to
zero uniformly on compact sets.

Test the inequality in each fixed direction against a
nonnegative smooth function of compact support in $\mathcal P$
and pass to the limit. The complex Hessian of $A(z)\re w$
paired with any such test function is negative semidefinite.
Its $w\bar w$ entry vanishes, so its $z\bar w$ entry vanishes
as well. Thus $\tfrac12\partial_z A=0$ in distributions.
Since $A$ is real, $A=C_0$ almost everywhere on $B$ for
some constant $C_0$.

Lower semicontinuity gives $A(z)\le C_0$ everywhere. For
the other inequality fix a disc $B'\Subset B$ centred at
$z_0$ and a ball $E\Subset\mathbb H\times\C^{n-1}$.
Apply the upper bound for $\Delta u_t$ in the $z$ direction
and the supermean inequality on $B'$, subtracting a vanishing
multiple of $|z-z_0|^2$ to make the function superharmonic.
After integration in $\zeta$ we obtain
\[
 \int_E u_t(z_0,\zeta)\,dV_\zeta
 \ \ge\ \frac{1}{|B'|}\int_{B'\times E} u_t(z,\zeta)\,dV-o(1).
\]
Pass to the limit on the fixed fibre and on the product,
then divide by $\int_E\re w\,dV_\zeta>0$. This gives
$A(z_0)\ge C_0$, proving constancy and \eqref{eq:periods}.

Finally $\lambda_H^+\circ g=1/(\lambda_K\circ f)$ by
Proposition~\ref{thm:slope}. Apply the result to $K$ and $f$.
The two remaining assertions follow by subtraction and
integration, respectively.
\end{proof}

\begin{corollary}
If the boundary distance ratio has an ordinary limit at one
point of $g(S)$, it has an ordinary limit at every point
of $g(S)$. This assertion and Proposition~\ref{thm:periods} hold
also for holomorphic maps $g$ of connected complex manifolds
of arbitrary dimension into $\partial U$.
\end{corollary}

\begin{proof}
The first assertion follows from constancy of the quotient
$\lambda_H^+/\lambda_H$ along $g$. In higher dimension work
on a coordinate ball. The map $f=H\circ g$ is holomorphic
there by the same translation argument. Both pullbacks
$g^*\alpha_U,f^*\alpha_V$ are closed. Indeed all image
velocities are complex tangential and Levi null by the
calculation on discs, so apply \eqref{eq:gauditreal} to
any two such velocities. Take primitives $a_g,a_f$ on the
ball. Restriction to every complex line shows that
$e^{a_g-a_f}(\lambda_H\circ g)$ is constant there, and likewise
for the upper limit. Any two points in the ball lie on one
such line. The differential identities therefore hold on the
ball, hence on the manifold, and the conclusions follow by
connectedness.
\end{proof}

\medskip
\noindent\textit{Use of AI.} OpenAI's ChatGPT was used in developing
and checking mathematical arguments, searching the literature, and
drafting and revising the manuscript.

\end{document}